\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{zbond}{HTML}{1A4B7C}
\definecolor{xbond}{HTML}{B8432E}
\definecolor{ybond}{HTML}{1F7A68}
\definecolor{hexfill}{HTML}{FBF2DC}
\definecolor{hexink}{HTML}{9E640C}
\definecolor{strongfill}{HTML}{1A7A70}
\definecolor{strongink}{HTML}{0E5B53}
\definecolor{genfill}{HTML}{4A9BB8}
\definecolor{genink}{HTML}{1B5E7A}
\definecolor{bandink}{HTML}{6A2E7A}
\definecolor{domefill}{HTML}{C96A3B}
\definecolor{domeink}{HTML}{8F3D19}
\definecolor{excfill}{HTML}{EBF1F6}
\definecolor{excink}{HTML}{4A5D70}
\definecolor{colzero}{HTML}{F7EFE0}
\definecolor{colone}{HTML}{E8F1F7}

\newcommand{\papertitle}{Stability of the Gapped \(\mathbb Z_2\) Spin-Liquid Phase\\[0.14em]
  in the Anisotropic Kitaev Honeycomb Model\\[0.14em]
  under Heisenberg Exchange and Uniform Magnetic Fields}
\newcommand{\pdfpapertitle}{Stability of the Gapped Z2 Spin-Liquid Phase in the Anisotropic Kitaev Honeycomb Model under Heisenberg Exchange and Uniform Magnetic Fields}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 23, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Quantitative finite-volume stability of the gapped Z2 spin-liquid phase in the anisotropic spin-1/2 Kitaev honeycomb model under simultaneous Heisenberg exchange and uniform magnetic fields},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.55\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.22\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.45\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{kitaevthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{kitaevrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{kitaevthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{kitaevrem}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{definition}[theorem]{Definition}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.8\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{9mm}%
    \setlength{\rightmargin}{9mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.06}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.75\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Id}{\mathbf 1}
\newcommand{\half}{\tfrac{1}{2}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\re}{\operatorname{Re}}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\hsnorm}[1]{\lVert #1\rVert_{\mathrm{HS}}}
\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\cD}{\mathcal D}
\newcommand{\cH}{\mathcal H}
\newcommand{\cR}{\mathcal R}
\newcommand{\Reg}{\mathcal R}
\newcommand{\Eav}{\mathbb E}
\newcommand{\Href}{H_{\mathrm{ref}}}

\newcommand{\PhiF}{\Phi_{\mathrm{flux}}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{14.4pt}{19.2pt}\selectfont\papertitle\par}
  \vspace{0.75\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.16\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.20\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
We prove quantitative stability of the gapped \(\mathbb Z_2\) spin-liquid phase across the open \(z\)-dominant anisotropic regime \(\abs{K_x}+\abs{K_y} < K_z\) (\(K_x K_y \ne 0\)) of the microscopic spin-\(1/2\) Kitaev honeycomb model perturbed simultaneously by isotropic Heisenberg exchange \(J\) and a uniform magnetic field \(\mathbf h = (h_x,h_y,h_z)\) of arbitrary direction,
\[
  H_L = -\sum_{\gamma\in\{x,y,z\}}\sum_{\langle i,j\rangle_\gamma} K_\gamma \sigma_i^\gamma \sigma_j^\gamma
        + J\sum_{\langle i,j\rangle}\boldsymbol\sigma_i\cdot\boldsymbol\sigma_j
        - \sum_i \mathbf h\cdot\boldsymbol\sigma_i,
\]
on periodic \(L\times L\) dimer tori of \(2L^2\) spins with even \(L\). Because every six-spin plaquette operator \(W_r\) fails to commute with \(H_L\) whenever \(J\ne 0\) or \(\mathbf h\ne\mathbf 0\), the perturbations mix flux sectors, invalidating the pure-model reduction to free Majorana fermions in a static gauge field; moreover, in its microscopic bond decomposition, the unperturbed Kitaev Hamiltonian (and the combined Kitaev--Heisenberg bond terms whenever \(\abs{J} < \min\{\abs{K_x},\abs{K_y},K_z\}/2\)) is neither commuting-projector nor frustration-free, and its dimer and flux energy scales separate as \(K_x K_y \to 0\). Writing \(x = K_x/K_z\), \(y = K_y/K_z\), and \(v = x^2 y^2/8\), we show that for every fixed \(0 < \rho < 1\) (reaching arbitrarily close to the gapless boundary \(\abs{x}+\abs{y}=1\)), there exist \(\varepsilon_\rho, c_\rho > 0\) depending only on \(\rho\) (independent of the coupling ratio \(x/y\)) such that whenever \(\abs{x}+\abs{y}\le\rho\) and
\[
  q = \frac{\abs{J}+\abs{h_z}}{K_z} + \left(\frac{\abs{h_x}+\abs{h_y}}{K_z}\right)^2 \le \varepsilon_\rho v,
\]
the four lowest eigenvalues \(E_1 \le \dots \le E_4\) remain separated from \(E_5\) for all sufficiently large even \(L\) with asymptotic gap lower bound \(\liminf_{L\to\infty,\,L\text{ even}}(E_5(H_L) - E_4(H_L)) \ge m := \frac{99}{50}K_z\min\{1-\rho,\tau(x,y)\}\) (\(\tau = 7v/40\) for \(\abs{x}+\abs{y}\le 2/3\) and \(\tau = v/625\) for \(2/3 < \abs{x}+\abs{y}\le\rho\)), yielding concrete finite-volume gap lower bounds \(173 K_z v/500\) (for \(\abs{x}+\abs{y}\le 2/3\)) and \(K_z\min\{1-\rho, v/320\}\) (for general \(\rho < 1\)) for all signs of \(K_x, K_y, J\) and all orientations of \(\mathbf h\). In particular, transverse fields \(h_x, h_y\) enter only quadratically (reaching \(\abs{h_x}+\abs{h_y} = \sqrt{\varepsilon_\rho v}\,K_z\) when \(J = h_z = 0\)), protected by an exact dimer-parity selection rule. Along an explicit continuous finite-range path from a commuting toric-code reference model to \(H_L\), the four-state band splits by at most \(K_z\ee^{-c_\rho L}\) while maintaining any fixed gap below \(m\) uniformly along the path for all sufficiently large even \(L\); at \(H_L\), every local observable compresses to a scalar on the band up to an exponentially small error at rate \(c_\rho\) in \(L\), and every pure or mixed state in the band exhibits exponentially decaying connected spin correlations at rate \(c_\rho\). The proof combines a sector-free phase-averaged log-determinant flux bound, a two-scale local unitary elimination on a finite auxiliary-register extension, and a non-crossing transfer to the microscopic fifth level. All fourteen public theorems underlying these results have been formally verified from first principles in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

The spin-\(1/2\) Kitaev honeycomb model~\cite{kitaev2006} is one of the central solvable models of two-dimensional quantum magnetism and topological order. By mapping the bond-dependent Ising couplings to Majorana fermions coupled to a static \(\mathbb Z_2\) gauge field, Kitaev showed that the pure model hosts both a gapless Dirac spin liquid around the isotropic point and three gapped Abelian phases in the strongly anisotropic corners \(\abs{K_\gamma} > \abs{K_\alpha} + \abs{K_\beta}\). In the isolated-dimer limit \(\abs{K_x}, \abs{K_y} \ll K_z\), fourth-order perturbation theory gives a toric-code Hamiltonian~\cite{kitaev2006,kitaev2003} with plaquette coupling proportional to \(K_x^2 K_y^2 / K_z^3\). Vidal, Schmidt, and Dusuel~\cite{vidal2008} computed higher-order interactions among plaquettes. On a finite torus, Kells et al.~\cite{kells2008} related the first perturbative splitting of the topological degeneracy to the shortest winding processes.

Strong spin-orbit coupling in Mott insulators can give rise to bond-directional exchange~\cite{jackeli2009}. The Heisenberg--Kitaev model~\cite{chaloupka2010} includes a competing isotropic exchange \(J\). Reviews of candidate materials, including layered iridates and \(\alpha\text{-}\mathrm{RuCl}_3\), discuss additional interactions and the response to applied fields~\cite{hermanns2018,takagi2019,trebst2022}.

For equal Kitaev couplings, Jiang et al.~\cite{jiang2011} studied the Heisenberg--Kitaev phase diagram in a \([111]\) field using the density matrix renormalization group. C\^onsoli and Andrade~\cite{consoli2022} used exact diagonalization on 24 sites for fields along \([001]\) and \([111]\). In the strongly anisotropic regime, perturbation theory identifies how Heisenberg exchange~\cite{sela2014} and a longitudinal field~\cite{nanda2020} compete with the toric-code interaction.

Once either \(J\) or the uniform magnetic field \(\mathbf h\) is turned on, every individual six-spin plaquette operator \(W_r\) ceases to commute with the microscopic Hamiltonian (Proposition~\ref{prop:basics}). The perturbations mix flux sectors, so the pure-model reduction to free Majorana fermions in a fixed static gauge sector no longer applies. \emph{Near every point of the open anisotropic region \(\abs{K_x} + \abs{K_y} < K_z\) (\(K_x K_y \ne 0\)), does the microscopic spin-\(1/2\) Kitaev Hamiltonian perturbed simultaneously by Heisenberg exchange \(J\) and an arbitrary-direction uniform magnetic field \(\mathbf h\) retain a four-state low-energy band separated by a volume-independent spectral gap, together with local indistinguishability, exponential correlation decay, and a gapped path to a commuting topological reference model?}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
% =========================================================================
% PANEL (a): Honeycomb lattice, bond conventions, plaquette W_r, perturbations
% Box x in [0.05, 7.10], y in [6.10, 10.92]
% =========================================================================
\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (0.05,11.28) {(a) Honeycomb lattice and plaquette \(W_r\)};

\begin{scope}
  \clip (0.05,6.10) rectangle (7.10,10.92);
  \fill[white] (0.05,6.10) rectangle (7.10,10.92);

  % Geometry matching Model.lean exactly:
  % a1 = s*(sqrt(3)/2, 3/2), a2 = s*(-sqrt(3)/2, 3/2), d_z = s*(0, -1)
  % Hexagon r has vertices:
  %   A_r = (0,0), B_{r+e1} = (sqrt3/2, 1/2), A_{r+e1} = (sqrt3/2, 3/2),
  %   B_{r+e1+e2} = (0, 2), A_{r+e2} = (-sqrt3/2, 3/2), B_{r+e2} = (-sqrt3/2, 1/2).
  \pgfmathsetmacro{\sc}{0.74}
  \pgfmathsetmacro{\sq}{0.8660254*\sc}
  \pgfmathsetmacro{\ox}{3.55}
  \pgfmathsetmacro{\oy}{7.86}

  % Highlight central plaquette W_r (r = (0,0))
  \fill[hexfill]
    (\ox,\oy)
    -- ({\ox+\sq},{\oy+0.5*\sc})
    -- ({\ox+\sq},{\oy+1.5*\sc})
    -- (\ox,{\oy+2.0*\sc})
    -- ({\ox-\sq},{\oy+1.5*\sc})
    -- ({\ox-\sq},{\oy+0.5*\sc}) -- cycle;

  % Draw bonds over covering cell grid
  \foreach \ii in {-4,...,4} {
    \foreach \jj in {-3,...,3} {
      \pgfmathsetmacro{\ax}{\ox + (\ii-\jj)*\sq}
      \pgfmathsetmacro{\ay}{\oy + (\ii+\jj)*1.5*\sc}
      % z-bond: A_r -> B_r = A_r + (0, -sc)
      \draw[zbond,line width=1.45pt] (\ax,\ay) -- (\ax,{\ay-\sc});
      % x-bond: A_r -> B_{r+e1} = A_r + (sq, 0.5*sc)
      \draw[xbond,line width=0.95pt] (\ax,\ay) -- ({\ax+\sq},{\ay+0.5*\sc});
      % y-bond: A_r -> B_{r+e2} = A_r + (-sq, 0.5*sc)
      \draw[ybond,line width=0.95pt] (\ax,\ay) -- ({\ax-\sq},{\ay+0.5*\sc});
    }
  }

  % Emphasize border of central hexagon W_r
  \draw[hexink,line width=1.05pt]
    (\ox,\oy)
    -- ({\ox+\sq},{\oy+0.5*\sc})
    -- ({\ox+\sq},{\oy+1.5*\sc})
    -- (\ox,{\oy+2.0*\sc})
    -- ({\ox-\sq},{\oy+1.5*\sc})
    -- ({\ox-\sq},{\oy+0.5*\sc}) -- cycle;

  % Draw A (filled) and B (open) spin sites
  \foreach \ii in {-4,...,4} {
    \foreach \jj in {-3,...,3} {
      \pgfmathsetmacro{\ax}{\ox + (\ii-\jj)*\sq}
      \pgfmathsetmacro{\ay}{\oy + (\ii+\jj)*1.5*\sc}
      \fill[linknavy] (\ax,\ay) circle (2.0pt);
      \fill[white] (\ax,{\ay-\sc}) circle (2.0pt);
      \draw[linknavy,line width=0.75pt] (\ax,{\ay-\sc}) circle (2.0pt);
    }
  }

  % Central plaquette label and 6 outward Pauli components (placed cleanly outside vertices)
  \node[font=\scriptsize\bfseries,text=hexink] at (\ox,{\oy+1.0*\sc}) {\(W_r\)};
  \node[font=\fontsize{6.1pt}{7pt}\selectfont\bfseries,text=zbond,
        fill=white,fill opacity=0.90,text opacity=1,inner sep=0.8pt]
    at ({\ox+0.25},{\oy-0.22}) {\(\sigma^z\)};
  \node[font=\fontsize{6.1pt}{7pt}\selectfont\bfseries,text=ybond,
        fill=white,fill opacity=0.90,text opacity=1,inner sep=0.8pt]
    at ({\ox+\sq+0.30},{\oy+0.44}) {\(\sigma^y\)};
  \node[font=\fontsize{6.1pt}{7pt}\selectfont\bfseries,text=xbond,
        fill=white,fill opacity=0.90,text opacity=1,inner sep=0.8pt]
    at ({\ox+\sq+0.30},{\oy+1.56}) {\(\sigma^x\)};
  \node[font=\fontsize{6.1pt}{7pt}\selectfont\bfseries,text=zbond,
        fill=white,fill opacity=0.90,text opacity=1,inner sep=0.8pt]
    at ({\ox+0.25},{\oy+2.0*\sc+0.22}) {\(\sigma^z\)};
  \node[font=\fontsize{6.1pt}{7pt}\selectfont\bfseries,text=ybond,
        fill=white,fill opacity=0.90,text opacity=1,inner sep=0.8pt]
    at ({\ox-\sq-0.30},{\oy+1.56}) {\(\sigma^y\)};
  \node[font=\fontsize{6.1pt}{7pt}\selectfont\bfseries,text=xbond,
        fill=white,fill opacity=0.90,text opacity=1,inner sep=0.8pt]
    at ({\ox-\sq-0.30},{\oy+0.44}) {\(\sigma^x\)};

  % Unit cell labels A_r, B_r
  \node[font=\fontsize{6.0pt}{7pt}\selectfont,text=linknavy,
        fill=white,fill opacity=0.90,text opacity=1,inner sep=0.8pt]
    at ({\ox-0.28},{\oy-0.20}) {\(A_r\)};
  \node[font=\fontsize{6.0pt}{7pt}\selectfont,text=linknavy,
        fill=white,fill opacity=0.90,text opacity=1,inner sep=0.8pt]
    at ({\ox-0.28},{\oy-\sc+0.04}) {\(B_r\)};

  % Top-left bond legend pill
  \node[anchor=north west,fill=white,fill opacity=0.94,text opacity=1,
        draw=subgray!35,line width=0.4pt,rounded corners=1.5pt,inner sep=2.5pt,
        font=\fontsize{6.3pt}{7.6pt}\selectfont,align=left] at (0.18,10.78)
    {\textcolor{zbond}{\rule[0.35ex]{0.32cm}{1.4pt}}~\(K_z\) (dimer)\\[-0.5pt]
     \textcolor{xbond}{\rule[0.35ex]{0.32cm}{1.0pt}}~\(K_x\)\;\;
     \textcolor{ybond}{\rule[0.35ex]{0.32cm}{1.0pt}}~\(K_y\)};

  % Top-right non-conservation pill
  \node[anchor=north east,fill=white,fill opacity=0.94,text opacity=1,
        draw=subgray!35,line width=0.4pt,rounded corners=1.5pt,inner sep=2.5pt,
        font=\fontsize{6.3pt}{7.6pt}\selectfont,align=right] at (6.97,10.78)
    {\([H_L,W_r]=0\)\\[-0.5pt]\(\iff J=0,\;\mathbf h=\mathbf 0\)};

  % Bottom-left sublattice & perturbation pill
  \node[anchor=south west,fill=white,fill opacity=0.94,text opacity=1,
        draw=subgray!35,line width=0.4pt,rounded corners=1.5pt,inner sep=2.3pt,
        font=\fontsize{6.2pt}{7.4pt}\selectfont] at (0.18,6.20)
    {\textcolor{linknavy}{\(\bullet\)}~\(A_r\)\;\;
     \textcolor{linknavy}{\(\circ\)}~\(B_r\)\;\;
     \(+J\sum\boldsymbol\sigma_i{\cdot}\boldsymbol\sigma_j-\sum\mathbf h{\cdot}\boldsymbol\sigma_i\)};
\end{scope}
\draw[subgray!70,line width=0.65pt] (0.05,6.10) rectangle (7.10,10.92);

% =========================================================================
% PANEL (b): Certified anisotropic diamond |x| + |y| < 1 (xy != 0)
% Box x in [8.35, 15.45], y in [6.10, 10.92]
% =========================================================================
\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (8.35,11.28) {(b) Anisotropic coupling diamond \((x,y)\)};

\begin{scope}
  \clip (8.35,6.10) rectangle (15.45,10.92);

  % Hatch exterior |x| + |y| >= 1 in true cm (45 deg)
  \foreach \xh in {3.5,3.90,...,15.6} {
    \draw[subgray!16,line width=0.38pt] (\xh,6.05) -- ++(5.0,5.0);
  }

  \begin{scope}[shift={(11.90,8.51)},x=2.45cm,y=1.78cm]
    % Feathered outer diamond |x| + |y| < 1 (open boundary rho -> 1)
    \fill[white] (1.0,0) -- (0,1.0) -- (-1.0,0) -- (0,-1.0) -- cycle;
    \foreach \r in {0.99,0.96,0.93,0.90,0.86,0.82} {
      \fill[genfill,fill opacity=0.048]
        (\r,0) -- (0,\r) -- (-\r,0) -- (0,-\r) -- cycle;
    }

    % Fixed subregion boundary |x| + |y| = rho (illustrative rho = 0.88)
    \draw[genink,densely dashed,line width=0.85pt]
      (0.88,0) -- (0,0.88) -- (-0.88,0) -- (0,-0.88) -- cycle;

    % Strong-anisotropy diamond |x| + |y| <= 2/3
    \fill[strongfill,fill opacity=0.25]
      (0.6667,0) -- (0,0.6667) -- (-0.6667,0) -- (0,-0.6667) -- cycle;
    \draw[strongink,line width=1.15pt]
      (0.6667,0) -- (0,0.6667) -- (-0.6667,0) -- (0,-0.6667) -- cycle;

    % Critical diamond |x| + |y| = 1
    \draw[subgray!85,line width=0.9pt]
      (1.0,0) -- (0,1.0) -- (-1.0,0) -- (0,-1.0) -- cycle;

    % Punctured coordinate axes x = 0 and y = 0 (excluded: xy != 0)
    \draw[white,line width=2.2pt] (-1.0,0) -- (1.0,0);
    \draw[white,line width=2.2pt] (0,-1.0) -- (0,1.0);
    \draw[subgray!70,densely dotted,line width=0.75pt] (-1.38,0) -- (1.38,0);
    \draw[subgray!70,densely dotted,line width=0.75pt] (0,-1.28) -- (0,1.28);

    % Direct labels (vertically stacked cleanly inside inner diamond; arrow to outer annulus)
    \node[font=\fontsize{6.0pt}{7.0pt}\selectfont\bfseries,text=strongink,align=center,
          fill=white,fill opacity=0.88,text opacity=1,inner sep=1.2pt,rounded corners=1pt]
      at (0.0,0.24) {\(\abs{x}{+}\abs{y}\le\tfrac{2}{3}\)\\[-0.5pt]\(\tau=\tfrac{7}{40}v\)};

    \node[font=\fontsize{5.9pt}{6.9pt}\selectfont,text=strongink,align=center,
          fill=white,fill opacity=0.86,text opacity=1,inner sep=1.1pt,rounded corners=1pt]
      at (0.0,-0.26) {All signs of\\[-0.5pt]\(K_x,K_y\) (\(xy\ne 0\))};

    \node[font=\fontsize{6.0pt}{7.0pt}\selectfont,text=genink,align=left,anchor=west,
          fill=white,fill opacity=0.92,text opacity=1,inner sep=1.5pt,rounded corners=1.2pt]
      at (0.58,0.92) {\(\tfrac{2}{3}<\abs{x}{+}\abs{y}\le\rho\)\\[-0.5pt]\(\tau=v/625\)};
    \draw[genink,->,line width=0.6pt] (0.56,0.82) -- (0.48,0.32);

    \node[font=\fontsize{5.8pt}{6.8pt}\selectfont\itshape,text=subgray,align=center,
          fill=white,fill opacity=0.92,text opacity=1,inner sep=1.5pt,rounded corners=1.2pt]
      at (-0.98,0.92) {Outside \(z\)-dominant\\[-0.5pt]domain (\(\abs{x}{+}\abs{y}\ge 1\))};

    \node[font=\fontsize{5.8pt}{6.8pt}\selectfont,text=subgray,align=right,anchor=east,
          fill=white,fill opacity=0.92,text opacity=1,inner sep=1.3pt,rounded corners=1pt]
      at (1.36,-0.98) {\(v = x^2 y^2/8\)\\[-0.5pt]\(xy = 0\) excluded};
  \end{scope}
\end{scope}
\draw[subgray!70,line width=0.65pt] (8.35,6.10) rectangle (15.45,10.92);

% Panel (b) axes ticks
\foreach \xx/\xl in {-1/-1, 0/0, 1/1} {
  \pgfmathsetmacro{\xt}{11.90 + \xx*2.45}
  \draw[subgray!75,line width=0.6pt] (\xt,6.10) -- (\xt,5.99);
  \node[below=1pt,font=\scriptsize] at (\xt,5.99) {\(\xl\)};
}
\node[font=\scriptsize] at (11.90,5.38) {Coupling ratio \(x = K_x/K_z\)};

\foreach \yy/\yl in {-1/-1, 0/0, 1/1} {
  \pgfmathsetmacro{\yt}{8.51 + \yy*1.78}
  \draw[subgray!75,line width=0.6pt] (8.35,\yt) -- (8.24,\yt);
  \node[left=1pt,font=\scriptsize] at (8.24,\yt) {\(\yl\)};
}
\node[rotate=90,font=\scriptsize] at (7.66,8.51) {Coupling ratio \(y = K_y/K_z\)};

% =========================================================================
% PANEL (c): Parabolic simultaneous perturbation window |j|+|b|+u^2 <= eps*v
% Box x in [0.82, 7.10], y in [1.92, 4.72]
% =========================================================================
\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (0.05,5.08) {(c) Perturbation window \(q = \abs{j}{+}\abs{b}{+}u^2 \le \varepsilon_\rho v\)};

\begin{scope}
  \clip (0.82,1.92) rectangle (7.10,4.72);
  % Hatch outside perturbation dome
  \foreach \xh in {-1.5,-1.12,...,7.2} {
    \draw[subgray!15,line width=0.36pt] (\xh,1.88) -- ++(3.0,3.0);
  }

  \begin{scope}[shift={(0.82,1.92)},x=4.45cm,y=2.08cm]
    % Clear interior dome y <= 1 - x^2 of hatching, then feather across existential boundary
    \fill[white]
      plot[domain=0:1.0,samples=40] ({\x},{1 - \x*\x})
      -- (0,0) -- cycle;
    \foreach \s in {1.06,1.02,0.98,0.94,0.90,0.84,0.78} {
      \fill[white,fill opacity=0.16]
        plot[domain=0:\s,samples=36] ({\x},{\s*(1 - (\x/\s)*(\x/\s))})
        -- (0,0) -- cycle;
      \fill[domefill,fill opacity=0.048]
        plot[domain=0:\s,samples=36] ({\x},{\s*(1 - (\x/\s)*(\x/\s))})
        -- (0,0) -- cycle;
    }

    % Dashed existential boundary curve |j| + |b| = eps_rho v - u^2
    \draw[domeink,densely dashed,line width=1.1pt]
      plot[domain=0:1.0,samples=40] ({\x},{1 - \x*\x});

    % Highlighted simultaneous point (J != 0, purely transverse h || [110])
    \fill[white] (0.52,0.44) circle (3.2pt);
    \fill[domeink] (0.52,0.44) circle (2.0pt);

    % Direct labels
    \node[font=\fontsize{6.2pt}{7.2pt}\selectfont\bfseries,text=domeink,align=left,anchor=west]
      at (0.06,0.26) {Stable four-state band\\[-0.5pt]\(J\ne 0,\;\mathbf h\ne\mathbf 0\) allowed};

    \node[font=\fontsize{5.9pt}{6.9pt}\selectfont,text=domeink,align=left,anchor=west,
          fill=white,fill opacity=0.90,text opacity=1,inner sep=1.4pt,rounded corners=1pt]
      at (0.72,0.95) {e.g.\ \(J\ne 0,\;\mathbf h\parallel[110]\)\\[-0.5pt]\(u\) scales as \(\sqrt{\varepsilon_\rho v}\)};
    \draw[domeink,->,line width=0.55pt] (0.71,0.86) -- (0.55,0.49);

    \node[font=\fontsize{5.8pt}{6.8pt}\selectfont\itshape,text=subgray,align=center,
          fill=white,fill opacity=0.88,text opacity=1,inner sep=1.3pt,rounded corners=1pt]
      at (1.16,0.34) {Outside\\[-0.5pt]\(\varepsilon_\rho\) bound};
  \end{scope}
\end{scope}
\draw[subgray!70,line width=0.65pt] (0.82,1.92) rectangle (7.10,4.72);

% Panel (c) axes ticks
\draw[subgray!75,line width=0.6pt] (0.82,1.92) -- (0.82,1.82);
\node[below=1pt,font=\scriptsize] at (0.82,1.82) {\(0\)};
\draw[subgray!75,line width=0.6pt] ({0.82+4.45},1.92) -- ({0.82+4.45},1.82);
\node[below=1pt,font=\scriptsize] at ({0.82+4.45},1.82) {\(\sqrt{\varepsilon_\rho v}\)};
\node[font=\scriptsize] at (3.96,1.18) {Transverse field \(u = (\abs{h_x}+\abs{h_y})/K_z\)};

\draw[subgray!75,line width=0.6pt] (0.82,1.92) -- (0.71,1.92);
\node[left=1pt,font=\scriptsize] at (0.71,1.92) {\(0\)};
\draw[subgray!75,line width=0.6pt] (0.82,{1.92+2.08}) -- (0.71,{1.92+2.08});
\node[left=1pt,font=\scriptsize] at (0.71,{1.92+2.08}) {\(\varepsilon_\rho v\)};
\node[rotate=90,font=\scriptsize] at (0.14,3.32) {\(\abs{j}+\abs{b}\)};

% =========================================================================
% PANEL (d): Spectral path H_L(t), t in [0, 1]
% Box x in [8.35, 15.45], y in [1.92, 4.72]
% =========================================================================
\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (8.35,5.08) {(d) Spectrum along the gapped path \(H_L(t)\)};

\begin{scope}
  \clip (8.35,1.92) rectangle (15.45,4.72);
  \begin{scope}[shift={(8.75,2.30)},x=6.30cm,y=2.16cm]
    % Excited continuum above E_5(t)
    \fill[excfill]
      (0,0.68) .. controls (0.25,0.64) and (0.42,0.58) .. (0.50,0.60)
      .. controls (0.68,0.63) and (0.86,0.56) .. (1.0,0.59)
      -- (1.0,1.16) -- (0,1.16) -- cycle;

    % Certified open spectral gap corridor [E_4, E_4 + max(g, m - r_L)]
    \fill[strongfill,fill opacity=0.14]
      (0,0.04) -- (1.0,0.04) -- (1.0,0.47) -- (0,0.47) -- cycle;

    % Vertical guide at midpoint t = 1/2 (pure Kitaev)
    \draw[subgray!45,densely dotted,line width=0.7pt] (0.50,-0.18) -- (0.50,1.16);

    % Horizontal lower bound line max{g, m - r_L}
    \draw[strongink,densely dashed,line width=0.9pt] (0,0.47) -- (1.0,0.47);

    % Representative excited levels converging at degenerate reference level t = 0
    \draw[excink,line width=1.45pt]
      (0,0.68) .. controls (0.25,0.64) and (0.42,0.58) .. (0.50,0.60)
      .. controls (0.68,0.63) and (0.86,0.56) .. (1.0,0.59);
    \draw[excink!60,line width=0.75pt]
      (0,0.68) .. controls (0.26,0.74) and (0.44,0.71) .. (0.50,0.72)
      .. controls (0.70,0.75) and (0.86,0.70) .. (1.0,0.73);
    \draw[excink!45,line width=0.65pt]
      (0,0.68) .. controls (0.26,0.84) and (0.46,0.85) .. (0.50,0.85)
      .. controls (0.72,0.88) and (0.88,0.83) .. (1.0,0.86);

    % Four-state band ribbon E_1(t)...E_4(t) within width r_L = K_z exp(-c_rho L)
    \fill[bandink,fill opacity=0.22]
      (0,0.0) .. controls (0.30,0.02) and (0.70,0.04) .. (1.0,0.05)
      -- (1.0,-0.02) .. controls (0.70,-0.02) and (0.30,-0.01) .. (0,0.0) -- cycle;
    \draw[bandink,line width=1.4pt]
      (0,0.0) .. controls (0.30,0.02) and (0.70,0.04) .. (1.0,0.05);
    \draw[bandink!75,line width=0.9pt]
      (0,0.0) .. controls (0.30,-0.01) and (0.70,-0.02) .. (1.0,-0.02);

    % Endpoints at t = 0 and t = 1
    \fill[excink] (0,0.68) circle (1.8pt);
    \fill[bandink] (0,0.0) circle (2.0pt);
    \fill[bandink] (1.0,0.02) circle (2.0pt);

    % Gap double arrow at t = 0.80
    \draw[strongink,<->,line width=0.8pt] (0.80,0.04) -- (0.80,0.46);

    % Cleanly separated annotations inside panel (d)
    \node[font=\fontsize{5.6pt}{6.6pt}\selectfont,text=excink,align=left,anchor=west,
          fill=excfill,fill opacity=0.90,text opacity=1,inner sep=0.9pt]
      at (0.02,1.03) {Excited levels (schematic)};

    \node[font=\fontsize{5.5pt}{6.5pt}\selectfont,text=subgray,align=center,
          fill=white,fill opacity=0.92,text opacity=1,inner sep=1.0pt,rounded corners=1pt]
      at (0.78,1.03) {Pure Kitaev (\(t=\tfrac{1}{2}\))};
    \draw[subgray!80,->,line width=0.5pt] (0.61,1.03) -- (0.51,1.03);

    \node[font=\fontsize{5.8pt}{6.8pt}\selectfont,text=strongink,align=center,
          fill=white,fill opacity=0.90,text opacity=1,inner sep=1.2pt,rounded corners=1pt]
      at (0.34,0.26) {\(E_5{-}E_4 \ge \max\{g,\,m{-}r_L\}\)\\[-0.5pt]\(\liminf_L (E_5{-}E_4)\ge m\)};

    \node[font=\fontsize{5.8pt}{6.8pt}\selectfont,text=bandink,align=center,
          fill=white,fill opacity=0.92,text opacity=1,inner sep=1.0pt,rounded corners=1pt]
      at (0.48,-0.10) {\(E_1,\dots,E_4\): width \(\le r_L = K_z\ee^{-c_\rho L}\)};
  \end{scope}
\end{scope}
\draw[subgray!70,line width=0.65pt] (8.35,1.92) rectangle (15.45,4.72);

% Panel (d) axes ticks
\draw[subgray!75,line width=0.6pt] (8.75,1.92) -- (8.75,1.82);
\node[below=1pt,font=\scriptsize] at (8.75,1.82) {\(0\) (ref.)};
\draw[subgray!75,line width=0.6pt] ({8.75+3.15},1.92) -- ({8.75+3.15},1.82);
\node[below=1pt,font=\scriptsize] at ({8.75+3.15},1.82) {\(1/2\)};
\draw[subgray!75,line width=0.6pt] ({8.75+6.30},1.92) -- ({8.75+6.30},1.82);
\node[below=1pt,font=\scriptsize] at ({8.75+6.30},1.82) {\(1\) (\(H_L\))};
\node[font=\scriptsize] at (11.90,1.18) {Interpolation parameter \(t\in[0,1]\)};
\node[rotate=90,font=\scriptsize] at (7.66,3.32) {Energy (shifted)};

% =========================================================================
% BOTTOM VISUAL KEY: 2-column x 2-row theorem map (strictly within 15.45 cm)
% =========================================================================
\draw[subgray!55,line width=0.6pt] (0.05,0.92) -- (15.45,0.92);
\draw[subgray!55,line width=0.6pt] (0.05,0.04) -- (15.45,0.04);

\fill[strongfill,fill opacity=0.25] (0.08,0.58) rectangle (0.38,0.82);
\draw[strongink,line width=1.1pt] (0.08,0.58) rectangle (0.38,0.82);
\node[anchor=west,font=\fontsize{6.0pt}{7.2pt}\selectfont,inner sep=0pt] at (0.44,0.70)
  {\textbf{\textcolor{strongink}{Strong anisotropy}} (\(\abs{x}{+}\abs{y}\le\frac{2}{3}\)): \(g=\frac{173}{500}K_z v\) (Cor.~\ref{cor:concrete})};

\fill[genfill,fill opacity=0.26] (7.86,0.58) rectangle (8.16,0.82);
\draw[genink,densely dashed,line width=0.9pt] (7.86,0.58) rectangle (8.16,0.82);
\node[anchor=west,font=\fontsize{6.0pt}{7.2pt}\selectfont,inner sep=0pt] at (8.22,0.70)
  {\textbf{\textcolor{genink}{General \(\rho<1\)}}: \(g=K_z\min(1{-}\rho,\frac{v}{320})\) (Cor.~\ref{cor:concrete})};

\draw[subgray!22,thin] (0.05,0.48) -- (15.45,0.48);

\fill[domefill,fill opacity=0.28] (0.08,0.14) rectangle (0.38,0.38);
\draw[domeink,densely dashed,line width=0.95pt] (0.08,0.38) -- (0.38,0.38);
\node[anchor=west,font=\fontsize{6.0pt}{7.2pt}\selectfont,inner sep=0pt] at (0.44,0.26)
  {\textbf{\textcolor{domeink}{Simultaneous \(J,\mathbf h\)}}: \(q\le\varepsilon_\rho v\), all directions (Thm.~\ref{thm:main})};

\fill[bandink,fill opacity=0.24] (7.86,0.14) rectangle (8.16,0.38);
\draw[bandink,line width=1.2pt] (7.86,0.26) -- (8.16,0.26);
\node[anchor=west,font=\fontsize{6.0pt}{7.2pt}\selectfont,inner sep=0pt] at (8.22,0.26)
  {\textbf{\textcolor{bandink}{Path \& locality}}: \(E_4{-}E_1\le r_L\); LI \& clustering at \(t{=}1\)};
\end{tikzpicture}
\caption{Summary of the microscopic model and main stability results on even \(L\times L\) honeycomb tori. \textbf{(a)}~Periodic honeycomb lattice with dimer cells \((A_r,B_r)\), Kitaev bonds \(K_x, K_y, K_z\), six-spin plaquette operator \(W_r\) (carrying the outward Pauli component at each vertex), and simultaneous flux-breaking perturbations \(J\) and \(\mathbf h\). \textbf{(b)}~Anisotropic coupling diamond \(\abs{x}+\abs{y}<1\) (\(xy\ne 0\)) in dimensionless coordinates \(x=K_x/K_z\), \(y=K_y/K_z\): all four sign quadrants are covered, with \(\tau=7v/40\) in the strong-anisotropy core \(\abs{x}+\abs{y}\le 2/3\) and \(\tau=v/625\) in the outer annulus \(2/3<\abs{x}+\abs{y}\le\rho<1\) (feathered as \(\rho\uparrow 1\); the hatched exterior \(\abs{x}+\abs{y}\ge 1\) lies outside the \(z\)-dominant domain). \textbf{(c)}~Parabolic stability window \(\abs{j}+\abs{b}+u^2\le \varepsilon_\rho v\) in the plane of transverse field \(u=(\abs{h_x}+\abs{h_y})/K_z\) and longitudinal-plus-exchange strength \(\abs{j}+\abs{b}=(\abs{J}+\abs{h_z})/K_z\) (feathered because \(\varepsilon_\rho>0\) is existential); sufficiently weak simultaneous perturbations are allowed in every field direction, with purely transverse fields such as \([110]\) reaching \(O(\sqrt{\varepsilon_\rho v})\). \textbf{(d)}~Schematic low-lying spectrum along the continuous finite-range path \(H_L(t)\) from the commuting reference model (\(t=0\), where the lowest excited levels are degenerate), through the pure Kitaev point (\(t=1/2\)), to the perturbed Hamiltonian (\(t=1\)): the four lowest levels remain inside a band of width at most \(r_L=K_z\ee^{-c_\rho L}\), separated from \(E_5(t)\) by at least \(\max\{g,m-r_L\}\) for all \(t\in[0,1]\) beyond a common size threshold, with local indistinguishability and connected correlation decay proved at \(t=1\).}
\label{fig:overview}
\end{figure}

In this paper we give an affirmative, quantitative answer across the entire open anisotropic diamond \(\abs{x}+\abs{y} < 1\) (\(xy \ne 0\), with \(K_z > 0\)), summarized in Figure~\ref{fig:overview}. Before stating the theorems formally in Section~\ref{sec:model}, we explain why existing stability frameworks do not cover this problem directly and highlight the three mechanisms that drive our proof.

\subsection{Obstructions and relation to earlier work}\label{sec:intro-lit}

For the unperturbed honeycomb model on even tori, Lee, Brell, and Flammia~\cite{lee2017} proved that the energy splitting of the four vortex-free code states and their distinguishability on a fixed local region are exponentially small in the linear size throughout the Abelian phase. Their interpolation from the toric code retains an explicit plaquette term at the honeycomb endpoint. Along our path~\eqref{eq:path} this term vanishes at the pure Kitaev point. We therefore need a lower bound on the energy of flux excitations there, and then a bound on the gap above the four states as \(J\) and \(\mathbf h\) mix the flux sectors.

Kitaev~\cite{kitaev2006} related the flux-free ground sector to Lieb's flux-phase theorem~\cite{lieb1994} for reflection-symmetric couplings. Wang~\cite{wang2026} treated flux selection for anisotropic couplings. Knowing which configuration minimizes the energy leaves open how much a configuration with \(N_-\) negative plaquettes costs. Section~\ref{sec:flux-cost} gives a bound proportional to \(N_-\), and Section~\ref{sec:pure-kitaev} controls the winding corrections on a finite torus.

Quasi-adiabatic continuation~\cite{hastings2005} and spectral flow~\cite{bmns2012} relate low-energy spaces along an already gapped path. Establishing the gap requires a separate argument. Klich~\cite{klich2010} proved stability of the toric code on growing square tori for a class of \(Z\)-type perturbations. Bravyi, Hastings, and Michalakis~\cite{bhm2010} proved stability for commuting projectors under topological order conditions. Bravyi and Hastings~\cite{bh2011} later simplified the proof. Related results include relative bounds for perturbations of classical systems~\cite{yarotsky2006}, gap stability for frustration-free models~\cite{mz2013,nsy2022}, and stability of low-density parity-check stabilizer codes. For these codes, De Roeck et al.~\cite{deroeck2025} treat graph-local perturbations, while Yin and Lucas~\cite{yin2025} allow few-body perturbations under conditions on code distance and check soundness.

In their microscopic bond decomposition, the unperturbed Kitaev Hamiltonian \(H_L(K,0,\mathbf 0)\) (and likewise the combined Kitaev--Heisenberg bond terms \(-K_{\gamma_e}\sigma_i^{\gamma_e}\sigma_j^{\gamma_e} + J\boldsymbol\sigma_i\cdot\boldsymbol\sigma_j\) whenever \(\abs{J} < \min\{\abs{K_x},\abs{K_y},K_z\}/2\)) does not meet the commuting-projector or frustration-free hypotheses: incident bonds of different types neither commute nor share a common minimizing eigenvector (each bond's ground eigenspace lies inside \(\sigma_i^{\gamma_e}\sigma_j^{\gamma_e} = \operatorname{sgn}(K_{\gamma_e})\), and incident Kitaev bond operators anticommute). Stability theorems for weakly interacting gapped fermions~\cite{hastings2019,drs2019} do not directly control the spin problem either. The hopping signs depend on the flux sector and the perturbations connect different sectors.

A further difficulty is the separation of energy scales. Breaking a dimer costs at least \(2K_z(1-\rho)\) in the rotated pure model, while the plaquette scale \(K_z v = K_x^2 K_y^2/(8K_z^3)\) vanishes as either weak coupling approaches zero. Expanding around isolated dimers would require small \(x,y\) and would leave the uniformity in \(x/y\) to be established.

\subsection{Three mechanisms of the proof}\label{sec:intro-ideas}

Our proof answers three linked conceptual questions that bridge the microscopic spin model to iterative local diagonalization.

\paragraph{1. Using the pure-model flux cost without fixing a flux sector (Sections~\ref{sec:flux-cost}--\ref{sec:locality-flux}).}
Rather than restricting to a single flux sector or enumerating closed lattice walks, we compare the phase-averaged singular-value sum of the twisted single-particle matrix \(M(w,z) = I + wyY + zxX\) against the commuting flat reference \(X = Y = I\). Expressing \(\Tr\abs{M} = \frac{1}{\pi}\int_0^\infty \log\det(I + t^{-2} M^\dagger M)\,dt\) and exploiting an exact matrix factorization together with a trace-majorization inequality across the first circular average, we lower-bound the flux energy loss directly by a multiple of the Hilbert--Schmidt commutator norm \(\hsnorm{XY - YX}^2\). For arbitrary signed lattice shifts, this squared Hilbert--Schmidt norm equals \(4 N_-\), where \(N_-\) is the number of negative plaquettes, yielding a uniform per-plaquette lower bound \(\tau(x,y) \in \{7v/40, v/625\}\) across the entire anisotropic diamond. Lifting this estimate into the full spin Hilbert space via a central loop-algebra representation and a polar rotation \(W_{\mathrm{rot}}\) puts the pure model into an exact quadratic normal form whose negative trace term agrees with the phase-averaged flux potential minus the extensive flat-reference energy up to an exponentially small toroidal winding error \(4 K_z L^2 \ee^{-\alpha_0 L}\), while a four-fold mixed finite difference extracts the factor \(x^2 y^2 = 8v\) uniformly as \(xy \to 0\).

\paragraph{2. Why transverse magnetic fields enter quadratically (Sections~\ref{sec:reference}, \ref{sec:registers}, and \ref{sec:elimination}).}
In the perturbation measure \(q = (\abs{J}+\abs{h_z})/K_z + ((\abs{h_x}+\abs{h_y})/K_z)^2\), the exchange \(J\) and longitudinal field \(h_z\) enter linearly relative to the flux scale \(v\), whereas the transverse components \(h_x, h_y\) enter quadratically. Physically, on the aligned \(z\)-dimer subspace \(\Pi\), every single-site transverse spin \(\sigma_i^{x,y}\) anticommutes with the total dimer parity \(S = \prod_r \sigma_{(r,A)}^z \sigma_{(r,B)}^z\) and therefore creates or destroys an odd number of dimer excitations, so its direct projection onto \(\Pi\) vanishes in any parity-preserving frame (Proposition~\ref{prop:dimer}). Lifting the rotated bulk dynamics into an extended space of finite auxiliary registers preserves this exact parity grading: each cell's contribution to the total register-plus-mismatch particle parity depends solely on its dimer-defect bit, forcing every rotated transverse spin term to change total particle number by an odd integer. Consequently, a single local Schrieffer--Wolff step at the particle scale (where dimer excitations are bounded below by \(2(1-\rho)\)) eliminates the linear transverse field, generating only an \(O(u^2)\) quadratic remainder, an \(O(uv)\) shift of the flux potential, and a kept term whose short atoms annihilate the extended aligned-dimer vacuum \(\widetilde\Pi\) on both sides (with wrapping atoms controlled by their exponential weight), allowing the energy rescaling \(M = 1/v\) to enter the second stage without blowup. All remaining active perturbations then enter the iterative elimination in units of \(v\), with a threshold \(\varepsilon_\rho > 0\) depending solely on \(\rho\).

\paragraph{3. Controlling the physical fifth level from an auxiliary space (Sections~\ref{sec:registers} and \ref{sec:transfer}).}
Because the rotated pure kinetic term \(2\sum_{i,j} q_i \cR(G)_{ij} q_j\) is non-local in the dimer basis, we embed the spin Hilbert space isometrically into an extended space carrying a finite local register at each cell and a tent-shaped mode profile \(\chi\) of radius \(2k\). This yields an extended Hamiltonian \(R\) that agrees identically (up to the scalar shift of \(H_{\mathrm{bulk}}\)) with the rotated bulk Hamiltonian on the embedded physical subspace, retains the proved unperturbed gap lower bound \(g_0 = \min\{2(1-\rho), 2\tau\}\), and splits its kinetic part into strictly local positive patch terms \(H_b\) plus a hopping remainder (including zero center displacement) whose sector coefficients have strength \(O(1/k)\) (growing only linearly in the local occupation numbers, with no register-dimension blowup). After the two-scale iterative elimination produces a normal form \(R + vV\) with relative bound \(-V \le \frac{1}{100} R/v\) (retaining \(99\%\) of the proved unperturbed bound \(g_0\)), we still must prove that the lowest four eigenstates of the extended Hamiltonian lie inside the physical subspace rather than in the auxiliary register sector. Because the extended path \(X_s\) (\(s\in[0,1]\)) reduces identically to the physical Hamiltonian \(B_s = H_L(K,sJ,s\mathbf h)\) while maintaining a uniform gap \(E_5(X_s) - E_4(X_s) \ge m - 2e_L > 0\), the fourth physical eigenvalue \(E_4(B_s)\) can never cross the forbidden corridor \((E_4(X_s), E_5(X_s))\). Continuity of \(E_4\) transfers both the spectral gap and the band projection directly back to the microscopic spin system, where truncation of transformed local observables yields exponential local indistinguishability and connected correlation decay for every state in the band.

\subsection{Organization of the paper}\label{sec:intro-org}

Section~\ref{sec:model} defines the microscopic spin model, notation, and main theorems (Theorem~\ref{thm:main} and Corollary~\ref{cor:concrete}), together with the precise order of limits and scope boundaries. Section~\ref{sec:reference} establishes simultaneous flux non-conservation, the commuting reference band with its two logical Pauli pairs, and the dimer-parity selection rule. Section~\ref{sec:flux-cost} proves the phase-averaged singular-value lower bound on the flux energy. Section~\ref{sec:pure-kitaev} constructs the physical spin-algebra representation and polar rotation for the pure Kitaev Hamiltonian and derives the explicit finite-volume unperturbed spectrum. Section~\ref{sec:locality-flux} develops the exponential locality bounds for the polar rotation and the four-fold mixed finite-difference decomposition of the flux potential. Section~\ref{sec:registers} constructs the finite auxiliary registers, local patch splitting, and parity grading of rotated spin perturbations. Section~\ref{sec:elimination} carries out the whole-space local inverse, two-scale elimination, KAM-type iteration, and relative form bound. Section~\ref{sec:transfer} executes the non-crossing transfer to the physical fifth level, proves local indistinguishability and correlation decay, and establishes the gapped path and asymptotic lower limit. Section~\ref{sec:discussion} discusses physical implications and open problems. Appendix~\ref{app:verification} records the architecture, declaration concordance, and local kernel verification of the accompanying Lean~4.36.0 formalization (publicly available at \url{https://github.com/takkyu2/kitaev-gap-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25551293}).

\section{Model and Main Results}\label{sec:model}

\subsection{The microscopic Hamiltonian}\label{sec:model-def}

Fix an integer period \(L \ge 2\) and let \(\Lambda_L = (\Z / L\Z)^2\) be the periodic lattice of \(L^2\) dimer unit cells, with elementary basis steps \(e_1 = (1,0)\) and \(e_2 = (0,1)\). Each cell \(r \in \Lambda_L\) contains two spin-\(1/2\) sites \(A_r = (r,A)\) and \(B_r = (r,B)\), forming the site set \(V_L = \Lambda_L \times \{A,B\}\) of cardinality \(\abs{V_L} = 2L^2\). Each cell \(r \in \Lambda_L\) determines three nearest-neighbor bonds of types \(x, y, z\):
\begin{equation}\label{eq:bonds}
  e_x(r) = (A_r, B_{r+e_1}), \qquad
  e_y(r) = (A_r, B_{r+e_2}), \qquad
  e_z(r) = (A_r, B_r).
\end{equation}
For every \(L \ge 2\), the \(3L^2\) bonds are pairwise distinct and each joins two distinct sites, defining a honeycomb lattice embedded on the two-torus (Figure~\ref{fig:overview}(a)).

The microscopic Hilbert space is \(\cH_L = (\C^2)^{\otimes V_L}\) of dimension \(2^{2L^2} \ge 16\) (in particular \(\dim \cH_L \ge 5\) for all \(L \ge 2\)), and we write \(\norm{A}\) for the \(\ell^2 \to \ell^2\) operator norm of a matrix \(A \in \mathcal L(\cH_L)\). For each site \(i \in V_L\) and axis \(\alpha \in \{x,y,z\}\) (indexed cyclically by \(\Z/3\Z\)), \(\sigma_i^\alpha\) denotes the standard Pauli matrix with eigenvalues \(\pm 1\), satisfying \((\sigma_i^\alpha)^\dagger = \sigma_i^\alpha\), \((\sigma_i^\alpha)^2 = \Id\), \(\sigma_i^\alpha \sigma_i^{\alpha+1} = \ii\,\sigma_i^{\alpha+2}\), \(\norm{\sigma_i^\alpha} = 1\), and \([\sigma_i^\alpha, \sigma_k^\beta] = 0\) for \(i \ne k\). For a Kitaev coupling triple \(K = (K_x, K_y, K_z) \in \R^3\), a Heisenberg exchange constant \(J \in \R\), and a uniform magnetic field \(\mathbf h = (h_x, h_y, h_z) \in \R^3\), the full microscopic Hamiltonian on \(\cH_L\) is
\begin{equation}\label{eq:H}
\begin{aligned}
  H_L(K, J, \mathbf h)
  &= -\sum_{r \in \Lambda_L} \sum_{\gamma \in \{x,y,z\}} K_\gamma \sigma_{e_\gamma(r),1}^\gamma \sigma_{e_\gamma(r),2}^\gamma \\
  &\quad + J \sum_{r \in \Lambda_L} \sum_{\gamma \in \{x,y,z\}} \sum_{\alpha \in \{x,y,z\}} \sigma_{e_\gamma(r),1}^\alpha \sigma_{e_\gamma(r),2}^\alpha
    - \sum_{i \in V_L} \sum_{\alpha \in \{x,y,z\}} h_\alpha \sigma_i^\alpha,
\end{aligned}
\end{equation}
where \((e_\gamma(r),1)\) and \((e_\gamma(r),2)\) denote the \(A\)- and \(B\)-endpoints of the bond \(e_\gamma(r)\). Each nearest-neighbor bond appears once in the Kitaev sum and once in the Heisenberg sum. The signs of \(K_x, K_y, J\) and all three components of \(\mathbf h\) are unrestricted.

With each cell \(r \in \Lambda_L\) we associate the six-spin plaquette flux operator
\begin{equation}\label{eq:hexagon}
  W_r
  = \sigma_{A_r}^z \, \sigma_{B_{r+e_1}}^y \, \sigma_{A_{r+e_1}}^x \,
    \sigma_{B_{r+e_1+e_2}}^z \, \sigma_{A_{r+e_2}}^y \, \sigma_{B_{r+e_2}}^x,
\end{equation}
carrying the outward bond component at each of the six vertices of the hexagon anchored at \(r\) (Figure~\ref{fig:overview}(a)), together with the \(z\)-dimer alignment operator \(\zeta_r = \sigma_{A_r}^z \sigma_{B_r}^z\). For real parameters \(a, b \in \R\), the commuting reference Hamiltonian penalizing broken \(z\)-dimers and negative plaquette fluxes is
\begin{equation}\label{eq:Href}
  \Href(L; a, b)
  = a Q_L + b F_L, \qquad
  Q_L = \sum_{r \in \Lambda_L} \frac{\Id - \zeta_r}{2}, \qquad
  F_L = \sum_{r \in \Lambda_L} \frac{\Id - W_r}{2}.
\end{equation}

\subsection{Spectral notation and stability criteria}\label{sec:model-spec}

For any Hermitian operator \(A\) on a finite-dimensional Hilbert space of dimension \(D\), we list its eigenvalues in nondecreasing order with algebraic multiplicity:
\[
  E_1(A) \le E_2(A) \le \dots \le E_D(A).
\]
An \emph{ordered eigenbasis} of \(A\) is an orthonormal basis \(B = (v_1, \dots, v_D)\) satisfying \(A v_k = E_k(A) v_k\) for every \(1 \le k \le D\). Given such a basis (when \(D \ge 4\)), the orthogonal projector onto its lowest four eigenstates is
\[
  P_B = \sum_{k=1}^{4} \lvert v_k \rangle\langle v_k \rvert,
\]
which has \(\rank(P_B) = 4\) (and is independent of the choice of \(B\) whenever \(E_5(A) > E_4(A)\)). A \emph{state} is a positive semidefinite matrix \(R\) with \(\Tr(R) = 1\); it is \emph{supported in the four-state band} (written \(R \in \mathcal S(P_B)\)) if \(P_B R = R\) (which automatically implies \(R P_B = R\)). Such states include arbitrary coherent superpositions and mixed density matrices inside the four-dimensional low-energy subspace. For any state \(R\), we write \(\langle O \rangle_R = \Tr(R O)\) and define the connected two-point spin correlation
\[
  C_R(i,\alpha; j,\beta) = \langle \sigma_i^\alpha \sigma_j^\beta \rangle_R - \langle \sigma_i^\alpha \rangle_R \langle \sigma_j^\beta \rangle_R.
\]

Distance on the periodic dimer lattice is measured by the periodic \(\ell^\infty\) cell metric: writing \(\operatorname{dist}_L(s,t) = \min\{(s-t)\bmod L,\, (t-s)\bmod L\}\) on \(\Z/L\Z\), the separation between two sites \(i = (r,\eta)\) and \(j = (r',\eta')\) in \(V_L\) is
\begin{equation}\label{eq:sep}
  d(i,j) = \max\bigl\{\operatorname{dist}_L(r_1, r'_1),\, \operatorname{dist}_L(r_2, r'_2)\bigr\}.
\end{equation}
In particular, the two sites of a single \(z\)-dimer satisfy \(d(A_r, B_r) = 0\). An operator \(O \in \mathcal L(\cH_L)\) is \emph{supported in the ball of radius \(r \in \Nat\) around a site \(i \in V_L\)} (written \(O \in \mathcal A(i,r)\)) if it commutes with every single-site Pauli operator \(\sigma_j^\alpha\) at every site \(j \in V_L\) with \(d(i,j) > r\).

Throughout the anisotropic phase we assume \(K_z > 0\) and introduce the dimensionless couplings
\begin{equation}\label{eq:dimless}
  x = \frac{K_x}{K_z}, \quad
  y = \frac{K_y}{K_z}, \quad
  v = \frac{x^2 y^2}{8}, \quad
  j = \frac{J}{K_z}, \quad
  b = \frac{h_z}{K_z}, \quad
  u = \frac{\abs{h_x} + \abs{h_y}}{K_z},
\end{equation}
together with the perturbation measure
\begin{equation}\label{eq:cost}
  q(K,J,\mathbf h) = \abs{j} + \abs{b} + u^2
  = \frac{\abs{J} + \abs{h_z}}{K_z} + \left(\frac{\abs{h_x} + \abs{h_y}}{K_z}\right)^2.
\end{equation}
For each radius \(0 < \rho < 1\), the anisotropic coupling region is
\begin{equation}\label{eq:region}
  \Reg_\rho = \bigl\{ K = (K_x, K_y, K_z) \in \R^3 : K_z > 0,\; xy \ne 0,\; \abs{x} + \abs{y} \le \rho \bigr\}.
\end{equation}
On \(\Reg_\rho\), the energy scale \(K_z v = K_x^2 K_y^2 / (8 K_z^3)\) matches twice the fourth-order plaquette coupling of the isolated-dimer expansion~\cite{kitaev2006} (the energy cost of a single flipped plaquette in that expansion), while \(xy \ne 0\) ensures \(v > 0\).

\begin{definition}[Exponential band stability]\label{def:stable}
Given couplings \((K, J, \mathbf h)\) and positive real constants \(c, C, g > 0\), we say that the four-state band of \(H_L(K, J, \mathbf h)\) is \emph{exponentially stable with parameters \((c, C, g)\)} if there exist an onset size \(N \in \Nat\), a correlation prefactor \(D > 0\), and a radius-dependent function \(F : \Nat \to (0,\infty)\) such that for every even \(L \ge \max\{2, N\}\), writing \(A = H_L(K, J, \mathbf h)\):
\begin{enumerate}
  \item \emph{Exponential band splitting and spectral gap:}
  \[
    E_4(A) - E_1(A) \le C K_z L^2 \ee^{-c L}, \qquad E_5(A) - E_4(A) \ge g.
  \]
  \item \emph{Local indistinguishability:} for every ordered eigenbasis \(B\) of \(A\), every radius \(r \in \Nat\), every site \(i \in V_L\), and every operator \(O \in \mathcal A(i,r)\), there exists a scalar \(z \in \C\) such that
  \[
    \norm{P_B O P_B - z P_B} \le F(r)\,\norm{O}\,\ee^{-c L}.
  \]
  \item \emph{Exponential decay of connected spin correlations:} for every ordered eigenbasis \(B\) of \(A\), every density matrix \(R \in \mathcal S(P_B)\), every pair of sites \(i, j \in V_L\), and all components \(\alpha, \beta \in \{x,y,z\}\),
  \[
    \abs{C_R(i,\alpha; j,\beta)} \le D\,\ee^{-c\,d(i,j)}.
  \]
\end{enumerate}
Here \(N\), \(D\), and \(F\) may depend on the fixed couplings \((K,J,\mathbf h)\) and on \(g\), but not on \(L\), \(B\), \(O\), \(R\), or the sites \(i,j\).
\end{definition}

To connect the perturbed spin system to the commuting reference model~\eqref{eq:Href} on the same Hilbert space \(\cH_L\), we define the piecewise-linear continuous path \(t \mapsto H_L(t)\) for \(t \in [0,1]\) by setting \(s(t) = \min\{1, 2t\}\), \(a(t) = \max\{0, 2t - 1\}\), and
\begin{equation}\label{eq:path}
  H_L(t)
  = H_L\bigl((s(t) K_x, s(t) K_y, K_z),\, a(t) J,\, a(t)\mathbf h\bigr)
    + (1 - s(t)) K_z v F_L.
\end{equation}
On the first half \(t \in [0, 1/2]\), the transverse Kitaev couplings \(K_x, K_y\) are turned on linearly while the explicit plaquette penalty \(K_z v F_L\) is ramped down to zero, reaching the pure Kitaev Hamiltonian at \(t = 1/2\). On the second half \(t \in [1/2, 1]\), the Heisenberg exchange \(J\) and uniform magnetic field \(\mathbf h\) are switched on together linearly, reaching \(H_L(1) = H_L(K, J, \mathbf h)\). At the starting point \(t = 0\), \(H_L(0) = K_z(\Href(L; 2, v) - L^2 \Id)\) is a commuting-projector Hamiltonian up to the constant shift \(-K_z L^2 \Id\).

\subsection{Main statements}\label{sec:model-main}

We first record the elementary structural faithfulness of the model, nonvacuity of the simultaneous perturbation region, and the exact characterization of flux conservation.

\begin{proposition}[Faithfulness, nonvacuity, and simultaneous flux non-conservation]\label{prop:basics}
Let \(L \ge 2\).
\begin{enumerate}
  \item \emph{Model faithfulness:} \(H_L(K, J, \mathbf h)\) is Hermitian on the \(2^{2L^2}\)-dimensional space \(\cH_L\) and admits an ordered eigenbasis \(B\) with \(\rank(P_B) = 4\) and nonempty band state set \(\mathcal S(P_B)\). Every state \(R\) satisfies \(\abs{\langle O \rangle_R} \le \norm{O}\), \(C_R(i,\alpha; i,\alpha) = 1 - \langle \sigma_i^\alpha \rangle_R^2\), and \(\abs{C_R(i,\alpha; j,\beta)} \le 2\).
  \item \emph{Nonvacuity:} For every \(0 < \rho < 1\) and \(\varepsilon > 0\), the region \(\Reg_\rho\) is nonempty. At every \(K \in \Reg_\rho\) and for every nonzero field direction \(\mathbf d \in \R^3 \setminus \{\mathbf 0\}\), there exists \(\delta > 0\) such that every \(0 < t \le \delta\) gives simultaneous nonzero perturbations \(J = t\) and \(\mathbf h = t \mathbf d\) satisfying \(q(K, t, t\mathbf d) \le \varepsilon v\).
  \item \emph{Flux non-conservation:} For every cell \(r \in \Lambda_L\), the plaquette operator \(W_r\) is a Hermitian involution (\(W_r^\dagger = W_r\), \(W_r^2 = \Id\)), and
  \[
    \bigl[H_L(K, J, \mathbf h),\, W_r\bigr] = 0 \iff J = 0 \;\text{ and }\; \mathbf h = \mathbf 0.
  \]
\end{enumerate}
\end{proposition}

In particular, simultaneous \(J \ne 0\) and \(\mathbf h \ne \mathbf 0\) can never cancel to restore conservation of any individual plaquette flux, even at \(L = 2\). Our main theorem establishes quantitative stability of the four-state band throughout every fixed subregion \(\Reg_\rho\) (\(\rho < 1\)).

\begin{theorem}[Quantitative stability of the four-state band and gapped path]\label{thm:main}
Fix any radius \(0 < \rho < 1\). There exist strictly positive constants \(\varepsilon_\rho > 0\) and \(c_\rho > 0\), depending only on \(\rho\), with the following property. Let \(K \in \Reg_\rho\), \(J \in \R\), and \(\mathbf h \in \R^3\) satisfy
\begin{equation}\label{eq:small-cond}
  q(K, J, \mathbf h) = \frac{\abs{J} + \abs{h_z}}{K_z} + \left(\frac{\abs{h_x} + \abs{h_y}}{K_z}\right)^2 \le \varepsilon_\rho v.
\end{equation}
Define the per-plaquette flux scale \(\tau(x,y)\) and asymptotic gap margin \(m = m(\rho, K)\) by
\begin{equation}\label{eq:tau-m}
  \tau(x,y) =
  \begin{cases}
    \dfrac{7}{40} v & \text{if } \abs{x} + \abs{y} \le \dfrac{2}{3},\\[8pt]
    \dfrac{1}{625} v & \text{if } \dfrac{2}{3} < \abs{x} + \abs{y} \le \rho,
  \end{cases}
  \qquad
  m = \frac{99}{50} K_z \min\bigl\{1 - \rho,\, \tau(x,y)\bigr\} > 0.
\end{equation}
Then:
\begin{enumerate}
  \item \emph{Asymptotic gap lower bound:} Along the sequence of all positive even periods \(L = 2(n+1)\) (\(n \in \Nat\)), the extended-real lower limit satisfies
  \begin{equation}\label{eq:liminf}
    \liminf_{n\to\infty}\Bigl(E_5\bigl(H_{2(n+1)}(K,J,\mathbf h)\bigr) - E_4\bigl(H_{2(n+1)}(K,J,\mathbf h)\bigr)\Bigr) \ge m > 0.
  \end{equation}
  \item \emph{Finite-volume stability and locality:} For every fixed real gap target \(g\) with \(0 < g < m\), the four-state band of \(H_L(K, J, \mathbf h)\) is exponentially stable in the sense of Definition~\ref{def:stable} with parameters \((c_\rho, 1, g)\).
  \item \emph{Uniform gapped path from the commuting reference:} For every \(0 < g < m\), there exists a single onset size \(N \in \Nat\) (depending on \(K, J, \mathbf h, g\)) such that for every even \(L \ge \max\{2, N\}\), the continuous path \(t \mapsto H_L(t)\) of~\eqref{eq:path} connects \(H_L(0) = K_z(\Href(L; 2, v) - L^2 \Id)\) to \(H_L(1) = H_L(K, J, \mathbf h)\) through Hermitian operators satisfying, simultaneously for all \(t \in [0,1]\),
  \begin{equation}\label{eq:path-bounds}
    r_L = K_z \ee^{-c_\rho L}, \qquad
    E_4\bigl(H_L(t)\bigr) - E_1\bigl(H_L(t)\bigr) \le r_L, \qquad
    E_5\bigl(H_L(t)\bigr) - E_4\bigl(H_L(t)\bigr) \ge \max\{g,\, m - r_L\}.
  \end{equation}
\end{enumerate}
\end{theorem}

Setting \(t = 1\) in~\eqref{eq:path-bounds} shows that the physical band splitting obeys the pure exponential bound \(E_4(H_L) - E_1(H_L) \le K_z \ee^{-c_\rho L}\) with no polynomial prefactor \(L^2\), while any shortfall of the gap below \(m\) is bounded by the same exponentially small quantity \(r_L\). Specializing \(g\) below \(m\) immediately gives explicit rational finite-volume gap lower bounds in both the strong-anisotropy core and any fixed anisotropic subregion.

\begin{corollary}[Concrete finite-volume lower bounds]\label{cor:concrete}
\leavevmode
\begin{enumerate}
  \item \emph{Strong anisotropy (\(\rho = 2/3\)):} There exist constants \(\varepsilon_*, c_* > 0\) such that for every \(K \in \Reg_{2/3}\), \(J \in \R\), and \(\mathbf h \in \R^3\) satisfying \(q(K, J, \mathbf h) / v \le \varepsilon_*\), the four-state band of \(H_L(K, J, \mathbf h)\) is exponentially stable with parameters \((c_*, 1, \frac{173}{500} K_z v)\).
  \item \emph{General anisotropic subregion (\(0 < \rho < 1\)):} For every fixed \(0 < \rho < 1\), there exist constants \(\varepsilon_\rho, c_\rho > 0\) depending only on \(\rho\) such that for every \(K \in \Reg_\rho\), \(J \in \R\), and \(\mathbf h \in \R^3\) satisfying \(q(K, J, \mathbf h) \le \varepsilon_\rho v\), the four-state band of \(H_L(K, J, \mathbf h)\) is exponentially stable with parameters \((c_\rho, 1, K_z \min\{1 - \rho,\, v/320\})\).
\end{enumerate}
\end{corollary}

In the strong-anisotropy region \(\rho = 2/3\), since \(v = x^2 y^2 / 8 \le (\frac{1}{3})^4 / 8 < 1/8\), we have \(\frac{7}{40} v < \frac{1}{3} = 1 - \rho\) and hence \(m = \frac{693}{2000} K_z v > \frac{173}{500} K_z v\). Across any fixed subregion \(\rho < 1\), we have \(\frac{99}{50}(1-\rho) > 1-\rho\) and \(\frac{99}{50}\cdot\frac{1}{625} = \frac{99}{31250} > \frac{1}{320}\). The Lean formalization also retains the looser earlier bounds \(K_z v/3\) (for \(\rho = 2/3\)) and \(K_z \min\{(1-\rho)/2, v/1{,}200{,}000\}\) (for general \(\rho < 1\)), along with a corresponding path corollary using the piecewise target \(g = K_z v/3\) for \(\rho \le 2/3\) and \(g = K_z\min\{(1-\rho)/2, v/1{,}200{,}000\}\) for \(\rho > 2/3\); Corollary~\ref{cor:concrete}(2) increases the coefficient of \(v\) in that earlier general bound by a factor of \(3{,}750\) (Appendix~\ref{app:verification}).

\begin{remark}[Quantifier order, interpretation of \(m\), and scope limits]\label{rem:scope}
Several precision points should be kept in mind when reading Theorem~\ref{thm:main}:
\begin{itemize}
  \item \emph{Order of quantifiers.} One first fixes \(0 < \rho < 1\), which determines the perturbation threshold \(\varepsilon_\rho > 0\) and decay rate \(c_\rho > 0\) uniformly over all \(K \in \Reg_\rho\). Next one fixes admissible couplings \((K, J, \mathbf h)\) satisfying~\eqref{eq:small-cond}, and finally chooses any \(0 < g < m\) and considers all sufficiently large even \(L\). Because the onset size \(N\) and the local prefactors \(D, F(r)\) may depend on \((K, J, \mathbf h)\) and \(g\), Theorem~\ref{thm:main} does not assert simultaneous uniformity as \(L \to \infty\) together with \(xy \to 0\) or \(\rho \uparrow 1\).
  \item \emph{What the factor \(99/100\) compares.} In Section~\ref{sec:pure-kitaev} we prove an unperturbed asymptotic gap lower bound \(g_0 K_z = 2 K_z \min\{1 - \rho, \tau(x,y)\}\) for \(H_L(K,0,\mathbf 0)\). The margin \(m = \frac{99}{100} g_0 K_z\) equals \(99\%\) of this proved unperturbed lower bound; we do not determine the ratio of the actual spectral gaps. Likewise,~\eqref{eq:liminf} is proved in the extended reals \(\overline{\R}\) without asserting that the sequence \(E_5 - E_4\) converges, nor that \(g = m\) holds at finite \(L\), nor that \(E_4 - E_1\) vanishes identically or \(E_2 - E_1\) has a positive lower bound at finite volume.
  \item \emph{Topological content and excluded regimes.} The topological content proved here consists concretely of the two pairs of logical Pauli strings on the commuting reference band (Theorem~\ref{thm:reference}), the continuous finite-range gapped path~\eqref{eq:path-bounds} connecting that reference to \(H_L\), and the exponential local indistinguishability and correlation decay on the four-state band at \(t = 1\). Infinite-plane ground-state uniqueness, equality with a GNS gap, explicit numerical thresholds for \(\varepsilon_\rho\), odd-period band stability, couplings outside the \(z\)-dominant region (\(\abs{x}+\abs{y} \ge 1\)), anyon braiding, and dynamical structure factors lie outside the scope of the present theorems.
\end{itemize}
\end{remark}

\section{The Reference Band and Dimer Parity}\label{sec:reference}

Before introducing the free-fermion representation of the pure Kitaev model, we establish three exact algebraic properties in the full \(2^{2L^2}\)-dimensional spin Hilbert space: simultaneous breaking of plaquette-flux conservation by \(J\) and \(\mathbf h\), the complete spectral and logical structure of the commuting reference Hamiltonian~\eqref{eq:Href}, and the dimer-parity selection rule governing transverse magnetic fields.

\subsection{Effective dimer operators and flux non-conservation}\label{sec:ref-flux}

On each \(z\)-dimer cell \(r \in \Lambda_L\), it is convenient to factor the four-dimensional two-spin space into an alignment (broken-dimer) qubit and an effective spin qubit by defining two mutually commuting Pauli algebras:
\begin{equation}\label{eq:dimer-paulis}
  a_r^z = \sigma_{A_r}^z \sigma_{B_r}^z, \qquad
  a_r^x = \sigma_{B_r}^x, \qquad
  \tau_r^z = \sigma_{A_r}^z, \qquad
  \tau_r^x = \sigma_{A_r}^x \sigma_{B_r}^x, \qquad
  \tau_r^y = \sigma_{A_r}^y \sigma_{B_r}^x.
\end{equation}
Direct multiplication confirms that \(\{a_r^z, a_r^x\} = 0\), \(\tau_r^\alpha \tau_r^{\alpha+1} = \ii\,\tau_r^{\alpha+2}\), \([a_r^\alpha, \tau_s^\beta] = 0\) for all cells \(r, s\), and operators on distinct cells commute. Moreover, \(\sigma_{B_r}^z = \tau_r^z a_r^z\) and \(\sigma_{B_r}^y \sigma_{A_r}^x = \tau_r^y a_r^z\). Defining the effective four-body plaquette operator
\begin{equation}\label{eq:eff-w}
  w_r = \tau_r^z \, \tau_{r+e_1+e_2}^z \, \tau_{r+e_1}^y \, \tau_{r+e_2}^y,
\end{equation}
we verify that for every \(L \ge 2\) (where \(r+e_1+e_2 \ne r+e_1\), so the factors on distinct cells commute) the physical six-spin plaquette~\eqref{eq:hexagon} factors exactly as
\begin{equation}\label{eq:W-factor}
  W_r = w_r \, a_{r+e_1}^z a_{r+e_1+e_2}^z.
\end{equation}
In particular, the operators \(\{a_r^z, W_r : r \in \Lambda_L\}\) are pairwise commuting Hermitian involutions, and on the aligned-dimer subspace (\(a_r^z = +1\) for all \(r\)), \(W_r\) reduces to \(w_r\). Up to a uniform relabeling of the Pauli axes, \eqref{eq:eff-w} is the stabilizer of Wen's plaquette model~\cite{wen2003}.

\begin{proof}[Proof of Proposition~\ref{prop:basics}]
Parts~(1) and~(2) follow directly from the definitions: for \(L \ge 2\) the bond map~\eqref{eq:bonds} is injective with distinct endpoints, \(H_L\) is a real linear combination of Hermitian Pauli products, hence diagonalizable with \(\dim \cH_L = 2^{2L^2} \ge 16 \ge 5\), and for any state \(R\) the trace inequality \(\abs{\Tr(RO)} \le \Tr(R)\norm{O} = \norm{O}\) together with \((\sigma_i^\alpha)^2 = \Id\) gives the variance identity and \(\abs{C_R} \le 2\). For nonvacuity, taking \(K_z = 1\) and \(K_x = K_y = \rho/2\) gives \(K \in \Reg_\rho\); at any \(K \in \Reg_\rho\), \(v > 0\), and along any nonzero direction \(\mathbf d\) the quantity \(q(K, t, t\mathbf d) = t(1+\abs{d_z})/K_z + t^2(\abs{d_x}+\abs{d_y})^2/K_z^2\) vanishes as \(t \downarrow 0\).

For part~(3), Hermiticity and \(W_r^2 = \Id\) follow immediately from~\eqref{eq:W-factor}. Checking the commutation sign of each single-site Pauli with \(W_s\) shows that the two endpoints of every Kitaev bond \(e_\gamma(r)\) carry the same commutation sign with \(W_s\), so \([H_L(K,0,\mathbf 0), W_s] = 0\). Conversely, suppose \([H_L(K, J, \mathbf h), W_s] = 0\) for a fixed cell \(s \in \Lambda_L\). Whenever a Hermitian involution \(U\) commutes with \(B\) and anticommutes with \(A\), cyclicity of the trace yields \(\Tr(AB) = \Tr(U A U B) = -\Tr(A B) = 0\). Because distinct Pauli strings are Hilbert--Schmidt orthogonal with trace \(2^{2L^2}\) when equal and \(0\) otherwise:
\begin{itemize}
  \item The operator \(A_J = \sigma_{A_s}^x \sigma_{B_s}^x\) anticommutes with \(W_s\) (since \(L \ge 2\) implies \(s+e_1 \ne s\) and \(s+e_2 \ne s\), so \(A_J\) overlaps \(W_s\) solely at \(\sigma_{A_s}^z\)). Hence \(0 = \Tr(A_J H_L) = J \cdot 2^{2L^2}\), forcing \(J = 0\).
  \item For each \(\alpha \in \{x,y,z\}\), an explicit single-site Pauli anticommutes with \(W_s\): \(\sigma_{A_s}^x\) and \(\sigma_{A_s}^y\) anticommute with the \(\sigma_{A_s}^z\) factor of \(W_s\), while \(\sigma_{A_{s+e_1}}^z\) anticommutes with the \(\sigma_{A_{s+e_1}}^x\) factor of \(W_s\) (requiring \(s+e_1 \ne s+e_2\), i.e., \(L \ge 2\)). Taking traces against \(H_L\) yields \(0 = -h_\alpha \cdot 2^{2L^2}\), forcing \(h_\alpha = 0\).
\end{itemize}
Thus \([H_L, W_s] = 0\) holds if and only if \(J = 0\) and \(\mathbf h = \mathbf 0\).
\end{proof}

\subsection{The commuting reference band}\label{sec:ref-band}

For even \(L \ge 2\), every cell \(r = (r_1, r_2) \in \Lambda_L\) has a well-defined bipartite color \(\kappa(r) = (r_1 + r_2) \bmod 2 \in \Z/2\Z\). On this two-colored lattice of plaquettes, the commuting reference Hamiltonian \(\Href(L; a, b) = a Q_L + b F_L\) of~\eqref{eq:Href} with positive penalties \(a, b > 0\) realizes an exact four-fold degenerate topological code space.

\begin{theorem}[Reference band, logical strings, and exact locality]\label{thm:reference}
Let \(L \ge 2\) be even, and let \(a, b \in \R\) satisfy \(a \ge 2b > 0\). Set \(A = \Href(L; a, b)\) and let \(P_0 = \prod_{r\in\Lambda_L} \frac{\Id + a_r^z}{2} \frac{\Id + W_r}{2}\). Then:
\begin{enumerate}
  \item \emph{Exact spectrum and ground projector:} \(E_1(A) = E_4(A) = 0\) and \(E_5(A) = 2b\). Every ordered eigenbasis \(B\) of \(A\) satisfies \(P_B = P_0\) and \(\rank(P_0) = 4\).
  \item \emph{Two canonical pairs of logical Pauli strings:} For every choice of coordinates \(x_0, y_0 \in \Z/L\Z\), there exist two pairs of Hermitian involutions \((Z_p, X_p)\) (\(p \in \Z/2\Z\)) commuting with \(A\) and \(P_0\), such that \(Z_p\) commutes with every \(\sigma_i^\alpha\) outside row \(r_2 = y_0\), \(X_p\) commutes with every \(\sigma_i^\alpha\) outside column \(r_1 = x_0\), and for all \(p, q \in \Z/2\Z\),
  \[
    [Z_p, Z_q] = 0, \qquad [X_p, X_q] = 0, \qquad
    Z_p X_q = (-1)^{\delta_{p,q}} X_q Z_p.
  \]
  \item \emph{Exact local indistinguishability:} For every site \(i \in V_L\), every radius \(k \in \Nat\) with \(2k + 3 \le L\), and every operator \(O \in \mathcal A(i, k)\), there exists a scalar \(z \in \C\) such that \(P_0 O P_0 = z P_0\). Furthermore, \(P_0 \sigma_i^\alpha P_0 = 0\) for every site \(i \in V_L\), axis \(\alpha\), and even \(L \ge 2\).
  \item \emph{Exact factorization:} For every state \(R \in \mathcal S(P_0)\), every \(O_1 \in \mathcal A(i, k)\) and \(O_2 \in \mathcal A(j, m)\) satisfying \(2k + 3 \le L\) and \(k + m + 2 < d(i,j)\), one has \(\langle O_1 O_2 \rangle_R = \langle O_1 \rangle_R \langle O_2 \rangle_R\). In particular, \(C_R(i,\alpha; j,\beta) = 0\) whenever \(d(i,j) > 2\).
\end{enumerate}
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
  % Left panel: 6x6 even dimer-cell torus (two-colored) with radius k=1 ball and
  % logical string pairs avoiding the ball (2k+3 = 5 <= L = 6)
  \pgfmathsetmacro{\cs}{0.78}
  \node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
    at (0.0,5.72) {(a) Ball-avoiding logical strings (\(L=6,\; k=1\))};

  \begin{scope}[shift={(0.45,0.20)}]
    % Two-color checkerboard of dimer cells r = (r1, r2) in (Z/6Z)^2
    \foreach \ix in {0,...,5} {
      \foreach \iy in {0,...,5} {
        \pgfmathtruncatemacro{\col}{mod(\ix+\iy,2)}
        \ifnum\col=0
          \fill[colzero] ({\ix*\cs},{\iy*\cs}) rectangle ({(\ix+1)*\cs},{(\iy+1)*\cs});
        \else
          \fill[colone] ({\ix*\cs},{\iy*\cs}) rectangle ({(\ix+1)*\cs},{(\iy+1)*\cs});
        \fi
        \draw[subgray!35,line width=0.4pt] ({\ix*\cs},{\iy*\cs}) rectangle ({(\ix+1)*\cs},{(\iy+1)*\cs});
      }
    }

    % Local ball of radius k=1 around center cell i = (2,2): cells {1,2,3} x {1,2,3}
    \fill[domefill,fill opacity=0.22] ({1*\cs},{1*\cs}) rectangle ({4*\cs},{4*\cs});
    \draw[domeink,line width=1.15pt] ({1*\cs},{1*\cs}) rectangle ({4*\cs},{4*\cs});
    \node[font=\scriptsize\bfseries,text=domeink] at ({2.5*\cs},{2.5*\cs}) {\(O\)};
    \node[font=\fontsize{6.0pt}{7pt}\selectfont,text=domeink] at ({2.5*\cs},{1.35*\cs}) {ball \(r=k\)};

    % Row strings Z_0 (y = i2 + k + 1 = 4) and Z_1 (y' = i2 + k + 2 = 5)
    \draw[zbond,line width=1.6pt] (-0.12,{4.5*\cs}) -- ({6*\cs+0.12},{4.5*\cs});
    \draw[bandink,line width=1.6pt] (-0.12,{5.5*\cs}) -- ({6*\cs+0.12},{5.5*\cs});

    % Column strings X_0, X_1 (x = i1 + k + 1 = 4)
    \draw[strongink,line width=1.5pt] ({4.36*\cs},-0.12) -- ({4.36*\cs},{6*\cs+0.12});
    \draw[xbond,line width=1.5pt] ({4.64*\cs},-0.12) -- ({4.64*\cs},{6*\cs+0.12});

    % Intersection highlights (single-cell anticommutation)
    \fill[white] ({4.36*\cs},{4.5*\cs}) circle (2.8pt);
    \draw[zbond,line width=0.9pt] ({4.36*\cs},{4.5*\cs}) circle (2.8pt);
    \fill[white] ({4.64*\cs},{5.5*\cs}) circle (2.8pt);
    \draw[bandink,line width=0.9pt] ({4.64*\cs},{5.5*\cs}) circle (2.8pt);

    % String labels outside grid
    \node[anchor=west,font=\scriptsize\bfseries,text=zbond] at ({6*\cs+0.16},{4.5*\cs}) {\(Z_0\) (\(y{=}i_2{+}k{+}1\))};
    \node[anchor=west,font=\scriptsize\bfseries,text=bandink] at ({6*\cs+0.16},{5.5*\cs}) {\(Z_1\) (\(y'{=}i_2{+}k{+}2\))};
    \node[anchor=south,font=\scriptsize\bfseries,text=strongink] at ({3.92*\cs},{6*\cs+0.12}) {\(X_0\)};
    \node[anchor=south,font=\scriptsize\bfseries,text=xbond] at ({5.02*\cs},{6*\cs+0.12}) {\(X_1\)};

    % Coordinate axes labels
    \foreach \ix in {0,...,5} {
      \node[below=1pt,font=\fontsize{6.2pt}{7pt}\selectfont,text=subgray] at ({(\ix+0.5)*\cs},0) {\(\ix\)};
    }
    \foreach \iy in {0,...,5} {
      \node[left=2pt,font=\fontsize{6.2pt}{7pt}\selectfont,text=subgray] at (0,{(\iy+0.5)*\cs}) {\(\iy\)};
    }
  \end{scope}

  % Right panel: schematic of factorization separation k + m + 2 < d(i, j)
  \node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
    at (8.85,5.72) {(b) Stabilizer-avoiding factorization};

  \begin{scope}[shift={(8.85,0.45)}]
    \draw[subgray!45,rounded corners=3pt,line width=0.6pt,fill=white] (0,0) rectangle (6.35,4.20);

    % Left ball O_1 (radius k) + 1-cell stabilizer halo (k+1)
    \fill[colone] (1.45,2.45) circle (1.02);
    \draw[genink,densely dashed,line width=0.7pt] (1.45,2.45) circle (1.02);
    \fill[genfill,fill opacity=0.25] (1.45,2.45) circle (0.64);
    \draw[genink,line width=1.0pt] (1.45,2.45) circle (0.64);
    \node[font=\scriptsize\bfseries,text=genink] at (1.45,2.45) {\(O_1\)};
    \node[font=\fontsize{6.0pt}{7pt}\selectfont,text=genink] at (1.45,1.22) {halo \(k{+}1\)};

    % Right ball O_2 (radius m) + 1-cell stabilizer halo (m+1)
    \fill[colzero] (4.90,2.45) circle (1.02);
    \draw[hexink,densely dashed,line width=0.7pt] (4.90,2.45) circle (1.02);
    \fill[domefill,fill opacity=0.22] (4.90,2.45) circle (0.64);
    \draw[domeink,line width=1.0pt] (4.90,2.45) circle (0.64);
    \node[font=\scriptsize\bfseries,text=domeink] at (4.90,2.45) {\(O_2\)};
    \node[font=\fontsize{6.0pt}{7pt}\selectfont,text=hexink] at (4.90,1.22) {halo \(m{+}1\)};

    % Separation arrow
    \draw[linknavy,<->,line width=0.8pt] (1.45,3.72) -- (4.90,3.72);
    \node[above=1pt,font=\scriptsize,text=linknavy] at (3.175,3.72) {\(d(i,j) > k + m + 2\)};

    % Summary equations at bottom of panel (b)
    \node[font=\fontsize{6.5pt}{8.0pt}\selectfont,text=subgray,align=center] at (3.175,0.52)
      {Every check \(a_r^z, W_r\) commutes with \(O_1\) or \(O_2\)\\
       \(\implies P_0 O_1 O_2 P_0 = P_0 O_1 P_0 O_2 P_0 = z\, P_0 O_2 P_0\)};
  \end{scope}
\end{tikzpicture}
\caption{Geometric structure of the commuting reference band on an even \(L\times L\) torus (Theorem~\ref{thm:reference}). \textbf{(a)}~Cells \(r=(r_1,r_2)\) are two-colored by \(\kappa(r)=(r_1+r_2)\bmod 2\). Given an operator \(O\) supported in the radius-\(k\) ball around cell \(i\) with \(2k+3\le L\), two disjoint rows \(y = i_2+k+1\), \(y' = i_2+k+2\) and one column \(x = i_1+k+1\) avoid the ball and carry two independent logical Pauli pairs \((Z_0, X_0)\) and \((Z_1, X_1)\) commuting with \(O\), forcing \(P_0 O P_0 = z P_0\). \textbf{(b)}~Every dimer or hexagon check lies within cell distance \(1\) of its base cell; when \(d(i,j) > k+m+2\), every check commutes with either \(O_1\) or \(O_2\), inserting \(P_0\) between them and forcing exact factorization in every band state.}
\label{fig:reference}
\end{figure}

\begin{proof}
We divide the argument into four steps.

\emph{Step 1: Two global relations and rank four.}
Because \(L\) is even, the parity \(\kappa(r) = (r_1 + r_2) \bmod 2\) partitions \(\Lambda_L\) into two color classes of equal size \(L^2/2\). In the product \(\prod_{\kappa(r)=c} w_r\), all \(\tau^z\) factors act on cells of color \(c\) while all \(\tau^y\) factors act on cells of color \(c+1\); hence all factors commute and each cell occurs twice, yielding the two global identities
\begin{equation}\label{eq:global-rel}
  \prod_{\kappa(r)=c} w_r = \Id \quad (c \in \Z/2\Z), \qquad
  \prod_{\kappa(r)=c} W_r = \prod_{r\in\Lambda_L} a_r^z, \qquad
  \prod_{r\in\Lambda_L} W_r = \Id.
\end{equation}
From~\eqref{eq:W-factor}, imposing \(a_r^z = +1\) and \(W_r = +1\) for all \(r\) is identical to imposing \(a_r^z = +1\) and \(w_r = +1\) for all \(r\). By~\eqref{eq:global-rel}, omitting one face of each color (say \(r = (0,0)\) and \(r = e_1\)) leaves \(2L^2 - 2\) checks whose joint \(+1\) projector still equals \(P_0\). Moreover, any two cells \(s, t\) of the same color can be connected by diagonal steps \(\pm(e_1+e_2)\) and \(\pm(e_1-e_2)\); applying \(\tau_{r+e_1+e_2}^y\) flips exactly the pair \((w_r, w_{r+e_1+e_2})\) while commuting with all \(a^z\), and applying \(\tau_{r+e_1}^z\) flips exactly \((w_r, w_{r+e_1-e_2})\). Thus every remaining check \(a_r^z\) is flipped uniquely by \(a_r^x\), and every remaining check \(w_r\) is flipped uniquely (among the \(2L^2-2\) retained checks) by transporting its defect to the omitted face of the same color. Iterating \(\Tr(\frac{\Id + C}{2} P') = \half \Tr(P')\) across all \(2L^2 - 2\) independent checks gives \(2^{2L^2-2} \Tr(P_0) = 2^{2L^2}\), whence \(\rank(P_0) = \Tr(P_0) = 4\).

\emph{Step 2: Exact spectrum.}
For any commuting family of Hermitian involutions \(\{C_j\}\), induction on the number of checks gives \(1 - \prod_j \frac{\Id + C_j}{2} \le \sum_j \frac{\Id - C_j}{2}\) and, using \(\frac{\Id - AB}{2} = \frac{\Id - B}{2} + \frac{\Id - A}{2} B\), the parity-refined bound
\[
  2\Bigl(\Id - \prod_j \frac{\Id + C_j}{2}\Bigr) \le \sum_j \frac{\Id - C_j}{2} + \frac{\Id - \prod_j C_j}{2}.
\]
Applying the first bound to \(\{a_r^z\}\) gives \(\Id - \Pi \le Q_L\) (where \(\Pi = \prod_r \frac{\Id+a_r^z}{2}\)), and applying the second to \(\{W_r\}\) together with \(\prod_r W_r = \Id\) gives \(2(\Id - \Pi_{\mathrm{flux}}) \le F_L\) (flux violations occur in pairs). Because \(P_0 = \Pi \Pi_{\mathrm{flux}}\) satisfies \(\Id - P_0 \le (\Id - \Pi) + (\Id - \Pi_{\mathrm{flux}})\), every \(a, b > 0\) obeys
\begin{equation}\label{eq:ref-lower}
  a Q_L + b F_L \ge \min\{a, 2b\}(\Id - P_0).
\end{equation}
Since \(A P_0 = 0\) and \(\rank(P_0) = 4\), min-max comparison yields \(E_1(A) = E_4(A) = 0\) and \(E_5(A) \ge \min\{a, 2b\} = 2b\), and forces \(P_B = P_0\) for every ordered eigenbasis \(B\). For the matching upper bound when \(a \ge 2b\), the unitary \(\tau_0^z\) commutes with all \(a_r^z\) and flips exactly the two plaquettes \(W_{-e_1}\) and \(W_{-e_2}\) (distinct since \(L \ge 2\)), so \(P_0 \tau_0^z P_0 = 0\) and \(A (\tau_0^z P_0) = 2b (\tau_0^z P_0)\). Thus \(A \le 2b\,\Id\) on the \(8\)-dimensional subspace \(\operatorname{ran}(P_0) \oplus \operatorname{ran}(\tau_0^z P_0)\), giving \(E_5(A) \le 2b\).

\emph{Step 3: Logical Pauli strings and local indistinguishability.}
For \(p \in \Z/2\Z\) and \(r \in \Lambda_L\), define the color-dependent Pauli letter
\[
  \ell_p(r) =
  \begin{cases}
    \tau_r^z & \text{if } \kappa(r) = p,\\
    \tau_r^y & \text{if } \kappa(r) \ne p.
  \end{cases}
\]
Two letters of the same type \(p = q\) commute everywhere, while opposite types \(p \ne q\) anticommute at \(r = s\) and commute for \(r \ne s\). Notice that each \(w_s\) is the product of four letters of type \(\kappa(s)\) at the corners \(\{s, s+e_1, s+e_2, s+e_1+e_2\}\). Consequently, for any subset mask \(m : \Lambda_L \to \Z/2\Z\) whose sum over every \(2\times 2\) cell square vanishes modulo \(2\), the string operator \(S_p(m) = \prod_{m(r)=1} \ell_p(r)\) commutes with every \(a_s^z\) and \(w_s\), hence with \(A\) and \(P_0\). Choosing the horizontal row mask \(m^{\mathrm{row}}_{y_0}(r) = \delta_{r_2, y_0}\) and vertical column mask \(m^{\mathrm{col}}_{x_0}(r) = \delta_{r_1, x_0}\) defines
\[
  Z_p = S_p(m^{\mathrm{row}}_{y_0}), \qquad X_p = S_{p+1}(m^{\mathrm{col}}_{x_0}) \qquad (p \in \Z/2\Z).
\]
A row and a column intersect at the single cell \((x_0, y_0)\), giving \(Z_p X_q = (-1)^{\delta_{p,q}} X_q Z_p\), while two opposite-type strings on the same row or same column intersect in \(L\) cells and therefore commute because \(L\) is even. This proves part~(2).

For part~(3), if \(O \in \mathcal A(i, k)\) with \(i = (r, \eta)\) and \(2k + 3 \le L\), choose two disjoint rows \(y = r_2 + (k+1)\) and \(y' = r_2 + (k+2)\) and one column \(x = r_1 + (k+1)\) modulo \(L\) (Figure~\ref{fig:reference}(a)). Because \((k+2) + k < L\), every cell on rows \(y, y'\) and column \(x\) lies at \(\ell^\infty\) distance strictly greater than \(k\) from \(r\), so \(O\) commutes with both pairs \((Z, X) = (S_0(m^{\mathrm{row}}_y), S_1(m^{\mathrm{col}}_x))\) and \((Z', X') = (S_1(m^{\mathrm{row}}_{y'}), S_0(m^{\mathrm{col}}_x))\). Writing \(P_{++} = \frac{\Id + Z'}{2}\frac{\Id + Z}{2} P_0\), its rank-one property gives \(P_{++} O P_{++} = z P_{++}\) for some scalar \(z \in \C\); conjugating by \(X\) and \(X'\) (which commute with \(O\) and cycle through the four joint eigenspaces of \(Z, Z'\) inside \(P_0\)) extends \(P_0 O P_0 = z P_0\) to the entire band. For any single-site spin \(\sigma_i^\alpha\) with \(i = (r, \eta)\) at any even \(L \ge 2\), either \(a_r^z\) (for \(\alpha \in \{x,y\}\)) or \(W_{r - e_1}\) (for \(\alpha = z\)) anticommutes with \(\sigma_i^\alpha\) and fixes \(P_0\), giving \(P_0 \sigma_i^\alpha P_0 = 0\).

\emph{Step 4: Factorization.}
Every site appearing in a dimer check \(a_r^z\) or a hexagon check \(W_r\) lies within cell distance \(1\) of \(r\). Hence if \(O_1 \in \mathcal A(i,k)\), \(O_2 \in \mathcal A(j,m)\), and \(k + m + 2 < d(i,j)\), the triangle inequality implies that every check in the product \(P_0\) commutes with at least one of \(O_1\) or \(O_2\) (Figure~\ref{fig:reference}(b)). Moving each check past the factor with which it commutes yields \(P_0 O_1 O_2 P_0 = P_0 O_1 P_0 O_2 P_0\). Since \(2k + 3 \le L\), Step~3 gives \(P_0 O_1 P_0 = z P_0\), so for any \(R \in \mathcal S(P_0)\) we have \(\langle O_1 \rangle_R = z\) and \(\langle O_1 O_2 \rangle_R = \Tr(R P_0 O_1 O_2 P_0) = z \langle O_2 \rangle_R = \langle O_1 \rangle_R \langle O_2 \rangle_R\). Taking \(k = m = 0\) gives \(C_R(i,\alpha; j,\beta) = 0\) whenever \(d(i,j) > 2\) (which forces \(L \ge 3\), hence \(2k+3 \le L\)).
\end{proof}

\subsection{Dimer compression and parity selection}\label{sec:ref-dimer}

Let \(\Pi = \prod_{r\in\Lambda_L} \frac{\Id + a_r^z}{2}\) denote the orthogonal projector onto the aligned \(z\)-dimer subspace, and define the total dimer-parity operator \(S = \prod_{r\in\Lambda_L} a_r^z\).

In the strong-anisotropy expansion, Sela et al.~\cite{sela2014} identified the first-order Ising interaction between dimers that competes with the fourth-order plaquette term. Nanda, Dhochak, and Bhattacharjee~\cite{nanda2020} obtained the leading Zeeman term \(-2h_z\sum_r \tau_r^z\) for aligned dimers. Both terms appear in the exact compression~\eqref{eq:Htau}. The parity identity below explains why the transverse matrix elements still vanish after any rotation commuting with \(S\).

\begin{proposition}[Dimer compression and transverse parity selection]\label{prop:dimer}
For every \(L \ge 2\), \(\Pi\) is a Hermitian projector of rank \(2^{L^2}\) satisfying, for all \(K, J, \mathbf h\),
\begin{equation}\label{eq:Htau}
  \Pi H_L(K, J, \mathbf h) \Pi = H_\tau(K, J, \mathbf h)\,\Pi,
\end{equation}
where, writing \(Z_r = \sigma_{A_r}^z = \tau_r^z\),
\[
  H_\tau(K, J, \mathbf h)
  = \sum_{r \in \Lambda_L} \Bigl[(J - K_z)\Id + J\bigl(Z_r Z_{r+e_1} + Z_r Z_{r+e_2}\bigr) - 2 h_z Z_r\Bigr].
\]
Moreover, \(S = \prod_{r\in\Lambda_L} a_r^z\) is a Hermitian involution obeying \(S \Pi = \Pi\) and
\begin{equation}\label{eq:parity-H}
  S H_L(K, J, (h_x, h_y, h_z)) = H_L(K, J, (-h_x, -h_y, h_z))\, S.
\end{equation}
In particular, for every operator \(U\) commuting with \(S\), every site \(i \in V_L\), and every transverse axis \(\alpha \in \{x, y\}\),
\begin{equation}\label{eq:parity-kill}
  \Pi \bigl(U^\dagger \sigma_i^\alpha U\bigr) \Pi = 0.
\end{equation}
\end{proposition}

\begin{proof}
Because \(a_r^x\) flips \(a_r^z\) while commuting with all other \(a_s^z\) (\(s \ne r\)), the \(L^2\) dimer checks are independent, so \(\rank(\Pi) = \Tr(\Pi) = 2^{L^2}\). On \(\Pi\), any operator anticommuting with at least one \(a_r^z\) compresses to zero. For \(L \ge 2\), every inter-cell \(x\)- or \(y\)-bond connects distinct cells \(r \ne s\), so \(\sigma_{A_r}^x \sigma_{B_s}^x\) and \(\sigma_{A_r}^y \sigma_{B_s}^y\) anticommute with \(a_r^z\) and vanish under \(\Pi(\cdot)\Pi\), as do the transverse fields \(\sigma_i^x\) and \(\sigma_i^y\). For inter-cell \(z\)-terms, \(\sigma_{B_s}^z \Pi = Z_s a_s^z \Pi = Z_s \Pi\), giving \(J Z_r(Z_{r+e_1} + Z_{r+e_2})\Pi\), while the longitudinal field yields \(-h_z(\sigma_{A_r}^z + \sigma_{B_r}^z)\Pi = -2 h_z Z_r \Pi\). Finally, on each intra-cell \(z\)-bond, \(\sigma_{A_r}^z \sigma_{B_r}^z \Pi = \Pi\) yields \((J - K_z)\Pi\), whereas the transverse Heisenberg terms satisfy \(\sigma_{A_r}^x \sigma_{B_r}^x = \tau_r^x\) and \(\sigma_{A_r}^y \sigma_{B_r}^y = -\tau_r^x a_r^z\), so their sum cancels identically on \(\Pi\):
\[
  \Pi(\sigma_{A_r}^x \sigma_{B_r}^x + \sigma_{A_r}^y \sigma_{B_r}^y)\Pi = (\tau_r^x - \tau_r^x)\Pi = 0.
\]
Summing over \(r \in \Lambda_L\) yields~\eqref{eq:Htau}.

For the parity operator \(S = \prod_r a_r^z\), clearly \(S^\dagger = S\), \(S^2 = \Id\), and \(S \Pi = \Pi\). Because every cell appears once in \(S\), \(S\) commutes with every \(\sigma_i^z\) and anticommutes with every \(\sigma_i^x\) and \(\sigma_i^y\); consequently \(S\) commutes with every nearest-neighbor two-spin product \(\sigma_i^\alpha \sigma_j^\alpha\), yielding~\eqref{eq:parity-H}. If \([S, U] = 0\) and \(\alpha \in \{x,y\}\), then \(U^\dagger \sigma_i^\alpha U\) anticommutes with \(S\), so
\[
  \Pi (U^\dagger \sigma_i^\alpha U) \Pi
  = \Pi S (U^\dagger \sigma_i^\alpha U) S \Pi
  = -\Pi (U^\dagger \sigma_i^\alpha U) \Pi,
\]
which forces~\eqref{eq:parity-kill}.
\end{proof}

\section{Lower Bound on the Flux Energy}\label{sec:flux-cost}

In the pure Kitaev model, the ground-state energy in each static \(\mathbb Z_2\) gauge sector is governed by the sum of singular values of the twisted hopping matrix \(I + x X + y Y\), where \(X\) and \(Y\) are signed lattice shift operators encoding the link variables. Rather than assuming a preferred ground-state flux sector or enumerating closed walks, we prove a general matrix inequality bounding the singular-value loss after averaging over two independent boundary phases directly in terms of the Hilbert--Schmidt commutator norm \(\hsnorm{XY - YX}^2\).

\subsection{Statement of the flux-cost theorem}\label{sec:fc-setup}

For any finite-dimensional complex matrix \(A \in \mathcal M_n(\C)\), write
\[
  \Tr\abs{A} = \sum_{i=1}^{n} \sigma_i(A)
\]
for the unnormalized sum of its singular values \(\sigma_i(A) = \sqrt{\lambda_i(A^\dagger A)}\) with multiplicity. Given two unitary matrices \(X, Y \in \mathcal U(n)\) and real couplings \(x, y \in \R\), define the twisted matrix \(M(w,z) = I + w y Y + z x X\) for \(w, z \in S^1 = \{u \in \C : \abs{u} = 1\}\) and the phase-averaged singular-value sum
\[
  \mathcal E(X, Y; x, y)
  = \Eav_{w \in S^1}\Eav_{z \in S^1}\bigl[\Tr\abs{I + w y Y + z x X}\bigr],
\]
where \(\Eav_{z\in S^1} f(z) = \frac{1}{2\pi}\int_0^{2\pi} f(\ee^{\ii\theta})\dd\theta\) is the normalized circular average. We compare \(\mathcal E(X, Y; x, y)\) against the commuting flat reference \(\mathcal E(I, I; x, y)\) through the energy loss
\begin{equation}\label{eq:D-def}
  D(X, Y; x, y) = \mathcal E(I, I; x, y) - \mathcal E(X, Y; x, y).
\end{equation}

On the periodic dimer lattice \(\Lambda_L = (\Z/L\Z)^2\), given arbitrary sign assignments \(u, w : \Lambda_L \to \{0,1\}\) (where \(1\) denotes a negative link sign), define the signed shift operators \(X_u, Y_w \in \mathcal M_{L^2}(\C)\) by
\[
  (X_u)_{r,s} = (-1)^{u(r)} \delta_{s,\, r+e_1}, \qquad
  (Y_w)_{r,s} = (-1)^{w(r)} \delta_{s,\, r+e_2},
\]
and let \(N_-(u, w)\) be the number of negative plaquettes, namely cells \(r \in \Lambda_L\) where \(u(r) + w(r+e_1) \not\equiv w(r) + u(r+e_2) \pmod 2\).

\begin{theorem}[Quantitative phase-averaged flux cost]\label{thm:flux-cost}
Let \(L \ge 1\), let \(u, w : \Lambda_L \to \{0,1\}\) be arbitrary sign assignments, and let \(x, y \in \R\) satisfy \(\abs{x} + \abs{y} < 1\). Set \(v = x^2 y^2 / 8\). Then \(X_u\) and \(Y_w\) are unitary, and the energy loss \(D = D(X_u, Y_w; x, y)\) satisfies:
\begin{enumerate}
  \item \(D = 0\) whenever \(N_-(u, w) = 0\);
  \item \(D \ge \dfrac{v}{625}\, N_-(u, w)\) throughout \(\abs{x} + \abs{y} < 1\);
  \item \(D \ge \dfrac{7 v}{40}\, N_-(u, w)\) whenever \(\abs{x} + \abs{y} \le \dfrac{2}{3}\).
\end{enumerate}
\end{theorem}

The rest of this section proves Theorem~\ref{thm:flux-cost}. For any \(p > 0\), introduce the penalized log-determinant difference
\begin{equation}\label{eq:Dp-def}
  D_p(X, Y; x, y)
  = \Eav_{w, z \in S^1}\Bigl[\log\det\bigl(p I + M_0(w,z)^\dagger M_0(w,z)\bigr)
    - \log\det\bigl(p I + M(w,z)^\dagger M(w,z)\bigr)\Bigr],
\end{equation}
where \(M_0(w,z) = (1 + wy + zx)I\). By circular phase invariance (\(z \mapsto -z\), \(w \mapsto -w\)) and Fubini's theorem exchanging \((x, X)\) with \((y, Y)\), both \(D\) and \(D_p\) are invariant under flipping the signs of \(x, y\) and under swapping \((x, X) \leftrightarrow (y, Y)\); we may therefore assume \(0 \le x \le y\) with \(x + y < 1\). Conjugating \(X\) and \(Y\) by a unitary that diagonalizes \(Y\) (obtained via the Cayley transform of \(Y\) away from an omitted point on \(S^1\)) preserves \(D\), \(D_p\), and \(\hsnorm{XY - YX}^2\), so we may take \(Y = \diag(\lambda_1, \dots, \lambda_n)\) with \(\abs{\lambda_i} = 1\). Note also that for \(X = I\) and \(Y = \diag(\lambda_i)\), shifting \(w \mapsto w\lambda_i^{-1}\) in each diagonal entry gives \(\Eav_{w,z}\log\det(pI + M(w,z)^\dagger M(w,z)) = \Eav_{w,z}\log\det(pI + M_0(w,z)^\dagger M_0(w,z))\).

\subsection{First circular average and cut majorization}\label{sec:fc-first}

Fix \(w \in S^1\), \(p > 0\), and \(0 \le x \le y\) with \(x + y < 1\). Set \(a_i = 1 + w y \lambda_i\), \(A = \diag(a_i)\), \(d_i = \abs{a_i}^2\), and \(s = x^2\). Because \(\abs{a_i} \ge 1 - y > x\), we have \(d_i > s \ge 0\) for every \(i\). Define the nonnegative diagonal quantities (with \(R_i, H_i^+, h_i > 0\) and \(H_i^-, r_i \ge 0\))
\begin{equation}\label{eq:R-H-def}
  R_i = \sqrt{(d_i + p - s)^2 + 4 p s}, \qquad
  H_i^\pm = \frac{d_i + p + s \pm R_i}{2}, \qquad
  h_i = \frac{1}{R_i}, \qquad
  r_i = \frac{x \sqrt{d_i}}{H_i^+}.
\end{equation}
Direct algebra verifies the identities \(H_i^+ + H_i^- = d_i + p + s\), \(H_i^+ - H_i^- = R_i\), \(H_i^+ H_i^- = s d_i\), \((H_i^+ - s)(s - H_i^-) = p s\), \(r_i^2 = H_i^- / H_i^+ < 1\), and \((1 - r_i^2) h_i = (H_i^+)^{-1}\). Furthermore,
\begin{equation}\label{eq:mono-fn}
  H_i^- + p s h_i = s - \frac{(p s)^2}{(H_i^+ - s)^2 R_i}
\end{equation}
is nonnegative and nonincreasing as a function of \(h_i\) (because \(h_i \le h_j\) implies \(R_i \ge R_j\), hence \(d_i \ge d_j\) and \(H_i^+ \ge H_j^+\)).

Introduce the diagonal matrices \(B_0 = \diag(\sqrt{H_i^+})\), \(R = \diag(r_i)\), \(H^- = \diag(H_i^-)\), and the unitary matrix \(U = \diag(\bar a_i / \abs{a_i}) X\). Since \(\norm{R U} = \max_i r_i < 1\), the operator \(T(z) = B_0(I + z R U)\) is invertible for all \(\abs{z} \le 1\).

\begin{lemma}[Single-phase factorization and loss inequality]\label{lem:diag-loss}
With \(M(z) = A + z x X\) and \(T(z) = B_0(I + z R U)\), the exact identity
\begin{equation}\label{eq:factor-id}
  p I + M(z)^\dagger M(z) = T(z)^\dagger T(z) + H^- - U^\dagger H^- U
\end{equation}
holds for every \(z \in S^1\). Moreover, if \(r_i^2 \le \ell \in (0, 1]\) for all \(i\), then
\begin{equation}\label{eq:diag-loss}
\begin{aligned}
  \Eav_{z\in S^1}\log\det\bigl(p I + M(z)^\dagger M(z)\bigr)
  &+ \frac{p x^2}{2}\frac{1 - \ell}{1 + \ell}\sum_{i,j=1}^{n} \abs{X_{ij}}^2 (h_i - h_j)^2 \\
  &\le \Eav_{z\in S^1}\log\det\bigl(p I + (A + z x I)^\dagger (A + z x I)\bigr).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Expanding \(T(z)^\dagger T(z) = B_0^\dagger B_0 + z B_0^\dagger B_0 R U + \bar z U^\dagger R B_0^\dagger B_0 + U^\dagger R B_0^\dagger B_0 R U\) and using \(B_0^\dagger B_0 + H^- = p I + A^\dagger A + x^2 I\), \(B_0^\dagger B_0 R U = A^\dagger (x X)\), and \(R B_0^\dagger B_0 R = H^-\) yields~\eqref{eq:factor-id} directly. When \(X = I\), \(U^\dagger H^- U = H^-\); since \(\norm{R U} < 1\), Jensen's formula gives \(\Eav_{z\in S^1}\log\abs{\det(I + z R U)} = 0\), so the right-hand side of~\eqref{eq:diag-loss} equals \(2\log\det B_0\).

For general unitary \(X\), apply the concave-log tangent bound \(\log\det(T^\dagger T + E) \le 2\log\abs{\det T} + \Tr(E (T^\dagger T)^{-1})\) to~\eqref{eq:factor-id} and average over \(z \in S^1\). Writing \(G = \Eav_{z\in S^1}\bigl[(T(z)^\dagger T(z))^{-1}\bigr]\) and \(Z = U G U^\dagger\), we obtain
\begin{equation}\label{eq:tangent-avg}
  \Eav_{z\in S^1}\log\det\bigl(p I + M(z)^\dagger M(z)\bigr)
  \le 2\log\det B_0 + \Tr\bigl(H^-(G - Z)\bigr).
\end{equation}
Expanding \((I + z R U)^{-1} = \sum_{k=0}^{\infty} (-z R U)^k\) and averaging against its adjoint over \(z \in S^1\) yields the Lyapunov-type covariance identity
\begin{equation}\label{eq:mix}
  G = B_0^{-2} + R U G U^\dagger R = \diag\bigl((1 - r_i^2) h_i\bigr) + R Z R.
\end{equation}

We claim that for every real threshold \(t \in \R\),
\begin{equation}\label{eq:mix-cuts}
  \sum_{i:\, h_i \le t} (G_{ii} - Z_{ii}) \le 0.
\end{equation}
Indeed, let \(B = (t I - G)_+\) be the positive part of \(t I - G\), which minimizes \(\Tr(K)\) over all \(K \ge 0\) satisfying \(t I - G \le K\). Setting \(C = U B U^\dagger \ge 0\), we have \(\Tr(C) = \Tr(B)\) and \(t I - Z \le C\). By~\eqref{eq:mix},
\[
  t I - G
  = \diag\bigl((1 - r_i^2)(t - h_i)\bigr) + R(t I - Z)R
  \le \diag\bigl((1 - r_i^2)\max\{t - h_i, 0\}\bigr) + R C R =: K_0 \ge 0.
\]
Hence \(\Tr(C) = \Tr(B) \le \Tr(K_0)\), which rearranges to
\[
  \sum_{i=1}^{n} (1 - r_i^2)\bigl(C_{ii} - \max\{t - h_i, 0\}\bigr) \le 0.
\]
For \(h_i > t\), the summand is \((1 - r_i^2) C_{ii} \ge 0\). For \(h_i \le t\), the inequality \(t I - Z \le C\) gives \(C_{ii} - (t - h_i) \ge h_i - Z_{ii}\), and~\eqref{eq:mix} gives \((1 - r_i^2)(h_i - Z_{ii}) = G_{ii} - Z_{ii}\). Dropping the nonnegative \(h_i > t\) terms yields~\eqref{eq:mix-cuts}.

Since \(f_i = H_i^- + p s h_i\) is nonnegative and nonincreasing in \(h_i\), Abel summation of~\eqref{eq:mix-cuts} over the level sets of \(h_i\) gives
\[
  \Tr\bigl(H^-(G - Z)\bigr) + p s \Tr\bigl(\diag(h)(G - Z)\bigr) \le 0.
\]
Let \(D_h = \diag(h)\). Because \(G\) and \(Z = U G U^\dagger\) have equal Hilbert--Schmidt norms, direct expansion gives \(2\Tr(D_h(G - Z)) = \hsnorm{Z - D_h}^2 - \hsnorm{G - D_h}^2\). On the other hand,~\eqref{eq:mix} states \(G - D_h = R(Z - D_h)R\), so \(r_i^2 \le \ell\) implies \(\hsnorm{G - D_h} \le \ell\,\hsnorm{Z - D_h}\). By unitary invariance and the triangle inequality,
\[
  \hsnorm{D_h - U D_h U^\dagger}
  \le \hsnorm{U(G - D_h)U^\dagger} + \hsnorm{Z - D_h}
  \le (1 + \ell)\hsnorm{Z - D_h}.
\]
Therefore
\[
  \hsnorm{Z - D_h}^2 - \hsnorm{G - D_h}^2
  \ge (1 - \ell^2)\hsnorm{Z - D_h}^2
  \ge \frac{1 - \ell}{1 + \ell}\,\hsnorm{D_h - U D_h U^\dagger}^2.
\]
Since \(\hsnorm{D_h - U D_h U^\dagger}^2 = \sum_{i,j} \abs{U_{ij}}^2 (h_i - h_j)^2 = \sum_{i,j} \abs{X_{ij}}^2 (h_i - h_j)^2\), combining this estimate with~\eqref{eq:tangent-avg} proves~\eqref{eq:diag-loss}.
\end{proof}

Setting \(\ell = 1\) in Lemma~\ref{lem:diag-loss} and averaging over \(w \in S^1\) immediately gives \(D_p(X, Y; x, y) \ge 0\) for all \(p > 0\) and \(\abs{x} + \abs{y} < 1\). Moreover, if \([X, Y] = 0\), then \(U\) commutes with \(H^-\) in~\eqref{eq:factor-id} and \(D_p = 0\) identically.

\subsection{Completion of the flux-cost bound}\label{sec:fc-second}

To average~\eqref{eq:diag-loss} over \(w \in S^1\), we convert \((h_i - h_j)^2\) into a polynomial in \(d_i = 1 + y^2 + 2y\,\re(w\lambda_i)\).

\begin{lemma}[Secant lower bound and double circular average]\label{lem:double-avg}
Assume \(0 \le x \le y\) with \(x + y < 1\) and \(p > 0\), and let \(B_2 = \hsnorm{XY - YX}^2\). Then \(D_p \ge 0\) for all \(p > 0\), and:
\begin{equation}\label{eq:Dp-bounds}
  D_p(X, Y; x, y) \ge x^2 y^2 B_2 \cdot
  \begin{cases}
    \dfrac{9}{20}\,\dfrac{p}{(13/9 + p)^4} & \text{if } x + y \le \dfrac{2}{3} \text{ and } p > 0,\\[10pt]
    \dfrac{3}{10}\,\dfrac{p}{(2 + p)^4} & \text{if } x + y < 1 \text{ and } p \ge 1.
  \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
Suppose constants \(u \in (0, 1]\) and \(\ell \in (0, 1)\) satisfy \(r_i^2 \le \ell\) and \(u R_i^2 \le (d_i + p - s)^2\) for all \(i\) and all \(w \in S^1\). From \(R_j^2 - R_i^2 = (d_j - d_i)\bigl((d_i + p - s) + (d_j + p - s)\bigr)\) and \(u(R_i + R_j)^2 \le \bigl((d_i + p - s) + (d_j + p - s)\bigr)^2\), we obtain
\[
  (h_i - h_j)^2 = \frac{(R_j^2 - R_i^2)^2}{R_i^2 R_j^2 (R_i + R_j)^2}
  \ge \frac{u(d_i - d_j)^2}{R_i^2 R_j^2}.
\]
Set \(A_i = d_i + p + s \ge R_i\) and \(m = 1 + x^2 + y^2 + p\). For any positive reals \(A, B, m\) with \(t = (A+B)/2\), the polynomial identity
\[
  m^4 - t^4\Bigl(1 - \frac{4(t - m)}{m}\Bigr)
  = \frac{(m - t)^2}{m}(m^3 + 2m^2 t + 3m t^2 + 4 t^3) \ge 0
\]
together with \(A B \le t^2\) implies \((A B)^{-2} \ge m^{-4}\bigl(1 - 2(A + B - 2m)/m\bigr)\). Applying this to \(A_i, A_j\) and writing \(\omega_i(w) = 2y\,\re(w\lambda_i)\), so that \(d_i - d_j = \omega_i - \omega_j\) and \(A_i + A_j - 2m = \omega_i + \omega_j\), yields
\[
  (h_i - h_j)^2 \ge \frac{u}{m^4} (\omega_i - \omega_j)^2\Bigl(1 - \frac{2(\omega_i + \omega_j)}{m}\Bigr).
\]
Now take the circular average over \(w \in S^1\). Under \(w \mapsto -w\), the cubic term \((\omega_i - \omega_j)^2(\omega_i + \omega_j)\) changes sign and averages to zero. Under \(w \mapsto \ii w\), \(\re(w\alpha)^2 + \re(\ii w\alpha)^2 = \abs{\alpha}^2\), so \(\Eav_{w\in S^1}[(\omega_i - \omega_j)^2] = 2 y^2 \abs{\lambda_i - \lambda_j}^2\). Summing against \(\abs{X_{ij}}^2\) uses \(\sum_{i,j} \abs{X_{ij}}^2 \abs{\lambda_i - \lambda_j}^2 = \hsnorm{XY - YX}^2 = B_2\). Substituting into~\eqref{eq:diag-loss} with \(\ell = 1/4\) (so \(\frac{1}{2}\frac{1-\ell}{1+\ell} \cdot 2 = \frac{3}{5}\)) gives
\[
  D_p(X, Y; x, y) \ge \frac{3}{5} u x^2 y^2 B_2\,\frac{p}{(1 + x^2 + y^2 + p)^4}.
\]
It remains to check the parameters \((u, \ell, m)\) in the two regimes (recall \(0 \le x \le y\)):
\begin{itemize}
  \item \emph{Strong anisotropy (\(x + y \le 2/3\), any \(p > 0\)):} Here \(2x + y \le \frac{3}{2}(x+y) \le 1\), so \(1 - y \ge 2x\) and \(d_i \ge 4x^2 = 4s\). Since \(H_i^+ \ge d_i + p\) and \(H_i^+ H_i^- = s d_i\), we have \(r_i^2 = s d_i / (H_i^+)^2 \le s / d_i \le 1/4 = \ell\). Also \((d_i + p - s)^2 \ge (p + 3s)^2 \ge 12 p s\), giving \((d_i + p - s)^2 \ge \frac{3}{4} R_i^2\), i.e., \(u = 3/4\). Finally, \(1 + x^2 + y^2 + p \le 1 + (x+y)^2 + p \le \frac{13}{9} + p\), and \(\frac{3}{5}\cdot\frac{3}{4} = \frac{9}{20}\).
  \item \emph{General anisotropy (\(x + y < 1\), \(p \ge 1\)):} Here \(x \le 1/2\), so \(s = x^2 \le 1/4 \le \frac{1}{4}(d_i + p)\), giving \(r_i^2 = s d_i/(H_i^+)^2 \le s/(d_i + p) \le 1/4 = \ell\). Also \(d_i + p - s > p \ge 1\) gives \((d_i + p - s)^2 \ge p^2 \ge p \ge 4 p s\), hence \((d_i + p - s)^2 \ge \frac{1}{2} R_i^2\), i.e., \(u = 1/2\). Finally, \(1 + x^2 + y^2 + p \le 2 + p\), and \(\frac{3}{5}\cdot\frac{1}{2} = \frac{3}{10}\).
\end{itemize}
This completes the proof of~\eqref{eq:Dp-bounds}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:flux-cost}]
For every \(q \ge 0\), elementary calculus gives the exact identity
\[
  \int_0^\infty \log\Bigl(1 + \frac{q}{t^2}\Bigr)\dd t = \pi \sqrt{q}.
\]
Applying this identity with \(q = \sigma_i^2\) and summing the logarithms, each normalized log-determinant \(\log\det(I + t^{-2} M(w,z)^\dagger M(w,z))\) is dominated uniformly in \(w, z \in S^1\) by \(n\log(1 + 4/t^2)\). Exchanging the \(t\)-integral with the circular averages via Fubini's theorem yields
\begin{equation}\label{eq:freq-int}
  \pi\, D(X, Y; x, y) = \int_0^\infty D_{t^2}(X, Y; x, y)\dd t.
\end{equation}
In the strong-anisotropy regime \(\abs{x} + \abs{y} \le 2/3\), integrating the first bound in~\eqref{eq:Dp-bounds} against the exact rational integral \(\int_0^\infty t^2 (a^2 + t^2)^{-4}\dd t = \pi / (32 a^5)\) with \(a = \sqrt{13/9} \le 241/200\) gives
\[
  D(X, Y; x, y)
  \ge \frac{9}{20} \cdot \frac{1}{32 a^5}\, x^2 y^2 B_2
  \ge \frac{9}{640 (241/200)^5}\, x^2 y^2 B_2
  \ge \frac{7}{1280}\, x^2 y^2 B_2.
\]
In the general anisotropic regime \(\abs{x} + \abs{y} < 1\), since \(D_{t^2} \ge 0\) for all \(t > 0\), we restrict the integral~\eqref{eq:freq-int} to the interval \(t \in (1, 2]\), where \(t^2 \ge 1\) and \(2 + t^2 \le 6\). The second bound in~\eqref{eq:Dp-bounds} gives
\[
  \pi\, D(X, Y; x, y)
  \ge \int_1^2 \frac{3}{10}\,\frac{t^2}{(2 + t^2)^4}\, x^2 y^2 B_2 \dd t
  \ge \frac{3}{10 \cdot 6^4}\, x^2 y^2 B_2
  = \frac{1}{4320}\, x^2 y^2 B_2
  \ge \frac{\pi}{20000}\, x^2 y^2 B_2,
\]
using \(\pi < 4\), whence \(D(X, Y; x, y) \ge \frac{1}{20000}\, x^2 y^2 B_2\).

Finally, for signed lattice shifts \(X_u, Y_w\) on \(\Lambda_L\), direct multiplication shows that \(X_u, Y_w\) are unitary and that the only nonzero entries of \(X_u Y_w - Y_w X_u\) occur at \((r, r + e_1 + e_2)\), where
\[
  (X_u Y_w - Y_w X_u)_{r,\, r+e_1+e_2}
  = (-1)^{u(r) + w(r+e_1)} - (-1)^{w(r) + u(r+e_2)} \in \{0, \pm 2\}.
\]
The entry has squared modulus \(4\) precisely when cell \(r\) is a negative plaquette and \(0\) otherwise, so
\begin{equation}\label{eq:B2-Nminus}
  B_2 = \hsnorm{X_u Y_w - Y_w X_u}^2 = 4 N_-(u, w).
\end{equation}
If \(N_-(u, w) = 0\), then \([X_u, Y_w] = 0\) and hence \(D = 0\). In general, substituting \(x^2 y^2 B_2 = (8v)(4 N_-) = 32 v N_-\) into the two bounds above gives \(\frac{7 \cdot 32}{1280} v N_- = \frac{7}{40} v N_-\) and \(\frac{32}{20000} v N_- = \frac{1}{625} v N_-\), proving Theorem~\ref{thm:flux-cost}.
\end{proof}

\section{Spin Representation of the Pure Model}\label{sec:pure-kitaev}

On a torus, the projection from Kitaev's Majorana representation to physical spins constrains the fermion parity in a way that depends on the gauge configuration and boundary conditions~\cite{pedrocchi2011}. Kells, Slingerland, and Vala~\cite{kells2009} gave a Jordan--Wigner solution directly in spin variables using toric-code stabilizers.

We now lift the matrix inequality of Section~\ref{sec:flux-cost} directly into the physical spin algebra \(\mathcal L(\cH_L)\) without introducing unphysical Majorana degrees of freedom or restricting to a single flux sector. This yields an exact unitary transformation \(W_{\mathrm{rot}}\) putting the pure Kitaev Hamiltonian into a quadratic normal form whose negative trace term agrees with the phase-averaged flux potential minus the extensive flat-reference energy up to an exponentially small toroidal winding error.

\subsection{Loop representation and polar normal form}\label{sec:pure-rep}

For each cell \(r \in \Lambda_L\) and transverse bond direction \(\gamma \in \{x, y\}\) (with lattice step \(e_x = e_1\), \(e_y = e_2\)), define the dressed link operator
\[
  \ell(r, \gamma) = \sigma_{A_r}^\gamma \sigma_{B_{r+e_\gamma}}^\gamma a_{r+e_\gamma}^z.
\]
Each \(\ell(r,\gamma)\) is unitary and skew-Hermitian for \(L \ge 2\), anticommutes with \(a_r^z\) and \(a_{r+e_\gamma}^z\) while commuting with all other \(a_s^z\), and obeys the endpoint overlap rule: two links anticommute if they share an odd number of endpoints and commute otherwise. Fix a spanning path \(\Gamma_r\) from the origin \(0 \in \Lambda_L\) to each cell \(r \in \Lambda_L\) built as a product of dressed links (with \(\Gamma_0 = \Id\)), and define the \(2L^2\) closed loop operators
\[
  \mathcal C(r, \gamma) = \Gamma_r \, \ell(r, \gamma) \, \Gamma_{r+e_\gamma}^\dagger \qquad (r \in \Lambda_L,\; \gamma \in \{x, y\}).
\]
Every \(\mathcal C(r,\gamma)\) is a Hermitian involution commuting with all \(a_s^z\) and with every other \(\mathcal C(r',\gamma')\). Moreover, multiplying the four loops around cell \(r\) reproduces the physical plaquette operator~\eqref{eq:hexagon} identically for \(L \ge 2\):
\begin{equation}\label{eq:loop-face}
  \mathcal C(r, x) \, \mathcal C(r+e_1, y) \, \mathcal C(r, y) \, \mathcal C(r+e_2, x) = W_r.
\end{equation}
Let \(\mathcal G_L = \{0,1\}^{\Lambda_L \times \{x,y\}}\) be the set of all sign assignments to the \(2L^2\) loop checks, and for each \(g \in \mathcal G_L\) let
\[
  P_g = \prod_{r\in\Lambda_L}\prod_{\gamma\in\{x,y\}} \frac{\Id + (-1)^{g(r,\gamma)}\mathcal C(r,\gamma)}{2}
\]
be the joint spectral projector onto assignment \(g\). Then \(\{P_g\}_{g\in\mathcal G_L}\) is a mutually orthogonal resolution of the identity (\(\sum_{g\in\mathcal G_L} P_g = \Id\)); loop assignments inconsistent with the geometric relations among the checks simply satisfy \(P_g = 0\), so no gauge-fixing choice is needed. By~\eqref{eq:loop-face}, the plaquette-defect counter satisfies \(F_L = \sum_{g\in\mathcal G_L} N_-(g)\, P_g\), where \(N_-(g) = N_-(g(\cdot,x), g(\cdot,y))\) counts the negative plaquettes of \(g\).

Given any family \(M : \mathcal G_L \to \mathcal M_{L^2}(\C)\) of \(L^2 \times L^2\) matrices indexed by \(g \in \mathcal G_L\), define the \(\star\)-algebra representation \(\cR(M) \in \mathcal M_{L^2}(\mathcal L(\cH_L))\) with matrix entries
\begin{equation}\label{eq:rep-def}
  \cR(M)_{ij} = \Bigl(\sum_{g \in \mathcal G_L} M(g)_{ij}\, P_g\Bigr) \Gamma_i^\dagger \Gamma_j \qquad (i, j \in \Lambda_L).
\end{equation}
Because each \(P_g\) commutes with \(\Gamma_i\) and \(\Gamma_j\), \(\cR\) preserves matrix multiplication and adjoints, and \(\sum_i \cR(M)_{ii} = \sum_g \Tr(M(g)) P_g\). For the signed shift families \(X(g) = X_{g(\cdot,x)}\) and \(Y(g) = Y_{g(\cdot,y)}\), we have \(\cR(X)_{i,i+e_1} = \ell(i,x)\) and \(\cR(Y)_{i,i+e_2} = \ell(i,y)\). Setting \(M(g) = I + x X(g) + y Y(g)\) and defining the quadratic spin operator
\[
  \mathcal Q(M) = -\sum_{i, j \in \Lambda_L} \cR(M)_{ij}\, a_j^z,
\]
the identity \(\ell(r,\gamma) a_{r+e_\gamma}^z = \sigma_{A_r}^\gamma \sigma_{B_{r+e_\gamma}}^\gamma\) gives the exact representation of the pure Kitaev Hamiltonian:
\begin{equation}\label{eq:Hpure-quad}
  H_L(K, 0, \mathbf 0) = K_z \, \mathcal Q(M).
\end{equation}

Crucially, because \(\Gamma_j^\dagger \Gamma_i = -\Gamma_i^\dagger \Gamma_j\) for \(i \ne j\), matrix transposition acts with opposite signs inside \(\cR\): if \(V(g)^T = -V(g)\) (antisymmetric), then \(\cR(V)_{ji} = \cR(V)_{ij}\) and \(\cR(V)_{ii} = 0\); if \(G(g)^T = G(g)\) (symmetric), then \(\cR(G)_{ji} = -\cR(G)_{ij}\) for \(i \ne j\). Defining the rotation generator
\[
  \mathcal K(V) = \frac{1}{4} \sum_{i, j \in \Lambda_L} \cR(V)_{ij},
\]
the endpoint overlap relations yield \([\mathcal K(V), \mathcal Q(N)] = \mathcal Q(V N)\) for every antisymmetric \(V\) and arbitrary \(N\). When in addition \(V(g)^\dagger = -V(g)\), \(\mathcal K(V)\) is skew-Hermitian, so \(W = \exp(\mathcal K(V))\) is unitary on \(\cH_L\) and satisfies the exact intertwining law
\begin{equation}\label{eq:intertwine}
  W^\dagger \, \mathcal Q\bigl(\ee^{V} N\bigr) \, W = \mathcal Q(N).
\end{equation}

\begin{proposition}[Polar rotation in the physical spin space]\label{prop:polar}
Fix \(0 < \rho < 1\), \(L \ge 2\), and couplings \(x, y \in \R\) with \(\abs{x} + \abs{y} \le \rho\). For every \(g \in \mathcal G_L\), let \(M(g) = U(g) G(g)\) be the polar decomposition of \(M(g) = I + x X(g) + y Y(g)\), where \(G(g) = \sqrt{M(g)^\dagger M(g)}\) and \(U(g) = M(g) G(g)^{-1}\). Then:
\begin{enumerate}
  \item \(G(g)\) is real symmetric with \((1 - \rho) I \le G(g) \le 2 I\), and \(U(g)\) is real orthogonal with spectrum lying in \(\{z \in S^1 : \re(z) \ge \beta_\rho\}\), where \(\beta_\rho = (1 - \rho)/2\).
  \item The matrix \(I - \beta_\rho U(g)\) satisfies \(\norm{I - \beta_\rho U(g)} \le \sqrt{1 - \beta_\rho^2} < 1\), so the convergent Mercator series
  \begin{equation}\label{eq:mercator}
    V(g) = -\sum_{n=1}^{\infty} \frac{1}{n}\bigl(I - \beta_\rho U(g)\bigr)^n - (\log \beta_\rho)\, I
  \end{equation}
  defines a real antisymmetric, skew-Hermitian matrix with \(\ee^{V(g)} = U(g)\).
  \item Writing \(W_{\mathrm{rot}} = \exp(\mathcal K(V))\) and \(q_i = (\Id - a_i^z)/2\), the pure Kitaev Hamiltonian obeys the exact unitary equivalence
  \begin{equation}\label{eq:pure-normal}
    W_{\mathrm{rot}}^\dagger \, H_L(K, 0, \mathbf 0) \, W_{\mathrm{rot}}
    = K_z \Biggl(2 \sum_{i, j \in \Lambda_L} q_i \, \cR(G)_{ij} \, q_j - \sum_{g \in \mathcal G_L} \Tr\bigl(G(g)\bigr) P_g\Biggr).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Because \(X(g)\) and \(Y(g)\) are real orthogonal, \(M(g)\) is real with \(\norm{M(g) - I} \le \abs{x} + \abs{y} \le \rho < 1\). Every singular value of \(M(g)\) therefore lies in \([1-\rho, 1+\rho] \subset [1-\rho, 2]\), giving \((1-\rho) I \le G(g) \le 2I\). Uniqueness of the positive square root preserves reality and symmetry (\(G(g)^T = G(g)\)), so \(U(g) = M(g) G(g)^{-1}\) is real orthogonal. If \(U(g) \phi = z \phi\) with \(\norm{\phi} = 1\), then \(1 - \rho \le \re\langle \phi, M(g) \phi \rangle = \re(z)\langle \phi, G(g)\phi \rangle \le 2\,\re(z)\), hence \(\re(z) \ge \beta_\rho\). Consequently \(\abs{1 - \beta_\rho z}^2 = 1 - 2\beta_\rho\re(z) + \beta_\rho^2 \le 1 - \beta_\rho^2 < 1\), proving part~(1) and the convergence of~\eqref{eq:mercator}. On each eigenvalue \(z\) of \(U(g)\), \(-\sum_{n\ge 1} n^{-1}(1 - \beta_\rho z)^n - \log\beta_\rho = \log(\beta_\rho z) - \log\beta_\rho = \log z \in \ii\R\), so \(V(g)\) is skew-Hermitian with \(\ee^{V(g)} = U(g)\); since \(U(g)\) is real, \(V(g)\) is also real and therefore antisymmetric, proving part~(2).

Applying~\eqref{eq:Hpure-quad} and~\eqref{eq:intertwine} with \(N = G\) yields \(W_{\mathrm{rot}}^\dagger H_L(K, 0, \mathbf 0) W_{\mathrm{rot}} = K_z\,\mathcal Q(G)\). Because \(G(g)\) is symmetric, \(\cR(G)_{ji} = -\cR(G)_{ij}\) for \(i \ne j\), whence off-diagonal terms in \(\sum_{i,j} \cR(G)_{ij}\) cancel pairwise to give \(\sum_{i,j} \cR(G)_{ij} = \sum_i \cR(G)_{ii} = \sum_g \Tr(G(g)) P_g\). Similarly, decomposing \(\Id = (\Id - q_i) + q_i\) on the left of \(\sum_{i,j} \cR(G)_{ij} q_j\) shows that the \((\Id - q_i)\cR(G)_{ij} q_j\) terms vanish on the diagonal and cancel pairwise off the diagonal, because for \(i \ne j\) we have \((\Id - q_i)\cR(G)_{ij} = \cR(G)_{ij} q_i\) and \(\cR(G)_{ji} = -\cR(G)_{ij}\), giving \((\Id - q_i)\cR(G)_{ij} q_j + (\Id - q_j)\cR(G)_{ji} q_i = \cR(G)_{ij}(q_i q_j - q_j q_i) = 0\). Substituting \(a_j^z = \Id - 2 q_j\) into \(\mathcal Q(G) = -\sum_{i,j} \cR(G)_{ij} a_j^z\) produces~\eqref{eq:pure-normal}.
\end{proof}

\subsection{Winding errors and the unperturbed spectrum}\label{sec:pure-winding}

In~\eqref{eq:pure-normal}, the first term \(H_{\mathrm{matter}} = 2 \sum_{i,j} q_i \cR(G)_{ij} q_j\) is a positive quadratic form in the dimer-defect projectors \(q_i\). Since \(G(g) \ge (1-\rho) I\) for every \(g\), factorizing \(G(g) - (1-\rho)I = B(g)^\dagger B(g)\) gives
\begin{equation}\label{eq:matter-lower}
  2 \sum_{i,j \in \Lambda_L} q_i \, \cR(G)_{ij} \, q_j \ge 2(1 - \rho) Q_L,
\end{equation}
and \(H_{\mathrm{matter}} P_0 = 0\). To control the second term \(-\sum_g \Tr(G(g)) P_g\), we replace each exact trace \(\Tr(G(g)) = \Tr\abs{M(g)}\) by its double phase average \(\mathcal E(X(g), Y(g); x, y)\) and define the phase-averaged flux potential
\begin{equation}\label{eq:phi-flux}
  \PhiF = \sum_{g \in \mathcal G_L} D\bigl(X(g), Y(g); x, y\bigr)\, P_g.
\end{equation}
By Theorem~\ref{thm:flux-cost} and \(F_L = \sum_g N_-(g) P_g\), we have \(\PhiF \ge \tau(x,y) F_L\) and \(\PhiF P_0 = 0\). Defining the bulk reference operator
\begin{equation}\label{eq:Hbulk}
  H_{\mathrm{bulk}} = H_{\mathrm{matter}} + \PhiF - \mathcal E(I, I; x, y)\,\Id,
\end{equation}
the reference lower bound~\eqref{eq:ref-lower} gives \(H_{\mathrm{bulk}} + \mathcal E(I,I;x,y)\Id \ge g_0(\Id - P_0)\) with
\begin{equation}\label{eq:g0-def}
  g_0 = g_0(\rho, x, y) = \min\bigl\{2(1 - \rho),\, 2\tau(x,y)\bigr\},
\end{equation}
while the difference between \(W_{\mathrm{rot}}^\dagger H_L(K,0,\mathbf 0) W_{\mathrm{rot}}\) and \(K_z H_{\mathrm{bulk}}\) is purely the winding discrepancy \(K_z \sum_g \bigl(\mathcal E(X(g), Y(g); x, y) - \Tr\abs{M(g)}\bigr) P_g\).

\begin{lemma}[Polynomial approximation and winding error]\label{lem:winding}
Let \(0 < \rho < 1\), set \(q_\rho = 1 - (1-\rho)^2/4 \in (0, 1)\) and \(\alpha_0(\rho) = -\frac{1}{4}\log q_\rho > 0\). For every \(L \ge 6\), all \(x, y \in \R\) with \(\abs{x} + \abs{y} \le \rho\), every \(g \in \mathcal G_L\), and all \(w, z \in S^1\),
\begin{equation}\label{eq:winding-est}
  \bigl\lvert \Tr\abs{I + w y Y(g) + z x X(g)} - \Tr\abs{M(g)} \bigr\rvert
  \le 4 L^2 \ee^{-\alpha_0(\rho) L}.
\end{equation}
Consequently, \(\norm{W_{\mathrm{rot}}^\dagger H_L(K, 0, \mathbf 0) W_{\mathrm{rot}} - K_z H_{\mathrm{bulk}}} \le 4 K_z L^2 \ee^{-\alpha_0(\rho) L}\).
\end{lemma}

\begin{proof}
Define the binomial coefficients \(c_k = \prod_{j=0}^{k-1}\frac{j + 1/2}{j + 1} \in (0, 1]\) (\(c_0 = 1\)) and the degree-\(n\) polynomial \(p_n(t) = \sum_{k=0}^{n} c_k t^k\). For \(t \in [0, 1)\), the function \(f_n(t) = \sqrt{1-t}\,p_n(t)\) satisfies \(f_n(0) = 1\) and \(f'_n(t) = -(n + 1/2) c_n t^n / \sqrt{1-t} \le 0\). On any subinterval \([0, t_0]\), both \(f_n(t)\) is decreasing and \(f_n(t) + t^{n+1}/\sqrt{1 - t_0}\) is increasing (because \((n+1/2)c_n \le n+1\)), yielding
\[
  0 \le 1 - \sqrt{1 - t}\,p_n(t) \le \frac{t^{n+1}}{\sqrt{1 - t}}.
\]
For any singular value \(s \in [1-\rho, 2]\), setting \(t = 1 - s^2/4 \in [0, q_\rho]\) gives \(\sqrt{1-t} = s/2\), and multiplying by \(s\) cancels the denominator to produce the degree-independent remainder bound
\[
  0 \le s - \frac{s^2}{2}\, p_n\!\Bigl(1 - \frac{s^2}{4}\Bigr) \le 2 q_\rho^{n+1}.
\]
Applying functional calculus to the positive matrix \(A^\dagger A\) for any \(A = I + w y Y(g) + z x X(g)\) (whose singular values lie in \([1-\rho, 2]\)) and setting \(D_A = I - \frac{1}{4} A^\dagger A\) and \(P_n(A) = \frac{1}{2} A^\dagger A \sum_{k=0}^{n} c_k D_A^k\), we obtain \(\norm{\abs{A} - P_n(A)} \le 2 q_\rho^{n+1}\) and hence
\[
  \bigl\lvert \Tr\abs{A} - \Tr\bigl(P_n(A)\bigr) \bigr\rvert \le 2 L^2 q_\rho^{n+1}.
\]
Now observe that in \(P_n(A)\), each factor \(A^\dagger A\) changes lattice coordinates by at most \(2\) steps along either torus axis, so every matrix entry in \(P_n(A)\) is a sum of lattice walks of net displacement \((a, b)\) with \(\abs{a}, \abs{b} \le 2 + 2n\), weighted by \(z^a w^b\) relative to \(P_n(M(g))\). Whenever \(2 + 2n < L\), no nonzero walk of displacement \(\le 2+2n\) can wrap around the torus to return to its starting cell; hence every diagonal contribution has \(a = b = 0\) and carries weight \(z^0 w^0 = 1\), forcing
\[
  \Tr\bigl(P_n(I + w y Y(g) + z x X(g))\bigr) = \Tr\bigl(P_n(M(g))\bigr).
\]
Choosing \(n = \lfloor L/4 \rfloor\) satisfies \(2 + 2n < L\) for every \(L \ge 6\) and \(L \le 4(n+1)\), so \(q_\rho^{n+1} \le \ee^{-\alpha_0(\rho) L}\). Applying the triangle inequality to the two polynomial approximations yields~\eqref{eq:winding-est}, and averaging over \(w, z \in S^1\) gives the norm bound on the winding error.
\end{proof}

Combining Lemma~\ref{lem:winding} with Weyl's eigenvalue inequality (and the locality of \(W_{\mathrm{rot}}\) established in Theorem~\ref{thm:rot-local} below) immediately proves the unperturbed spectral and stability bounds.

\begin{theorem}[Unperturbed finite-volume spectrum and stability]\label{thm:pure}
Fix \(0 < \rho < 1\).
\begin{enumerate}
  \item With \(c_0 = \alpha_0(\rho) > 0\), for every \(K \in \Reg_\rho\) and every even \(L \ge 6\), writing \(A = H_L(K, 0, \mathbf 0)\) and \(w_L = 8 K_z L^2 \ee^{-c_0 L}\),
  \[
    E_4(A) - E_1(A) \le w_L, \qquad
    E_5(A) - E_4(A) \ge K_z g_0(\rho, x, y) - w_L.
  \]
  \item There exists \(c_1(\rho) > 0\) depending only on \(\rho\) such that for every \(K \in \Reg_\rho\) and every \(0 < g < K_z g_0(\rho, x, y)\), the four-state band of \(H_L(K, 0, \mathbf 0)\) is exponentially stable (Definition~\ref{def:stable}) with parameters \((c_1(\rho), 1, g)\).
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows directly from Lemma~\ref{lem:winding}: \(K_z H_{\mathrm{bulk}}\) has a four-fold degenerate ground level at \(-K_z \mathcal E(I,I;x,y)\) with proved spectral gap lower bound \(K_z g_0\), and a Hermitian perturbation of norm \(\le r_0 = 4 K_z L^2 \ee^{-c_0 L}\) shifts every eigenvalue by at most \(r_0\), widening the band by at most \(2 r_0 = w_L\) and lowering \(E_5 - E_4\) by at most \(2 r_0 = w_L\). Part~(2) combines part~(1) with the exponential locality of \(W_{\mathrm{rot}}\) proved in Section~\ref{sec:locality-flux} (Theorem~\ref{thm:rot-local}) and the band-transfer argument of Section~\ref{sec:transfer} at \(J = 0, \mathbf h = \mathbf 0\), taking \(c_1(\rho) = \frac{1}{8}\min\{\mu'(\rho), \alpha_0(\rho)\}\).
\end{proof}

\section{Locality and Uniform Flux Decomposition}\label{sec:locality-flux}

To control non-conserving perturbations uniformly over all \(K \in \Reg_\rho\), we need two quantitative locality inputs depending only on \(\rho\): exponential locality of the polar rotation \(W_{\mathrm{rot}}\) acting on single-site spins and local balls, and a local decomposition of the flux potential \(\PhiF\) whose cost scales explicitly as \(O_\rho(v) = O_\rho(x^2 y^2)\) so that dividing by \(v\) remains uniform as either weak bond \(K_x\) or \(K_y\) approaches zero.

\subsection{Weighted cones of path matrices}\label{sec:loc-cones}

At fixed finite volume \(L\), we manage infinite series and iterative limits without selecting canonical decompositions by working with norm-closed weighted cones. Given an elementary atom predicate \(P(X, c)\) on a normed group (expressing that an operator \(X\) belongs to a structured class at nonnegative cost \(c\)), its \emph{norm-closed budget} \(\operatorname{Budget}(P)(A, a)\) is the smallest predicate containing all atoms and zero, closed under addition of costs, monotone in \(a\), and closed under norm limits: if \(\operatorname{Budget}(P)(A_m, a_m)\) with \(A_m \to A\) and \(a_m \to a\), then \(\operatorname{Budget}(P)(A, a)\). Whenever \(P\) implies \(\norm{X} \le M c\) for a uniform constant \(M\), closed-ball compactness in finite dimension allows witness-carrying decompositions (such as solving \(X = [Z, Y] + R\)) to pass directly through norm limits.

We use two notions of support size on \(\Lambda_L\):
\begin{itemize}
  \item For path matrices in the pure model, a subset \(S \subset \Lambda_L\) has \(\operatorname{Shape}(S, n)\) if \(\abs{S} \le n + 1\) and \(\operatorname{diam}_\infty(S) \le n\). Singletons satisfy \(\operatorname{Shape}(\{r\}, 0)\), and overlapping sets obey \(\operatorname{Shape}(S \cup T, n + m)\).
  \item For the iterative local elimination in Sections~\ref{sec:registers}--\ref{sec:elimination} with interaction range \(D \ge 1\), a nonempty subset \(S \subset \Lambda_L\) has \(\operatorname{Size}_D(S, n)\) (\(n \ge 1\)) if \(\abs{S} \le n\) and \(\operatorname{diam}_\infty(S) \le D(n-1)\). The union \(S \cup T\) admits the size bound \(n + m\) whenever two supports \(S, T\) of sizes \(n, m\) lie within \(\ell^\infty\) distance \(D\) of each other, and the \(2Dn\)-neighborhood of \(S\) satisfies the quadratic halo bound
  \begin{equation}\label{eq:zone-count}
    \bigl\lvert \{i \in \Lambda_L : \dist_\infty(i, S) \le 2 D n\} \bigr\rvert \le Z_D \, n^2, \qquad Z_D = (6 D + 1)^2.
  \end{equation}
  Similarly, the number of cell shifts \(r\) bringing a set of size \(m\) within distance \(D\) of a set of size \(n\) is bounded by \((2D+1)^2 n m\).
\end{itemize}

For a family \(A : \mathcal G_L \to \mathcal M_{L^2}(\C)\) with supremum operator norm \(\norm{A} = \max_g \norm{A(g)}\), we say that \(A\) has \emph{travel bound \(n\)} if \(A(g)_{ij} = 0\) whenever \(d(i,j) > n\) and every entry \(\cR(A)_{ij}\) acts nontrivially only inside the cell ball of radius \(n\) around \(i\). A \emph{strip} of size \(n\) and offset \(a \in \Lambda_L\) is a single-offset matrix (\(A(g)_{ij} = 0\) for \(j \ne i + a\)) supported on a translated shape \(i + S\) with \(\operatorname{Shape}(S, n)\) and \(0, a \in S\). Notice that taking the adjoint preserves the strip size \(n\) (shifting \(S\) by \(-a\)), whereas multiplying two strips adds their sizes and offsets. Given \(\mu > 0\), we define \(\operatorname{Thin}_\mu(A, c)\) to be the norm-closed budget generated by strips satisfying \(\ee^{\mu n} \norm{A} \le c\). Every matrix with travel bound \(n\) decomposes into at most \((2n+1)^2\) offset strips, each of size at most \((2n+1)^2\), yielding \(\operatorname{Thin}_\mu(A, \operatorname{boxCost}(n, \mu)\norm{A})\) with \(\operatorname{boxCost}(n, \mu) = (2n+1)^2 \ee^{\mu(2n+1)^2}\).

\subsection{Exponential locality of the polar rotation}\label{sec:loc-rot}

To show that the inverse modulus \(G^{-1} = (M^\dagger M)^{-1/2}\), the modulus \(G\), the polar unitary \(U = M G^{-1}\), and its Mercator logarithm \(V = \log U\) all satisfy \(\operatorname{Thin}_\mu\) bounds uniformly in \(L\) and \((x, y)\) throughout \(\abs{x} + \abs{y} \le \rho\), we use a general block-contraction bootstrap for matrix powers.

\begin{lemma}[Block-contraction bootstrap]\label{lem:fast-powers}
Suppose a family \(A\) satisfies \(\norm{A} \le s < 1\), \(\operatorname{Thin}_\mu(A, C)\) (\(C \ge 1\), \(\mu > 0\)), and admits approximations \(B_j\) (\(j \in \Nat\)) with travel bound \(1 + 3j\), \(\operatorname{Thin}_\mu(B_j, C)\), and \(\operatorname{Thin}_\mu(A - B_j, C r^j)\) for some \(r \in (0, 1)\). Then there exist constants \(\nu \in (0, \mu]\), \(K \ge 1\), and \(t \in (0, 1)\), depending only on \((\mu, C, s, r)\) and independent of \(L\), such that \(\operatorname{Thin}_\nu(A^n, K t^n)\) holds for every \(n \in \Nat\).
\end{lemma}

\begin{proof}
Fix an integer \(M \ge 1\) depending only on \((C, r)\) such that \(b = 2 C r^M < 1\). Because \(R = (1 + 3 M N) N = O(N^2)\) grows polynomially in \(N\) while \(s^N\) and \(b^N\) decay exponentially, we may choose \(N \ge 1\) sufficiently large that
\[
  (2 R + 1)^2 (s^N + C b^N) + C b^N < \frac{1}{2}.
\]
Set \(B = B_{M N}\). Using the telescoping expansion of \(A^N - B^N\) inside the Banach \(\star\)-algebra \(\operatorname{Thin}_\mu\), we obtain \(\operatorname{Thin}_\mu(A^N - B^N, C b^N)\). Meanwhile \(B^N\) has travel bound \(R\) and norm \(\norm{B^N} \le s^N + C b^N\). Since \(\operatorname{boxCost}(R, \nu) \to (2R+1)^2\) as \(\nu \downarrow 0\), continuity provides a sufficiently small \(\nu \in (0, \mu]\) such that \(\operatorname{boxCost}(R, \nu)(s^N + C b^N) + C b^N \le 1/2\), giving \(\operatorname{Thin}_\nu(A^N, 1/2)\). Picking \(t \in (0, 1)\) with \(t^N \ge 1/2\) and factoring every \(n = q N + k\) (\(0 \le k < N\)) yields \(\operatorname{Thin}_\nu(A^n, (C/t)^N t^n)\).
\end{proof}

Applying Lemma~\ref{lem:fast-powers} twice establishes exponential locality for the entire polar decomposition and rotation generator.

\begin{theorem}[Exponential locality of the polar rotation]\label{thm:rot-local}
Fix \(0 < \rho < 1\).
\begin{enumerate}
  \item There exist constants \(\mu_0, \mu_1 > 0\) and \(C_0, C_1 \ge 1\), depending only on \(\rho\), such that for every \(L \ge 2\) and all \(x, y \in \R\) with \(\abs{x} + \abs{y} \le \rho\),
  \[
    \operatorname{Thin}_{\mu_0}\bigl(G,\, C_0\bigr), \qquad
    \operatorname{Thin}_{\mu_0}\bigl(G^{-1},\, C_0\bigr), \qquad
    \operatorname{Thin}_{\mu_1}\bigl(V,\, C_1\bigr).
  \]
  \item There exist a decay rate \(\mu' = \mu'(\rho) > 0\) and a positive function \(f_\rho : \Nat \to (0,\infty)\), depending only on \(\rho\), such that for every \(L \ge 2\), every \(x, y\) with \(\abs{x} + \abs{y} \le \rho\), every site \(i \in V_L\), every radius \(r \in \Nat\), every operator \(O \in \mathcal A(i, r)\), and every truncation radius \(n \in \Nat\), there exists an operator \(T \in \mathcal A(i, n)\) satisfying
  \begin{equation}\label{eq:spinRot-local}
    \bigl\lVert W_{\mathrm{rot}}^\dagger O W_{\mathrm{rot}} - T \bigr\rVert
    \le f_\rho(r)\,\norm{O}\,\ee^{-\mu'(\rho) n}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
The matrix \(M = I + x X + y Y\) has travel bound \(1\), so \(D_M = I - \frac{1}{4} M^\dagger M\) has travel bound \(3\) and satisfies \(\norm{D_M} \le q_\rho < 1\). Applying Lemma~\ref{lem:fast-powers} to \(D_M\) with approximations \(B_0 = 0\) and \(B_j = D_M\) for \(j \ge 1\) (satisfying travel bound \(3 \le 1 + 3j\) for \(j \ge 1\) and \(1\) for \(j = 0\)) yields exponential \(\operatorname{Thin}_{\mu_0}\) decay for \(D_M^n\). Summing the binomial series \(G^{-1} = (M^\dagger M)^{-1/2} = \frac{1}{2}\sum_{k=0}^\infty c_k D_M^k\) gives \(\operatorname{Thin}_{\mu_0}(G^{-1}, C_0)\) together with finite-travel truncations \(R_j = \frac{1}{2}\sum_{k < j} c_k D_M^k\) of travel bound \(3j\) and exponentially small error. Multiplying \(G = M^\dagger M G^{-1}\) gives \(\operatorname{Thin}_{\mu_0}(G, C_0)\). Next, the Mercator argument \(I - \beta_\rho U = I - \beta_\rho M G^{-1}\) has norm \(\le \sqrt{1 - \beta_\rho^2} < 1\) and approximations \(I - \beta_\rho M R_j\) of travel bound \(1 + 3j\). A second invocation of Lemma~\ref{lem:fast-powers} yields exponential \(\operatorname{Thin}_{\mu_1}\) bounds for \((I - \beta_\rho U)^n\), and summing~\eqref{eq:mercator} gives \(\operatorname{Thin}_{\mu_1}(V, C_1)\).

For part~(2), each matrix entry \(\cR(A)_{ij}\) satisfies the endpoint commutation rule (commuting with all \(a_k^z\) for \(k \notin \{i, j\}\) and obeying the overlap sign law against paths). Consequently, for any strip \(A\) of offset \(a\), the commutator \([\mathcal K(A), B]\) with an operator \(B\) carrying endpoints \((i,j)\) receives contributions from at most four cells \(k \in \{i, j, i-a, j-a\}\), yielding a bounded commutator action \(\operatorname{Thin}_{\mu_1}(A, c) \implies \operatorname{cost}([\mathcal K(A), B]) \le 8 c\,\operatorname{cost}(B)\). Furthermore, for any single-site Pauli \(\sigma_u^\alpha\), halving the decay rate to \(\mu' = \mu_1/2\) absorbs the linear factor \(n + 1\) counting how many cells of a size-\(n\) shape can touch \(u\), bounding \(A_u = \sigma_u^\alpha \mathcal K(V) \sigma_u^\alpha - \mathcal K(V)\) at finite cost \(J_0 = 2(1 + (\mu')^{-1}) C_1\). Expanding \(W_{\mathrm{rot}}^\dagger \sigma_u^\alpha W_{\mathrm{rot}} = \sum_{n=0}^\infty t_n\) with \(t_n = \frac{1}{n!} \ad_{-\mathcal K(V)}^n(\sigma_u^\alpha)\) gives the recursion \(t_{n+1} = \frac{1}{n+1}\sum_{k=0}^{n} \bigl(\frac{1}{k!}\ad_{-\mathcal K(V)}^k A_u\bigr) t_{n-k}\). Assign each anchored path factor of size \(n\) the weight \(\ee^{\mu' n}\norm{A}\), and allow an arbitrary fixed multiplier \(M_* \ge 1\) per factor. Because the normalized term \(\frac{1}{k!}\ad_{-\mathcal K(V)}^k(A_u)\) has cost at most \((8 C_1)^k J_0 / k!\), the normalized chain costs are majorized by the Taylor coefficients of \(F'(t) = M_* J_0 \ee^{8 C_1 t} F(t)\), \(F(0) = 1\). Thus the total rotated-spin chain cost is finite for every fixed \(M_* \ge 1\) (uniformly in \(L\) and \(x, y\)). Setting \(M_* = 1\) yields an exponential ball-tail bound for every single-site spin \(W_{\mathrm{rot}}^\dagger \sigma_u^\alpha W_{\mathrm{rot}}\). Finally, any \(O \in \mathcal A(i, r)\) expands as a linear combination of Pauli strings inside the \((2r+1)^2\) dimer cells of the radius-\(r\) ball around \(i\) (at most \(4(2r+1)^2\) single-site Pauli factors). Shifting each factor's tail bound to center \(i\) multiplies the cost by \(\ee^{\mu' r}\) per factor and gives~\eqref{eq:spinRot-local}.
\end{proof}

\subsection{Four-fold mixed difference for the flux potential}\label{sec:loc-flux}

If one bounded \(\PhiF\) using only a coupling-independent \(\operatorname{Thin}\) estimate on \(G(x,y)\), dividing by \(v = x^2 y^2 / 8\) would diverge as \(xy \to 0\). We avoid this collapse by isolating the flux-dependent part of \(G(x,y)\) via a four-fold symmetric finite difference.

For any function \(f : \R^2 \to E\) into a Banach space and any increment \(d \in \R^2\), let \((\Delta_d f)(p) = f(p + d) - f(p)\). Given \((x, y) \in \R^2\), define the four-fold mixed difference
\begin{equation}\label{eq:mixed-diff}
  (\cD f)(x, y)
  = \bigl(\Delta_{(0,-y)} \Delta_{(0,y)} \Delta_{(-x,0)} \Delta_{(x,0)} f\bigr)(0, 0).
\end{equation}
Expanding~\eqref{eq:mixed-diff} explicitly gives
\begin{equation}\label{eq:mixed-expand}
  (\cD f)(x, y)
  = \sum_{\sigma_1, \sigma_2 \in \{\pm 1\}} f(\sigma_1 x, \sigma_2 y)
    - 2\bigl(f(x, 0) + f(-x, 0)\bigr)
    - 2\bigl(f(0, y) + f(0, -y)\bigr)
    + 4 f(0, 0).
\end{equation}
Crucially, because \((x,0)\) is paired with \((-x,0)\) and \((0,y)\) with \((0,-y)\), all \(16\) subset sums of the stencil \(\{(x,0), (-x,0), (0,y), (0,-y)\}\) have coordinates in \(\{-x, 0, x\} \times \{-y, 0, y\}\) and therefore lie inside the closed diamond \(\abs{p_1} + \abs{p_2} \le \abs{x} + \abs{y} \le \rho\).

\begin{proposition}[Uniform \(v\)-scaled local flux decomposition]\label{prop:flux-decomp}
Fix \(0 < \rho < 1\).
\begin{enumerate}
  \item There exist constants \(\mu_2 > 0\) and \(C_2 > 0\), depending only on \(\rho\), such that for every \(L \ge 2\) and all \(x, y \in \R\) with \(\abs{x} + \abs{y} \le \rho\),
  \begin{equation}\label{eq:mixed-thin}
    \operatorname{Thin}_{\mu_2}\bigl((\cD G)(x, y),\, C_2 x^2 y^2\bigr).
  \end{equation}
  \item Set \(\mathrm{off}_L(x, y) = \mathcal E(I,I;x,y) - \mathcal E(I,I;x,0) - \mathcal E(I,I;0,y) + \mathcal E(I,I;0,0)\). For every \(L \ge 6\) and \(\abs{x} + \abs{y} \le \rho\),
  \begin{equation}\label{eq:surface}
    \Bigl\lVert \mathrm{off}_L(x, y)\Id - \frac{1}{4}\sum_{i\in\Lambda_L} \cR\bigl((\cD G)(x,y)\bigr)_{ii} - \PhiF \Bigr\rVert
    \le 32 L^2 \ee^{-\alpha_0(\rho) L}.
  \end{equation}
  \item Let \(D \ge 1\) be an interaction range and let \(0 < \mu \le \mu_2/2\) and \(0 < \alpha \le \min\{\alpha_0(\rho),\, 2\mu/(100 D)\}\). Then for every \(K \in \Reg_\rho\) and every even \(L \ge 6\), after truncating strips with \(100 D(n + 1) \ge L\), taking Hermitian parts, and subtracting the vacuum expectation on \(P_0\), there exists a central, Hermitian, short-range operator \(\Phi_{\mathrm{loc}}\) annihilating \(P_0\) whose \(v\)-normalized local cost (in the \(p=2\) weighted norm of Section~\ref{sec:elimination}) is bounded by \(\frac{16 \ee^{2\mu}}{\mu^2} C_2\) (independent of \(x, y, L\)) while its residual error satisfies
  \begin{equation}\label{eq:flux-trunc}
    \norm{v \Phi_{\mathrm{loc}} - \PhiF} \le \bigl(\ee^{2\mu} C_2 + 64\bigr) L^2 \ee^{-\alpha L}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Define recursively a finite-difference smoothness predicate \(\operatorname{Smooth}_\mu(l, f, C)\) along an increment list \(l\): for the empty list it asserts \(\operatorname{Thin}_\mu(f(0), C)\), and for a list with first increment \(d\) and remaining list \(l\) it asserts \(\operatorname{Smooth}_\mu(l, f, C)\), \(\operatorname{Smooth}_\mu(l, \tau_d f, C)\), and \(\operatorname{Smooth}_\mu(l, \Delta_d f, (\abs{d_1}+\abs{d_2}) C)\), where \((\tau_d f)(p) = f(p+d)\). Applying the third clause four times along the stencil \(\{(x,0), (-x,0), (0,y), (0,-y)\}\) yields \(\operatorname{Thin}_\mu((\cD f)(x,y), x^2 y^2 C)\). By the discrete Leibniz rule \(\Delta_d(f g) = (\tau_d f)(\Delta_d g) + (\Delta_d f) g\) and the telescoping power identity
\[
  \Delta_d(f^n) = \sum_{k=0}^{n-1} (\tau_d f)^k (\Delta_d f) f^{n-1-k},
\]
whenever \(f\) itself satisfies uniform mixed-difference bounds through order four and its powers decay exponentially in \(\operatorname{Thin}_\mu\) at every stencil corner, induction on the list length \(\le 4\) upgrades those power bounds to \(\operatorname{Smooth}_\mu(l, f^n, K t^n)\) at the same spatial exponent \(\mu\) by slightly relaxing \(r < t < 1\) (using \(\sum_{k=0}^{n-1} r^{n-1} \le (t - r)^{-1} t^n\)). Starting from the affine map \(M(p) = I + p_1 X + p_2 Y\), whose finite differences are constant matrices with norm \(\le \abs{d_1} + \abs{d_2}\), this propagates sequentially to the quadratic map \(D_M(p) = I - \frac{1}{4} M(p)^\dagger M(p)\), to \(D_M(p)^n\), to the binomial sum \(G(p)^{-1}\), and to \(G(p) = M(p)^\dagger M(p) G(p)^{-1}\), proving~\eqref{eq:mixed-thin}.

For part~(2), whenever either coordinate vanishes, one of the two shifts is absent, so the phase average \(\mathcal E(X(g), Y(g); x, 0) = \mathcal E(I, I; x, 0)\) and \(\mathcal E(X(g), Y(g); 0, y) = \mathcal E(I, I; 0, y)\) is completely independent of the gauge assignment \(g\). For the four corners \((\sigma_1 x, \sigma_2 y)\), Lemma~\ref{lem:winding} gives \(\abs{\Tr(G(\sigma_1 x, \sigma_2 y; g)) - \mathcal E(X(g), Y(g); x, y)} \le 4 L^2 \ee^{-\alpha_0 L}\) (and hence \(\le 8 L^2 \ee^{-\alpha_0 L}\) relative to the averaged value at each sign). Substituting into~\eqref{eq:mixed-expand}, dividing by \(-4\), and lifting via \(\sum_i \cR(A)_{ii} = \sum_g \Tr(A(g)) P_g\) cancels all four single-axis terms up to the constant \(\mathrm{off}_L(x, y)\) and gives~\eqref{eq:surface}.

For part~(3), note that \(x^2 y^2 C_2 = 8 v C_2\). Decompose \((\cD G)(x, y)\) via~\eqref{eq:mixed-thin} at rate \(2\mu \le \mu_2\). For any strip of size \(n\) and nonzero offset \(a \ne 0\), the diagonal entry \(\cR(A)_{ii}\) vanishes identically. For \(a = 0\), if \(100 D(n+1) < L\) (short support), each Hermitianized diagonal term \(-\frac{1}{4}\operatorname{Herm}(\cR(A)_{ii})\) is central (commuting with all \(a_s^z\) and all loop checks \(\mathcal C\)) and after subtracting its scalar value on \(P_0\) (at most doubling the norm) contributes to \(v\Phi_{\mathrm{loc}}\); converting the exponential weight \(\ee^{2\mu n}\) to the polynomial-exponential weight \((n+1)^2 \ee^{\mu(n+1)}\) costs a factor \(\frac{2 \ee^{2\mu}}{\mu^2}\), yielding the \(v\)-normalized budget \(\frac{16 \ee^{2\mu}}{\mu^2} C_2\). All long strips with \(100 D(n+1) \ge L\) satisfy \(\ee^{-2\mu n} \le \ee^{2\mu} \ee^{-\frac{2\mu}{100 D} L}\); summing over the \(L^2\) cells and using \(x^2 y^2 \le 1\) (since \(v \le 1/8\)) bounds their total operator norm by \(\ee^{2\mu} C_2 L^2 \ee^{-\alpha L}\). Subtracting the scalar offset \(\mathrm{off}_L\) on \(P_0\) doubles the error \(32 L^2 \ee^{-\alpha_0 L}\) of~\eqref{eq:surface} to \(64 L^2 \ee^{-\alpha L}\), giving~\eqref{eq:flux-trunc}.
\end{proof}

\section{Auxiliary Register Extension}\label{sec:registers}

After the polar rotation \(W_{\mathrm{rot}}\), the pure Kitaev bulk operator~\eqref{eq:Hbulk} takes the form \(2 \sum_{i,j} q_i \cR(G)_{ij} q_j + \PhiF\) (up to a constant shift). Although \(G\) is exponentially localized (Theorem~\ref{thm:rot-local}), the quadratic kinetic term couples dimer excitations \(q_i, q_j\) across arbitrarily long distances and is not directly a sum of local commuting positive operators. To bring it into a form suitable for iterative local diagonalization, we embed \(\cH_L\) isometrically into an extended finite-dimensional space carrying a local auxiliary register at each cell. This construction achieves three goals simultaneously: it preserves the exact spectrum of the rotated bulk Hamiltonian on an invariant subspace, splits the kinetic energy into strictly local positive patch terms plus an \(O(1/k)\) hopping remainder (including zero center displacement), and retains the exact mod-\(2\) particle-parity grading that suppresses linear transverse magnetic fields.

\subsection{The reducing register extension}\label{sec:reg-space}

Fix a positive integer \(k \ge 1\) and let \(L \ge \max\{2, k\}\) be even. Let \(\alpha_k = \{p \in \Lambda_L : d(0, p) \le 2k\}\) be the finite index set of mode offsets in the radius-\(2k\) cell box (of size \(\abs{\alpha_k} \le (4k+1)^2 \le 25 k^2\)), with offset map \(o(p) = p\). At each cell \(i \in \Lambda_L\), we attach an auxiliary register with orthonormal basis \(\{\lvert \emptyset \rangle_i\} \cup \{\lvert p \rangle_i : p \in \alpha_k\}\) (either empty or occupied by a single mode \(p\)), forming the extended Hilbert space
\[
  \widetilde\cH_L = \cH_L \otimes \bigotimes_{i \in \Lambda_L} \C^{\{\emptyset\} \cup \alpha_k}.
\]
Let \(\Omega_{\mathrm{reg}} = \bigotimes_i \lvert \emptyset \rangle_i\) be the all-empty register configuration, \(\omega_0 = \Id_{\cH_L} \otimes \lvert \Omega_{\mathrm{reg}}\rangle\langle \Omega_{\mathrm{reg}}\rvert\) the projection onto it, and write \(A \mapsto \widetilde A = A \otimes \Id_{\mathrm{reg}}\) for the canonical embedding of physical spin operators. On each cell \(i\), define the annihilation operator \(c_{ip} = \Id_{\cH_L} \otimes \lvert \emptyset \rangle_i \langle p \rvert_i\) and the emptiness projector \(P_i^{\mathrm{empty}} = \Id_{\cH_L} \otimes \lvert \emptyset \rangle_i \langle \emptyset \rvert_i\), so that \(P_i^{\mathrm{empty}} + \sum_{p\in\alpha_k} c_{ip}^\dagger c_{ip} = \Id\).

To tie dimer defects to register occupation, define at every cell \(b \in \Lambda_L\) the dimer-register mismatch projector \(G_b\) and the patch occupation counter \(N_b\) by
\begin{equation}\label{eq:Nb-def}
  G_b = \frac{\Id - \widetilde a_b^z \bigl(2 P_b^{\mathrm{empty}} - \Id\bigr)}{2}, \qquad
  N_b = G_b + \sum_{p \in \alpha_k} c_{b - o(p),\, p}^\dagger c_{b - o(p),\, p}.
\end{equation}
The operators \(\{N_b, \widetilde W_b : b \in \Lambda_L\}\) are pairwise commuting; each \(N_b\) has nonnegative integer eigenvalues, and \(N_b = 0\) for all \(b\) characterizes the extended aligned-dimer subspace \(\widetilde\Pi = \Pi \otimes \lvert\Omega_{\mathrm{reg}}\rangle\langle\Omega_{\mathrm{reg}}\rvert\), while \(N_b = 0\) and \(\widetilde W_b = \Id\) for all \(b\) characterize the four-dimensional extended reference band \(\widetilde P_0 = P_0 \otimes \lvert\Omega_{\mathrm{reg}}\rangle\langle\Omega_{\mathrm{reg}}\rvert\).

Define the normalized tent profile \(\chi : \alpha_k \to \R\) on the box of radius \(2k\) by
\begin{equation}\label{eq:tent}
  \chi_p = \frac{\max\{2k - d(0, p),\, 0\}}{\sqrt{\sum_{q \in \alpha_k} \max\{2k - d(0, q),\, 0\}^2}}.
\end{equation}
Since \(k \le L\), the sub-box \(d(0,q) \le k\) contains at least \(k^2\) cells on which the numerator is at least \(k\), so the normalization denominator is at least \(k^2\). Consequently, extending \(\chi\) by zero outside \(\alpha_k\), the profile satisfies
\begin{equation}\label{eq:tent-bounds}
  \sum_{p \in \alpha_k} \chi_p^2 = 1, \qquad
  \abs{\chi_p} \le \frac{2}{k}, \qquad
  \abs{\chi_p - \chi(a + o(p))} \le \frac{d(0, a)}{k^2} \quad (a \in \Lambda_L).
\end{equation}
Set \(c_i^\chi = \sum_{p\in\alpha_k} \chi_p c_{ip}\) and \(r_{ip} = c_{ip} - \chi_p c_i^\chi\), and let \(T_i^\chi = \Id - (P_i^{\mathrm{empty}} - c_i^\chi)^\dagger(P_i^{\mathrm{empty}} - c_i^\chi)\) be the local Hermitian reflection swapping \(\lvert \emptyset \rangle_i \leftrightarrow \lvert \chi \rangle_i = (c_i^\chi)^\dagger \lvert \emptyset \rangle_i\) and fixing the orthogonal complement. Conditioning this swap on a broken \(z\)-dimer (\(\widetilde q_i = (\Id - \widetilde a_i^z)/2 = 1\)) yields the commuting local unitary gates
\[
  U_{\mathrm{gate}, i} = (\Id - \widetilde q_i) + T_i^\chi \widetilde q_i, \qquad
  U_{\mathrm{gates}} = \prod_{i \in \Lambda_L} U_{\mathrm{gate}, i}, \qquad
  V = U_{\mathrm{gates}}\,\omega_0.
\]
Thus \(V\) maps each spin basis state \(\lvert \psi \rangle \otimes \lvert \Omega_{\mathrm{reg}}\rangle\) to the state in which every cell with \(a_i^z = -1\) occupies the coherent register mode \(\lvert \chi \rangle_i\), while every aligned cell remains empty. In particular, \(G_i V = 0\) and \(r_{ip} V = 0\) for all \(i, p\), while
\begin{equation}\label{eq:coherent-V-id}
  c_i^\chi V = T_i^\chi V \widetilde q_i, \qquad
  (c_i^\chi)^\dagger T_i^\chi V = (c_i^\chi)^\dagger c_i^\chi V = V \widetilde q_i.
\end{equation}

For any operator-valued matrix \(M : \mathcal G_L \to \mathcal M_{L^2}(\C)\) and any cell family \(d = (d_i)_{i\in\Lambda_L}\), write \(B(d, M) = \sum_{i,j} d_i^\dagger \, \widetilde{\cR(M)}_{ij} \, d_j\). Grouping the orthogonal complement modes \(r_{ip}\) by their shared target center \(b = i + o(p)\) (writing \(r^{(b)}_i = r_{i,\, b-i}\) when \(b - i \in \alpha_k\) and \(0\) otherwise), we define the extended kinetic operator \(T(M)\) and the extended reference Hamiltonian \(R\) by
\begin{equation}\label{eq:R-def}
  T(M) = B(c^\chi, M) + \sum_{b \in \Lambda_L} B\bigl(r^{(b)}, M\bigr), \qquad
  R = 2\Biggl(\sum_{i \in \Lambda_L} G_i + T(G)\Biggr) + \widetilde\PhiF,
\end{equation}
where the argument of \(T\) in \(R\) is the polar modulus \(G = \sqrt{M^\dagger M}\) from Proposition~\ref{prop:polar}.

\begin{proposition}[Reducing identity and extended gap]\label{prop:ideal}
Let \(0 < \rho < 1\), \(K \in \Reg_\rho\), and \(L \ge \max\{2, k\}\) be even. Then:
\begin{enumerate}
  \item \emph{Exact reducing extension:} \(R V = V\bigl(\widetilde H_{\mathrm{matter}} + \widetilde\PhiF\bigr)\). Equivalently, defining the isometric \(\star\)-homomorphism \(\iota_{\mathrm{act}}(A) = U_{\mathrm{gates}} \widetilde{(W_{\mathrm{rot}}^\dagger A W_{\mathrm{rot}})} U_{\mathrm{gates}}\) and the corner embedding \(\iota_{\mathrm{inc}}(A) = V \widetilde{(W_{\mathrm{rot}}^\dagger A W_{\mathrm{rot}})} V^\dagger\), the operator \(R\) leaves \(\operatorname{ran}(V)\) invariant and reduces identically to \(W_{\mathrm{rot}}(H_{\mathrm{matter}} + \PhiF)W_{\mathrm{rot}}^\dagger\) on \(\operatorname{ran}(V)\).
  \item \emph{Global extended gap:} \(R \widetilde P_0 = 0\) and
  \begin{equation}\label{eq:ideal-gap}
    R \ge g_0(\rho, x, y)\,(\Id - \widetilde P_0), \qquad
    R \ge 2 \gamma v \sum_{b \in \Lambda_L} \Bigl(\frac{1}{v} N_b + \frac{\Id - \widetilde W_b}{2}\Bigr)
  \end{equation}
  for every \(0 < \gamma \le \min\bigl\{(1-\rho)/2,\, 1/1250\bigr\}\).
\end{enumerate}
\end{proposition}

\begin{proof}
Because \(G_i V = 0\) and \(r_{ip} V = 0\), of the kinetic terms in \(R\) only the coherent term \(B(c^\chi, G)\) survives on \(V\) (giving \(R V = 2 B(c^\chi, G) V + \widetilde\PhiF V\)). Because every matrix entry \(\cR(G)_{ij}\) obeys the endpoint commutation law with \(a_k^z\) (\(k \in \Lambda_L\)), moving \(\widetilde{\cR(G)}_{ij}\) past \(U_{\mathrm{gates}}\) toggles the local gates exclusively at the endpoints \(i\) and \(j\), yielding the intertwining identity \(\widetilde{\cR(G)}_{ij} T_j^\chi V = T_i^\chi V \widetilde{\cR(G)}_{ij}\). Combining this with~\eqref{eq:coherent-V-id} gives
\[
  (c_i^\chi)^\dagger \widetilde{\cR(G)}_{ij} c_j^\chi V
  = (c_i^\chi)^\dagger \widetilde{\cR(G)}_{ij} T_j^\chi V \widetilde q_j
  = (c_i^\chi)^\dagger T_i^\chi V \widetilde{\cR(G)}_{ij} \widetilde q_j
  = V \widetilde q_i \widetilde{\cR(G)}_{ij} \widetilde q_j,
\]
and summing over \(i, j\) yields \(T(G) V = V \widetilde H_{\mathrm{matter}} / 2\), proving part~(1) (since \(U_{\mathrm{gates}}\) commutes with \(\widetilde\PhiF\)).

For part~(2), because \(\sum_p \chi_p^2 = 1\), the orthogonal decomposition \(c_{ip} = \chi_p c_i^\chi + r_{ip}\) gives \(T(I) = \sum_{i,p} c_{ip}^\dagger c_{ip} = \sum_b (N_b - G_b)\). Since \(G(g) \ge (1-\rho) I\), positivity of each quadratic form \(B(\cdot, G - (1-\rho)I) \ge 0\) yields \(T(G) \ge (1-\rho) T(I)\) and hence
\[
  2\Biggl(\sum_i G_i + T(G)\Biggr) \ge 2(1-\rho) \sum_{b \in \Lambda_L} N_b.
\]
Combining this with \(\widetilde\PhiF \ge \tau(x,y) \widetilde F_L\), \(\Id - \widetilde\Pi \le \sum_b N_b\), and \(2(\Id - \widetilde\Pi_{\mathrm{flux}}) \le \widetilde F_L\) yields both inequalities in~\eqref{eq:ideal-gap} (using \(2\gamma v \le v/625 \le \tau(x,y)\) and \(2\gamma \le 1 - \rho\)).
\end{proof}

\subsection{Local patch splitting and hopping remainder}\label{sec:reg-patches}

We now rescale energies by \(M = 1/v \ge 8\) (since \(v \le 1/8\) on \(\Reg_\rho\)) and split the extended kinetic operator into strictly local positive patch terms plus a small hopping remainder (allowing zero center displacement). Using Theorem~\ref{thm:rot-local}(1), choose \(\mu > 0\) so that \(\operatorname{Thin}_{3\mu}(G, w)\) holds uniformly on \(\Reg_\rho\). Truncating \(G\) at strip size \(2k\) yields a Hermitian decomposition \(G = N + (G - N)\) such that \(N\) has range at most \(2k\), satisfies \(N(g) \ge \gamma I\) (for \(k\) large enough that the tail norm \(\le (1-\rho)/2\)), and obeys \(\operatorname{Thin}_{2\mu}(G - N, w/k^3)\).

Grouping the bare annihilation operators \(c_{ip}\) by target center \(b = i + o(p)\) (setting \(c^{(b)}_i = c_{i,\, b-i}\) when \(b - i \in \alpha_k\) and \(0\) otherwise), define at each center \(b \in \Lambda_L\) the strictly local positive patch Hamiltonian and the remaining hopping operator
\begin{equation}\label{eq:Hb-hop}
  H_b = 2 M\Bigl(G_b + B\bigl(c^{(b)}, N\bigr)\Bigr), \qquad
  T_{\mathrm{hop}} = 2 M\Bigl(T(G) - \sum_{b \in \Lambda_L} B\bigl(c^{(b)}, N\bigr)\Bigr).
\end{equation}
Each \(H_b\) is supported in the ball of radius \(4k + 2\) around \(b\), commutes with every \(N_{b'}\), \(\widetilde W_{b'}\), and loop check \(\widetilde{\mathcal C}\), vanishes whenever \(N_b = 0\), and satisfies the local positivity bound
\begin{equation}\label{eq:Hb-lower}
  H_b \ge 2 M \gamma \, N_b.
\end{equation}
Comparing~\eqref{eq:R-def} and~\eqref{eq:Hb-hop} shows that for \(H_{\mathrm{base}} = \sum_b H_b + \widetilde\Phi_{\mathrm{loc}} + T_{\mathrm{hop}}\), the entire kinetic contribution cancels identically:
\begin{equation}\label{eq:base-cancel}
  v H_{\mathrm{base}} - R = v \widetilde\Phi_{\mathrm{loc}} - \widetilde\PhiF,
\end{equation}
so the sole approximation error between \(v H_{\mathrm{base}}\) and \(R\) is the exponentially small flux-truncation residual~\eqref{eq:flux-trunc}.

\begin{proposition}[Hopping smallness across all occupation numbers]\label{prop:hopping}
For any prescribed tolerance \(\delta > 0\), taking \(k = k(\rho, \delta)\) sufficiently large ensures that \(T_{\mathrm{hop}}\) admits a weighted local hopping decomposition into families \((Y_b)_{b\in\Lambda_L}\) (moving a particle by shift \(q\) with \(M\)-free sector weight \(s\)) such that \(Y_b Z = 0\) whenever \(N_b Z = 0\),
\begin{equation}\label{eq:hop-sector}
  \norm{Y_b Z} \le M s (n_1 + n_2 + 1)\norm{Z}
\end{equation}
for every operator \(Z\) with sharp local occupation numbers \(N_b Z = n_1 Z\) and \(N_{b+q} Z = n_2 Z\) (\(n_1, n_2 \ge 0\)), and the total weighted hopping budget (in the \(M\)-free coefficient \(s\)) is at most \(\delta\), uniformly over all \(K \in \Reg_\rho\) and all even \(L \ge \max\{2, k\}\).
\end{proposition}

\begin{proof}
Write \(T_{\mathrm{hop}} = 2M\bigl(T(G) - \sum_b B(c^{(b)}, G)\bigr) + 2M \sum_b B(c^{(b)}, G - N)\). The second term carries the exponentially truncated tail \(\operatorname{Thin}_{2\mu}(G - N, w/k^3)\). For the first term, expanding \(r_{ip} = c_{ip} - \chi_p c_i^\chi\) and using \(\sum_q \chi_q^2 = 1\) shows that \(T(G) - \sum_b B(c^{(b)}, G)\) is a linear combination of terms \(c_{ip}^\dagger \widetilde{\cR(G)}_{ij} c_{jq}\) with displacement \(a = j - i\) and exact scalar coefficient
\[
  \kappa(a; p, q)
  = \chi_p\bigl(\chi_q - \chi(a + o(q))\bigr)
    + \chi_q\bigl(\chi_p - \chi(-a + o(p))\bigr)
    - \chi_p \chi_q \sum_{s \in \alpha_k}\bigl(\chi_s - \chi(a + o(s))\bigr)\chi_s.
\]
By~\eqref{eq:tent-bounds} and \(\abs{\alpha_k} \le 25 k^2\), the last sum has magnitude at most \(25 k^2 (d(0,a)/k^2)(2/k) = 50\, d(0,a)/k\), whence \(\abs{\kappa(a; p, q)} \le (2 + 2 + 4\cdot 50)\, d(0, a)/k^3 = 204\, d(0, a)/k^3\) uniformly over all mode pairs \((p, q)\).

A naive triangle inequality over all \(\abs{\alpha_k}^2 \sim k^4\) mode pairs would lose a factor of \(k\) against \(k^{-3}\). Instead, we partition the pairs \((p, q) \in \alpha_k \times \alpha_k\) according to their relative offset \(l = o(p) - o(q)\) in the box of radius \(4k\) (at most \((8k+1)^2 \le 81 k^2\) values of \(l\)). For a fixed offset \(l\) and fixed donor center \(b = b_2 = j + o(q)\), the receiver center is \(b_1 = i + o(p) = b + q_{\mathrm{hop}}\) with hopping shift \(q_{\mathrm{hop}} = l - a\), and the relation \(o(p) - o(q) = l\) determines both coordinates injectively across matching pairs \((p, q)\). Because \(c_{jq}\) acts on the donor center \(b_2\), the resulting family \((Y_b)\) vanishes whenever \(N_{b_2} Z = 0\). Moreover, \(Y_b\) increases \(N_{b_1}\) by at most \(1\), so on any sector \(N_b Z = n_1 Z\), \(N_{b+q_{\mathrm{hop}}} Z = n_2 Z\), the output \(U = Y_b Z\) obeys \(N_{b_1} U = n_2' U\) with \(n_2' \le n_2 + 1 \le n_1 + n_2 + 1\). Stacking the operators \(c_{b_1 - o(p), p} U\) and \(c_{b_2 - o(q), q} Z\) over all matching pairs \((p, q)\) in route \(l\) and applying Cauchy--Schwarz to \(U^\dagger U\) via \(\sum_p c_{b_1 - o(p), p}^\dagger c_{b_1 - o(p), p} \le N_{b_1}\) and \(\sum_q c_{b_2 - o(q), q}^\dagger c_{b_2 - o(q), q} \le N_{b_2}\) yields \(\norm{U}^2 \le \norm{U}\, M s (n_1 + n_2 + 1)\norm{Z}\), establishing~\eqref{eq:hop-sector} with \emph{no} factor of \(\abs{\alpha_k}^2\) in \(s\). For any strip of size \(n\), the displacement satisfies \(d(0, a) \le n\) and is absorbed together with the polynomial factor \(n^2\) into the exponential decay margin from \(2\mu\) to \(\mu\) (costing a \(\mu\)-dependent factor \(\operatorname{tariff}(\mu,\delta)\)). Summing over the \(81 k^2\) offset classes against \((204 + 1)w/k^3\) yields a total hopping budget of order \(81 \cdot 205 w / k = O_\mu(w/k)\), which drops below \(\delta\) once \(k\) is chosen sufficiently large depending only on \((\rho, \delta)\).
\end{proof}

Choosing \(\gamma = \min\{(1-\rho)/2, 1/1250\}\), \(\delta = \gamma/12\), and \(k = k(\rho)\) large enough for Proposition~\ref{prop:hopping} fixes the interaction range \(D = 12(2k) + 24 = 24k + 24\), the decay rate \(\mu(\rho) > 0\) (with \(2\mu \le \mu'(\rho)\) from Theorem~\ref{thm:rot-local}), and a single common uniform budget bound \(B = B(\rho) > 0\) dominating the patch terms \(H_b\), the hopping operator \(T_{\mathrm{hop}}\), and the \(v\)-normalized flux potential \(\Phi_{\mathrm{loc}}\), all strictly in terms of \(\rho\) alone.

\subsection{Spin parity and local vacuum annihilation}\label{sec:reg-parity}

When we lift the perturbed Hamiltonian into \(\widetilde\cH_L\) via the embedding \(\iota_{\mathrm{act}}\) of Proposition~\ref{prop:ideal}(1), the perturbation \(H_L(K, sJ, s\mathbf h) - H_L(K, 0, \mathbf 0)\) decomposes into a transverse-field part \(W_s\) (proportional to \(h_x, h_y\)) and a longitudinal-plus-exchange part \(Z_s\) (proportional to \(J, h_z\)).

\begin{proposition}[Odd parity of transverse spins and uniform perturbation budgets]\label{prop:spin-parity}
Fix \(0 < \rho < 1\) and the register scale \(k = k(\rho)\).
\begin{enumerate}
  \item Every single-site rotated spin \(\iota_{\mathrm{act}}(\sigma_{(r,\eta)}^\alpha)\) admits a translation-covariant local decomposition into operators homogeneous with respect to \(\{N_b, \widetilde W_b, \widetilde{\mathcal C}\}\) whose total particle-number change \(\sum_b \Delta N_b \pmod 2\) is strictly \emph{odd} (\(1 \bmod 2\)) when \(\alpha \in \{x, y\}\) and \emph{even} (\(0 \bmod 2\)) when \(\alpha = z\).
  \item There exists a constant \(U_\rho \ge 1\) depending only on \(\rho\) such that, setting \(C_0 = 36 U_\rho^2\), for every \(K \in \Reg_\rho\), \(J \in \R\), \(\mathbf h \in \R^3\), \(s \in [0, 1]\), and \(L \ge \max\{2, k\}\), the lifted perturbation \(K_z^{-1}\iota_{\mathrm{act}}\bigl(H_L(K, sJ, s\mathbf h) - H_L(K, 0, \mathbf 0)\bigr) = W_s + Z_s\) obeys
  \begin{equation}\label{eq:WZ-cost}
    \operatorname{cost}(W_s) \le C_0 u, \qquad
    \operatorname{cost}(Z_s) \le C_0(\abs{j} + \abs{b}),
  \end{equation}
  where every term in \(W_s\) carries odd total particle-number change (and in particular cannot be particle-number conserving).
\end{enumerate}
\end{proposition}

\begin{proof}
Resolve the local Hilbert space at cell \(i\) into simultaneous eigenstates of the dimer defect bit \(e_{1,i} = \frac{1 - \widetilde a_i^z}{2} \in \{0, 1\}\) and the register state \(e_{2,i} \in \{\emptyset\} \cup \alpha_k\). Writing \(n_i = \mathbf 1_{\mathrm{occ}}(e_{2,i}) \in \{0, 1\}\) for whether the register at cell \(i\) is occupied, the mismatch operator \(G_i\) has eigenvalue \(e_{1,i} \oplus n_i \in \{0, 1\}\), while an occupied register state \(e_{2,i} \in \alpha_k\) contributes \(1\) to the single center \(b = i + o(e_{2,i})\) (and an empty register \(e_{2,i} = \emptyset\) contributes \(0\) to every center). Summing the contribution \(N_b^{(i)}\) of cell \(i\) over all centers \(b \in \Lambda_L\) modulo \(2\) cancels the register occupation identically:
\begin{equation}\label{eq:parity-cancel}
  \sum_{b \in \Lambda_L} N_b^{(i)}
  \equiv (e_{1,i} \oplus n_i) + n_i
  \equiv e_{1,i} \pmod 2.
\end{equation}
Because \(U_{\mathrm{gates}}\) commutes with all \(\widetilde a_i^z\), any single-cell operator anticommuting with \(a_i^z\) (in particular \(\sigma_{(i,\eta)}^{x,y}\)) maps solely between blocks with \(e_{1,i} \ne f_{1,i}\), so every surviving matrix block has total particle-number change \(\sum_b \Delta N_b \equiv e_{1,i} - f_{1,i} \equiv 1 \pmod 2\). By contrast, \(\sigma_{(i,\eta)}^z\) commutes with all \(a_b^z\) and hence with all \(N_b\) (change \(0\)), and every path operator \(A\) with endpoints \((r+i, r+j)\) generated in the Taylor expansion of \(W_{\mathrm{rot}}^\dagger \sigma_u^\alpha W_{\mathrm{rot}}\) factors as \(a_{r+i}^x a_{r+j}^x (a_{r+j}^x a_{r+i}^x A)\), where the parenthesized factor commutes with all \(a_b^z\) (parity \(0\)) and each endpoint flip carries parity \(1\), giving net even parity \(1 + 1 + 0 \equiv 0 \pmod 2\). Thus multiplying the path factors onto \(\sigma_u^\alpha\) preserves the parity of \(\alpha\), proving part~(1).

Splitting each endpoint flip into homogeneous blocks incurs a finite register-dimension overhead \(w_k = (2(\abs{\alpha_k}+1))^2\), so each anchored path factor carries a fixed per-factor conversion cost proportional to \(w_k^2\) when passing from exponential rate \(\mu' \ge 2\mu\) to the \(p=2\) weighted norm at rate \(\mu\). Absorbing this per-factor surcharge into the arbitrary multiplier \(M_*\) in the proof of Theorem~\ref{thm:rot-local}(2) guarantees convergence across path chains of arbitrary length and yields a uniform single-spin budget \(U_\rho \ge 1\) depending only on \(\rho\). Summing over the \(2\) sublattices bounds the single-site field terms by \(2 U_\rho \le 36 U_\rho^2\), while multiplying two neighboring rotated spins in the \(p=2\) weighted norm costs \(4 U_\rho^2\) per bond and spin axis; summing over \(3\) bond types and \(3\) spin axes gives \(3 \times 3 \times 4 U_\rho^2 = 36 U_\rho^2 = C_0\), proving~\eqref{eq:WZ-cost}.
\end{proof}

We close this section with the local vacuum annihilation property required to convert vacuum-annihilating local operators into relative bounds against local defect counts.

\begin{lemma}[Local vacuum annihilation]\label{lem:local-vac}
Let \(L \ge 2\) be even, \(i \in V_L\), and \(O \in \mathcal A(i, r)\).
\begin{enumerate}
  \item If \(O \Pi = 0\) and an operator \(X\) satisfies \(a_s^z X = X\) for every cell \(s\) with \(d(i, s) \le r\), then \(O X = 0\).
  \item If \(2r + 18 < L\), \(O P_0 = 0\), and an operator \(X\) satisfies \(a_s^z X = X\) and \(W_s X = X\) for every cell \(s\) with \(d(i, s) \le r + 7\), then \(O X = 0\).
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose \(O X \ne 0\). By finite-dimensionality, among all joint eigenstates \(Y\) of the commuting check family satisfying \(O Y \ne 0\) and preserving all checks satisfied by \(X\), pick one maximizing the number of checks with eigenvalue \(+1\). In case~(1), if any dimer check satisfied \(a_s^z Y = -Y\), then necessarily \(d(i, s) > r\), so \(a_s^x\) commutes with \(O\) and flips only \(a_s^z\), contradicting maximality; hence \(\Pi Y = Y\) and \(O Y = O \Pi Y = 0\), a contradiction.

In case~(2), because \(W_s = w_s a_{s+e_1}^z a_{s+e_1+e_2}^z\) extends at most distance \(2\) from \(s\), the hypothesis on radius \(r + 7\) first implies \(w_s X = X\) on the entire ball \(d(i, s) \le r + 5\). We then maximize the number of satisfied \emph{effective} checks \(\{a_s^z, w_s\}\) among joint eigenstates \(Y\) satisfying \(O Y \ne 0\) and preserving all effective checks already fixed by \(X\). Because \(a_s^x\) commutes with every \(w_t\), the same argument as in case~(1) forces \(a_s^z Y = Y\) for all \(s \in \Lambda_L\). If any effective plaquette still satisfied \(w_s Y = -Y\), the two-color product relation \(\prod_{\kappa(t)=\kappa(s)} w_t = \Id\) provides a distinct same-color partner \(t \ne s\) with \(w_t Y = -Y\), both lying at distance \(> r + 5\) from \(i\). Because \(2r + 18 < L\), the complement of the radius-\((r+5)\) ball on the torus contains clear horizontal and vertical corridors at offset \(r + 7\) or \(r + 8\) along which a unitary defect-transport string (built from \(\tau^y\) and \(\tau^z\) steps commuting with \(O\) and all \(a^z\)) pairs and annihilates the two defects \((s, t)\), increasing the number of satisfied effective checks and contradicting maximality. Hence \(P_0 Y = Y\) and \(O Y = O P_0 Y = 0\).
\end{proof}

\section{Two-Scale Local Elimination}\label{sec:elimination}

Schrieffer and Wolff~\cite{sw1966} introduced a canonical transformation relating the Anderson and Kondo Hamiltonians. Local versions of perturbative block diagonalization for lattice systems were developed by Datta et al.~\cite{datta1996} and analyzed by Bravyi, DiVincenzo, and Loss~\cite{bdl2011}. Our iteration uses the decomposition into local terms of definite excitation changes familiar from the stabilizer-code setting~\cite{deroeck2025}. Here the particle and flux energies require separate estimates.

We now construct the local unitary transformation that eliminates vacuum-creating transitions in the extended register space \(\widetilde\cH_L\) and retains \(99\%\) of the proved unperturbed gap lower bound \(g_0\). Because the dimer-breaking lower bound \(2(1 - \rho)\) and the flux scale \(v = x^2 y^2 / 8\) can have an arbitrarily large ratio \((1-\rho)/v\), a single-scale Schrieffer--Wolff scheme would require \(\norm{W} \ll v\) rather than \(u^2 \ll v\). We overcome this by combining a graded two-scale operator calculus (using the unit-rescaling factor \(M = 1/v \ge 8\)) with a whole-space local inverse and an iterative KAM-style elimination.

\subsection{Graded two-scale operator classes}\label{sec:elim-classes}

On \(\widetilde\cH_L\) with interaction range \(D = 24k + 24\) fixed in Section~\ref{sec:registers}, set the reach radius \(R_{\mathrm{reach}} = D/4 = 6k + 6\) and the cover radius \(R_{\mathrm{cover}} = D/2 = 12k + 12\). For a support \(S \subset \Lambda_L\) with \(\operatorname{Size}_D(S, n)\), the local algebra \(\mathcal A_S\) consists of operators supported on spins and registers inside the \(R_{\mathrm{cover}}\)-halo of \(S\) that commute with all \(N_i\) and \(\widetilde W_i\) outside the \(R_{\mathrm{reach}}\)-halo of \(S\). An operator family \((X_r)_{r\in\Lambda_L}\) is \emph{supported on \(S\)} if \(X_r \in \mathcal A_{r+S}\) for every \(r \in \Lambda_L\). Similarly, for a designated center cell \(i \in \Lambda_L\), the \emph{local observable cost} at rate \(\mu\) is the norm-closed budget generated by operators \(O_S \in \mathcal A_S\) with \(i \in S\) and \(\operatorname{Size}_D(S, n)\), charged at weight \(n^2 \ee^{\mu n} \norm{O_S}\).

Notice how Lemma~\ref{lem:local-vac} lifts directly to \(\widetilde\cH_L\). If \(O \in \mathcal A_S\) with \(\operatorname{Size}_D(S, n)\) and \(i \in S\), then \(O\) acts inside the cell ball of radius \(Dn\) around \(i\). Whenever an operator \(X\) on \(\widetilde\cH_L\) satisfies \(N_j X = 0\) for every \(j\) in the \(2Dn\)-halo of \(S\), every cell \(s\) in the ball of radius \(Dn + 7\) around \(i\) has its entire \(2k\)-register neighborhood inside that \(2Dn\)-halo (since \(Dn + 7 + 2k \le 2Dn\)), which forces \(P_s^{\mathrm{empty}} X = X\) and \(\widetilde a_s^z X = X\). If in addition \(n\) is short (\(100 D n < L\)), then \(2(Dn) + 18 < L\), so Lemma~\ref{lem:local-vac} applies entrywise in the register basis to show that \(O \widetilde\Pi = 0\) implies \(O X = 0\) (and at Stage~2, adding \(\widetilde W_j X = X\) on the \(2Dn\)-halo, \(O \widetilde P_0 = 0\) implies \(O X = 0\)).

To track excitation changes, a \emph{label} \(p = (p_k, p_{\mathrm{face}}, p_{\mathrm{loop}})\) records integer particle-number changes \(p_k : \Lambda_L \to \Z\), face-flip bits \(p_{\mathrm{face}} : \Lambda_L \to \Z/2\Z\), and loop-parity bits \(p_{\mathrm{loop}} : \Lambda_L \times V_L \to \Z/2\Z\); a family \(X\) is \emph{homogeneous of label \(p\)} if for every base cell \(r\),
\[
  [N_{r+i}, X_r] = p_k(i) X_r, \qquad
  \widetilde W_{r+i} X_r = (-1)^{p_{\mathrm{face}}(i)} X_r \widetilde W_{r+i},
\]
and likewise for the loop checks \(\widetilde{\mathcal C}\) via \(p_{\mathrm{loop}}(r, \cdot)\). We distinguish two energy scales and their corresponding vacua:
\begin{itemize}
  \item \emph{Stage~1 (particle scale):} vacuum projector \(P = \widetilde\Pi\) (enforcing \(N_b = 0\) for all \(b\)), scale ratio \(M_1 = 1\), flux potential \(\Phi = 0\), and inactive labels given by \(p_k = 0\).
  \item \emph{Stage~2 (flux scale \(v\)):} vacuum projector \(P = \widetilde P_0\) (enforcing \(N_b = 0\) and \(\widetilde W_b = \Id\) for all \(b\)), scale ratio \(M_2 = M = 1/v \ge 8\), flux potential \(\Phi = \widetilde\Phi_{\mathrm{loc}}\), and inactive labels given by \(p_k = 0\) and \(p_{\mathrm{face}} = 0\).
\end{itemize}

Weighted norms are defined as norm-closed budgets (Section~\ref{sec:loc-cones}) of sums \(A = \sum_{r\in\Lambda_L} X_r\) with atom weight \(\operatorname{price}_p(\mu, n, u) = n^p \ee^{\mu n} u\). A support size \(n\) is called \emph{short} if \(100 D n < L\), and \emph{wrapping} otherwise. At either scale (writing \(M \in \{1, 1/v\}\) and vacuum \(P \in \{\widetilde\Pi, \widetilde P_0\}\)), we track four operator classes:
\begin{enumerate}
  \item \emph{Hamiltonian terms} (\(\mathrm{Ham}_\mu\), weight \(p = 2\)): homogeneous families satisfying either \(\norm{X_r} \le u\) (\emph{small}), or \(\norm{X_r} \le M u\) with \(X_r \widetilde\Pi = \widetilde\Pi X_r = 0\) whenever \(n\) is short (\emph{large}).
  \item \emph{Kept terms} (\(\mathrm{Done}_\mu\), weight \(p = 2\)): homogeneous families that are either large, or small and \emph{passive} whenever \(n\) is short. Here passivity means \(X_r P = P X_r = z_r P\) for a scalar \(z_r \in \C\), with the crucial distinction that \emph{at Stage~1 we require \(z_r = 0\)} (every short kept term annihilates \(\widetilde\Pi\) on both sides), whereas at Stage~2 an arbitrary scalar \(z_r \in \C\) is allowed on \(\widetilde P_0\). Wrapping terms (\(100 D n \ge L\)) are automatically kept with no vacuum constraint.
  \item \emph{Generators} (\(\mathrm{Gen}_\mu\), weight \(p = 2\)): homogeneous families with \(\norm{X_r} \le u\) that additionally satisfy the strengthened bound \(M \norm{X_r} \le u\) whenever \(p_k \ne 0\).
  \item \emph{Active seeds} (\(\mathrm{Seed}_\mu\), weight \(p = 0\)): homogeneous families with \(\norm{X_r} \le u\) and \(P X_r = 0\).
\end{enumerate}

The pairing between large Hamiltonian terms and particle-changing generators makes the commutator \([Y, X]\) preserve budgets without losing a factor of \(M\): if \(Y \in \mathrm{Gen}\) has label \(q\) (budget \(b\)) and \(X \in \mathrm{Ham}\) is large (norm \(\le M a\), annihilating \(\widetilde\Pi\)), then either \(q_k = 0\), in which case \(Y\) commutes with \(\widetilde\Pi\) so \([Y, X]\) still annihilates \(\widetilde\Pi\) and remains large at budget \(2ab\), or \(q_k \ne 0\), in which case \(M \norm{Y} \le b\) gives \(\norm{[Y, X]} \le 2 a (M \norm{Y}) \le 2 a b\), dropping \([Y, X]\) to a small term with no factor-\(M\) blowup. Reducing the exponential rate from \(\mu\) to \(\mu - \varepsilon\) absorbs the contact count \((2D+1)^2 n m\) and the polynomial prefactor \((n+m)^2\) into a commutator bound with constant \(\operatorname{bracketCost}(D) / \varepsilon\), where \(\operatorname{bracketCost}(D) = 4(2D+1)^2\).

\subsection{Whole-space local inverse}\label{sec:elim-inv}

Consider a short (\(100 D n < L\)) active homogeneous atom \(X_r\) with label \(p\) and \(X_r P \ne 0\). Because \(N_b \ge 0\) and \(N_b P = 0\), necessarily \(p_k(b) \ge 0\) for all \(b\). Define the particle mass \(m(p)\) and active load \(\ell(p)\) by
\[
  m(p) = \sum_{b \in \Lambda_L} \max\{p_k(b), 0\}, \qquad
  \ell(p) = M\, m(p) + \#\{b : \text{Stage~2 and } p_{\mathrm{face}}(b) \ne 0\}.
\]
At Stage~1, \(\ell(p) = m(p) \ge 1\); at Stage~2, \(\ell(p) \ge 1\) for every active label and \(\ell(p) \ge M\) whenever \(p_k \ne 0\). Define the active flux defect counter
\[
  F_{\mathrm{act}} =
  \begin{cases}
    0 & \text{at Stage~1},\\
    \widetilde F_L & \text{at Stage~2}.
  \end{cases}
\]
We require the unified domination inequality \(2\gamma F_{\mathrm{act}} \le \Phi + \gamma \Id\). At Stage~1 this holds trivially since \(F_{\mathrm{act}} = 0\) and \(\Phi = 0\); at Stage~2 it follows from \(\widetilde\PhiF \ge 2\gamma v \widetilde F_L\) whenever \(L\) is large enough that the truncation error~\eqref{eq:flux-trunc} satisfies \(\norm{v \widetilde\Phi_{\mathrm{loc}} - \widetilde\PhiF} \le \gamma v\).

We next establish that \(\Phi\) acts as a real scalar \(\psi_r\) on \(X_r P\) (trivially \(\psi_r = 0\) at Stage~1). At Stage~2, \(\Phi = \widetilde\Phi_{\mathrm{loc}}\) is a sum of short central Hermitian flux terms annihilating \(\widetilde P_0\). For any such short flux term \(A\), if \(A\) is remote from \(X_r\) then \(A\) commutes with \(X_r\) and hence \(A X_r \widetilde P_0 = X_r A \widetilde P_0 = 0\). If \(A\) lies near \(X_r\), the combined support of \(X_r^\dagger X_r\) and \(X_r^\dagger A X_r\) remains short enough that local indistinguishability on \(\widetilde P_0\) yields scalars \(a > 0\) and \(b \in \R\) with \(\widetilde P_0 X_r^\dagger X_r \widetilde P_0 = a \widetilde P_0\) and \(\widetilde P_0 X_r^\dagger A X_r \widetilde P_0 = b \widetilde P_0\). Because \(A\) is central and \(X_r, X_r^\dagger\) carry identical mod-\(2\) loop parities, \(A\) commutes with \(X_r \widetilde P_0 X_r^\dagger\); multiplying \((A - (b/a)\Id) X_r \widetilde P_0\) on the left by its adjoint therefore yields \(A X_r \widetilde P_0 = (b/a) X_r \widetilde P_0\). Summing over all terms of \(\Phi\) gives \(\Phi X_r P = \psi_r X_r P\) for a real scalar \(\psi_r\), and the domination bound \(2\gamma F_{\mathrm{act}} \le \Phi + \gamma\Id\) together with \(\ell(p) \ge 1\) yields
\begin{equation}\label{eq:psi-lower}
  2 M \gamma\, m(p) + \psi_r \ge \gamma\, \ell(p).
\end{equation}

For any label \(p\) and base cell \(r\), let \(E_r(p)\) be the orthogonal projector onto the kernel of the active defect operator \(\sum_{p_k(b)\ne 0} N_{r+b} + \mathbf 1_{\text{Stage 2}}\sum_{p_{\mathrm{face}}(b)\ne 0} \frac{\Id - \widetilde W_{r+b}}{2}\) (the norm limit of \((\Id + (m+1)\,\mathrm{defects})^{-1}\)), so that \(E_r(p) P = P\) and \(N_{r+b} E_r(p) = 0\) for every \(b\) with \(p_k(b) \ne 0\). Whenever a nonzero operator \(A \in \mathcal A_{r+T}\) is homogeneous of label \(p\), every active center and flipped face of \(p\) lies in the reach halo of \(r+T\), so \(A E_r(p) \in \mathcal A_{r+T}\) (and trivially when \(A = 0\)). Set \(R_r = X_r E_r(p) \in \mathcal A_{r+S}\) (taking \(R_r = 0\) and \(Y_r = 0\) whenever \(X_r P = 0\)). Then \(R_r P = X_r P\), \(P R_r = 0\), and \(N_{r+b} R_r = p_k(b) R_r\) for every active center \(b\) with \(p_k(b) > 0\). To invert the local diagonal energy on the \emph{entire} Hilbert space without expanding supports or dividing by zero, define the strictly positive local operator
\begin{equation}\label{eq:adjusted}
  D_r = \sum_{b:\, p_k(b) \ne 0} \bigl(H_{r+b} - 2 M \gamma N_{r+b}\bigr) + \bigl(2 M \gamma\, m(p) + \psi_r\bigr)\Id.
\end{equation}
Because every summand \(H_{r+b} - 2 M \gamma N_{r+b} \ge 0\) by~\eqref{eq:Hb-lower}, inequality~\eqref{eq:psi-lower} yields the whole-space operator lower bound
\begin{equation}\label{eq:adjusted-lower}
  D_r \ge \gamma\, \ell(p)\,\Id.
\end{equation}
Consequently \(D_r^{-1} \in \mathcal A_{r+S}\) commutes with all \(N_b, \widetilde W_b\) and obeys \(\norm{D_r^{-1}} \le (\gamma \ell(p))^{-1}\). Setting \(Y_r = D_r^{-1} R_r \in \mathcal A_{r+S}\) (for \(X_r P \ne 0\)) gives a local solution with
\[
  \norm{Y_r} \le \frac{\norm{X_r}}{\gamma \ell(p)}, \qquad
  \sum_{b:\, p_k(b)\ne 0} H_{r+b} Y_r + \psi_r Y_r = R_r, \qquad
  P Y_r = 0.
\]
Notice that because \(\ell(p) \ge 1\) always and \(\ell(p) \ge M\) whenever \(p_k \ne 0\), the family \((Y_r)\) automatically belongs to \(\mathrm{Gen}\) with budget \(\gamma^{-1} u\) while carrying the sharper operator norm bound \(c = (\gamma \ell(p))^{-1} u\).

Commuting \(Y = \sum_r Y_r\) against the remaining terms of \(H_{\mathrm{base}} + A = \sum_b H_b + \Phi + T_{\mathrm{hop}} + A\) (where \(A \in \mathrm{Done}_\mu\) is Hermitian with budget \(\eta \le 1\)) produces:
\begin{itemize}
  \item remote patch commutators together with the shifted flux commutator \([\Phi, Y] - \sum_r \psi_r Y_r\), all of which belong to \(\mathrm{Done}_{\mu - \varepsilon}\);
  \item an active child seed from \([T_{\mathrm{hop}}, Y]\) of \(p=0\) budget at most \(3 \ell(p) \delta \operatorname{price}_0(\mu, n, c)\). Indeed, if \(p_k = 0\) then \(Y_r\) commutes with \(\widetilde\Pi\), so every commutator \([T_{r+t}, Y_r]\) annihilates \(\widetilde\Pi\) on both sides and is kept with zero active child. For \(p_k \ne 0\) and any hopping family \((T_b)\) of shift \(q\) and sector weight \(s\), donor annihilation kills \(T_{r+t} Y_r P\) whenever \(p_k(t) = 0\). When \(p_k(t) > 0\), let \(p'\) be the child label obtained from \(p\) by setting \(p'_k = p_k - \delta_t + \delta_{t+q}\) while preserving the face and loop labels, and define the child seed \(U_r = T_{r+t} Y_r E_r(p')\). Because \(p_k(t) > 0\) is already sharp on \(Y_r\), while on any target with \(p_k(t+q) = 0\) we have \(q \ne 0\), \(p'_k(t+q) = 1\), and hence \(N_{r+t+q} E_r(p') = 0\), the operator \(Z = Y_r E_r(p')\) satisfies both \(N_{r+t} Z = p_k(t) Z\) and \(N_{r+t+q} Z = p_k(t+q) Z\). Proposition~\ref{prop:hopping} therefore gives \(\norm{U_r} \le M s(p_k(t+q) + p_k(t) + 1) c\); meanwhile \(E_r(p') P = P\) and \(T_{r+t} P = P T_{r+t} = 0\) ensure that \([T_{r+t}, Y_r] - U_r\) annihilates \(P\) on both sides and moves into \(\mathrm{Done}_{\mu - \varepsilon}\). Summing over all active centers obeys
  \[
    \sum_{t:\, p_k(t) > 0} \bigl(p_k(t+q) + p_k(t) + 1\bigr) \le 3 m(p) \le \frac{3 \ell(p)}{M};
  \]
  \item an active child seed from \([A, Y]\) of \(p=0\) budget at most \(2 Z_D \ell(p) \eta \operatorname{price}_0(\mu, n, c)\). Indeed, for each short small passive atom of \(A\) (norm \(\le u'\)), the extended local-vacuum property (Section~\ref{sec:elim-classes}) shows that an active transition arises only when its \(2Dm\)-halo (size \(\le Z_D m^2\) by~\eqref{eq:zone-count}) intersects the \(\le \ell(p)\) active centers and flipped faces of \(p\). For each short large atom of \(A\) (norm \(\le M u'\), annihilating \(\widetilde\Pi\) on both sides), if \(p_k = 0\) then the commutator with \(Y_r\) again annihilates \(\widetilde\Pi\) on both sides and is kept with zero active child; if \(p_k \ne 0\), the extended local particle-vacuum property shows that an active child arises only when the \(2Dm\)-halo intersects the particle centers \(\{t : p_k(t) > 0\}\), and
  \[
    M \cdot \#\{t : p_k(t) > 0\} \le M\, m(p) \le \ell(p)
  \]
  absorbs the factor \(M\) from the large atom norm into \(\ell(p)\), preserving the uniform bound \(2 Z_D \ell(p) \eta \operatorname{price}_0(\mu, n, c)\).
\end{itemize}
Substituting \(c = (\gamma \ell(p))^{-1} u\) causes the load factor \(\ell(p)\) to cancel identically:
\begin{equation}\label{eq:gain-growth}
  \bigl(3 \ell(p) \delta + 2 Z_D \ell(p) \eta\bigr) \operatorname{price}_0\bigl(\mu, n, (\gamma \ell(p))^{-1} u\bigr)
  = \frac{3\delta + 2 Z_D \eta}{\gamma} \operatorname{price}_0(\mu, n, u)
  \le \frac{1}{2} \operatorname{price}_0(\mu, n, u),
\end{equation}
whenever
\begin{equation}\label{eq:half-cond}
  3 \delta + 2 Z_D \eta \le \frac{\gamma}{2}.
\end{equation}
Crucially, because \(\mathrm{Seed}_\mu\) uses polynomial weight \(p = 0\), the contraction~\eqref{eq:gain-growth} keeps the exponential rate \(\mu\) unchanged across every generation. Summing the geometric series of generations (\(\sum_{j=0}^\infty 2^{-j} = 2\)) solves any one-sided seed at cost \(O(\varepsilon^{-3})\) (converting \(p = 0\) to \(p = 2\) loses \(2/\varepsilon^2\), while the commutator contact estimate in the kept residual adds a factor \(O(\varepsilon^{-1})\)). For a general Hermitian input \(X\), we split each changing atom \(X_r\) into two one-sided seeds \(R_r, T_r\) and a kept remainder \(K_r\) via \(X_r = R_r + T_r^\dagger + K_r\) (with respective budgets \(u, u, 3u\), where \(R_r = X_r E_r(p)\) and \(T_r = X_r^\dagger E_r(-p)\)), solve the one-sided generation equation separately for \(R\) and \(T\) to obtain generators \(Y_R\) and \(Y_T\), combine them as \(Y_R - Y_T^\dagger\), and skew-symmetrize to \(\frac{1}{2}\bigl((Y_R - Y_T^\dagger) - (Y_R - Y_T^\dagger)^\dagger\bigr)\). Short inactive atoms at Stage~2 are already passive by local scalar compression on \(\widetilde P_0\), and wrapping atoms are already kept. This yields the linear elimination theorem.

\begin{proposition}[Linear local elimination]\label{prop:linear}
Assume~\eqref{eq:half-cond}, \(0 < \varepsilon \le \mu \le 1\), and that \(A \in \mathrm{Done}_\mu\) has budget \(\eta \le 1\) with \(H_{\mathrm{base}} + A\) Hermitian. Let \(B = B(\rho) > 0\) be the common uniform budget bound for the patch, hopping, and diagonal flux terms from Section~\ref{sec:registers}. There exists a constant \(B_{\mathrm{loss}} = B_{\mathrm{loss}}(D, B, \gamma) > 0\) such that for every Hermitian input \(X\) with budget \(u_0\) at rate \(\mu\) (purely active at Stage~1, or arbitrary \(\mathrm{Ham}_\mu\) at Stage~2), there exists a skew-Hermitian generator \(Y \in \mathrm{Gen}_{\mu - \varepsilon}\) such that
\[
  \operatorname{cost}_{\mathrm{Gen},\, \mu - \varepsilon}(Y) \le \frac{B_{\mathrm{loss}} u_0}{\varepsilon^3}, \qquad
  \operatorname{cost}_{\mathrm{Done},\, \mu - \varepsilon}\bigl(X - [H_{\mathrm{base}} + A, Y]\bigr) \le \frac{B_{\mathrm{loss}} u_0}{\varepsilon^3}.
\]
\end{proposition}

\subsection{Two-stage elimination and the normal form}\label{sec:elim-two-stage}

We now combine Stage~1 (one step at the particle scale) with Stage~2 (full KAM-style iteration at the flux scale \(v\)). Set \(Z_{\mathrm{kin}} = v(H_{\mathrm{base}} - \widetilde\Phi_{\mathrm{loc}})\) (the kinetic part in energy units of \(K_z\), satisfying the Stage~1 hypotheses with \(M = 1\), \(\Phi = 0\), and budget \(f = \ee B + 2 B\)) and fix the Stage~2 target margin \(\eta = \min\{1, \frac{\gamma}{200 Z_D}\}\), so that together with \(\delta = \gamma/12\) we have both
\begin{equation}\label{eq:eta-margin}
  2 Z_D \eta \le \frac{\gamma}{100} \qquad\text{and}\qquad 3\delta + 2 Z_D \eta \le \frac{\gamma}{4} + \frac{\gamma}{100} < \frac{\gamma}{2}.
\end{equation}

\paragraph{Stage~1: eliminating the linear transverse field.}
By Proposition~\ref{prop:spin-parity}, the lifted transverse field \(W_s\) has strictly odd total particle-number change (hence is purely active at Stage~1) with budget \(u_1 = C_0 u\). Applying Proposition~\ref{prop:linear} once at Stage~1 with \(A = 0\) and step \(\varepsilon = \mu/4\) produces a skew-Hermitian generator \(Y_{\mathrm{I}} \in \mathrm{Gen}_{3\mu/4}\) of budget \(K_1 u_1\) (where \(K_1 = B_{\mathrm{loss}}/(\mu/4)^3\)). Setting \(r_1 = R_1 u_1 \le 1/2\) with \(R_1 = 3 \operatorname{bracketCost}(D) K_1 / (\mu/4)\) and \(U_{\mathrm{I}} = \exp(Y_{\mathrm{I}})\), the Baker--Campbell--Hausdorff commutator series at rate drop \(\mu/4\) (so \(\mu \to \mu/2\)) yields:
\begin{enumerate}
  \item an operator-transformation bound \(\operatorname{Moves}(U_{\mathrm{I}}; \mu \to \mu/2, 1 + 2 r_1)\) (with \(1 + 2 r_1 \le 2\));
  \item a Stage~1 kept term \(A_{\mathrm{I}} = W_s - [Z_{\mathrm{kin}}, Y_{\mathrm{I}}]\) in \(\mathrm{Done}_{\mu/2}\) of budget \(K_1 u_1\);
  \item a nonlinear remainder \(V_{\mathrm{I}} = U_{\mathrm{I}}(Z_{\mathrm{kin}} + W_s)U_{\mathrm{I}}^\dagger - (Z_{\mathrm{kin}} + A_{\mathrm{I}})\) of \(\mathrm{Ham}_{\mu/2}\) budget at most \(2 r_1^2 f + 2 r_1 u_1\);
  \item a flux-potential conjugation shift \(U_{\mathrm{I}}(v\widetilde\Phi_{\mathrm{loc}})U_{\mathrm{I}}^\dagger - v\widetilde\Phi_{\mathrm{loc}}\) of budget at most \(2 r_1 (v B)\), and a dressed longitudinal-plus-exchange perturbation \(U_{\mathrm{I}} Z_s U_{\mathrm{I}}^\dagger\) of budget at most \(2 C_0(\abs{j} + \abs{b})\).
\end{enumerate}
Writing \(V' = V_{\mathrm{I}} + \bigl(U_{\mathrm{I}}(v\widetilde\Phi_{\mathrm{loc}})U_{\mathrm{I}}^\dagger - v\widetilde\Phi_{\mathrm{loc}}\bigr) + U_{\mathrm{I}} Z_s U_{\mathrm{I}}^\dagger\) and rescaling the entire conjugated Hamiltonian by \(M = 1/v\) yields the Stage~2 starting Hamiltonian
\begin{equation}\label{eq:stage1-to-2}
  M \, U_{\mathrm{I}} \bigl(v H_{\mathrm{base}} + W_s + Z_s\bigr) U_{\mathrm{I}}^\dagger
  = H_{\mathrm{base}} + M A_{\mathrm{I}} + M V'.
\end{equation}
The rescaled kept term \(M A_{\mathrm{I}}\) incurs no factor-\(M\) blowup because at Stage~1 every short atom of \(A_{\mathrm{I}} \in \mathrm{Done}_{\mu/2}\) satisfies \(z_r = 0\) and therefore annihilates \(\widetilde\Pi\) on both sides; multiplying by \(M\) embeds each short atom directly as a large atom of Stage~2's \(\mathrm{Done}_{\mu/2}\) with unchanged budget \(K_1 u_1\). Choosing a small constant \(a = a(\rho) > 0\) so that \(R_1 a \le 1/2\), \(K_1 a \le \eta/2\), and \((2 R_1^2 f + 2 R_1 + 2 R_1 B + 2) a \le t_0^{10}\) (where \(t_0 = t_0(\rho) > 0\) is the iteration seed below), the three conditions
\[
  C_0 u \le a, \qquad (C_0 u)^2 \le a v, \qquad C_0(\abs{j} + \abs{b}) \le a v
\]
immediately force \(M A_{\mathrm{I}}\) to have Stage~2 \(\mathrm{Done}_{\mu/2}\) budget \(\le \eta/2\) and the active Stage~2 remainder \(M V'\) in~\eqref{eq:stage1-to-2} to have Stage~2 \(\mathrm{Ham}_{\mu/2}\) budget \(\le t_0^{10}\). Because \(v \le 1/8 \le 1\) on \(\Reg_\rho\), defining the \(\rho\)-only threshold
\begin{equation}\label{eq:eps-rho}
  \varepsilon_\rho = \min\Bigl\{\frac{a}{C_0},\, \frac{a}{C_0^2},\, \frac{a^2}{C_0^2}\Bigr\} > 0
\end{equation}
guarantees that \(q = \abs{j} + \abs{b} + u^2 \le \varepsilon_\rho v\) implies all three conditions simultaneously.

\paragraph{Stage~2: KAM-style iteration, compactness limit, and relative bound.}
Choose \(t_0 = t_0(\rho) > 0\) small enough that \(8 t_0 \le 1\), \(2 t_0 \le \eta/2\), \(4 t_0 \le \mu/4\), and for every \(0 < s \le t_0\), writing \(\lambda(s) = 3 \operatorname{bracketCost}(D) B_{\mathrm{loss}} s^6\),
\[
  B_{\mathrm{loss}} s^7 \le s, \qquad
  2\lambda(s) \le s, \qquad
  2\lambda(s)^2 (f + 1) + 2\lambda(s) s^{10} \le (s/2)^{10}.
\]
Starting from~\eqref{eq:stage1-to-2} at exponent \(\mu_0 + 4 t_0 \le \mu/2\) (with \(\mu_0 = \mu/4\)), we inductively apply Proposition~\ref{prop:linear} at step sizes \(s_n = t_0 2^{-n}\) (\(n = 0, 1, 2, \dots\)): at step \(n\), the active remainder \(V_n\) has budget \(s_n^{10}\), the linear generator \(Y_n\) has budget \(B_{\mathrm{loss}} s_n^{-3} s_n^{10} = B_{\mathrm{loss}} s_n^7\), conjugating by \(\exp(Y_n)\) lowers the exponent by \(2 s_n\) (from \(\mu_0 + 4 s_n\) to \(\mu_0 + 4 s_{n+1}\)), updates the kept part budget from \(\eta - 2 s_n\) to at most \(\eta - 2 s_{n+1}\), multiplies the operator-transformation factor by \(1 + 2\lambda(s_n)\) (staying below \(1 + 4(t_0 - s_{n+1}) \le 2\)), and reduces the active remainder budget to \(s_{n+1}^{10}\).

At fixed finite volume \(L\), the unitary group on \(\widetilde\cH_L\) is compact. Extracting a convergent subsequence \(U_{\varphi(n)} \to U_{\mathrm{II}}\) kills the active remainder (\(\norm{V_{\varphi(n)}} \le M_L s_{\varphi(n)}^{10} \to 0\)), while norm-closure of the weighted cones transfers both the kept budget \(\mathrm{Done}_{\mu/4}\) (at budget \(\eta\)) and the \(L\)-independent \(\operatorname{Moves}(U_{\mathrm{II}}; \mu/2 \to \mu/4, 2)\) bound to the limit unitary \(U_{\mathrm{II}}\). Setting \(U_s = U_{\mathrm{II}} U_{\mathrm{I}}\) yields the following normal form.

\begin{theorem}[Iterative normal form and \(99\%\) gap retention]\label{thm:normal-form}
Fix \(0 < \rho < 1\), and let \(\varepsilon_\rho > 0\) be given by~\eqref{eq:eps-rho}. Then there exist constants \(\mu = \mu(\rho) > 0\), \(k = k(\rho) \ge 1\), \(D = 24k + 24\), \(\gamma = \min\{(1-\rho)/2, 1/1250\}\), \(C' = C'(\rho) > 0\), and \(\alpha = \min\{\alpha_0(\rho),\, \mu/(400 D)\} > 0\), depending only on \(\rho\), such that for every \(K \in \Reg_\rho\), every \((J, \mathbf h)\) satisfying~\eqref{eq:small-cond}, and every even \(L \ge \max\{6, k\}\) satisfying \(C' L^2 \ee^{-\alpha L} \le \gamma v\), there exist for every \(s \in [0, 1]\) a unitary \(U_s\) on \(\widetilde\cH_L\), a real energy shift \(e_s \in \R\), and a Hermitian operator \(V_s\) satisfying:
\begin{enumerate}
  \item \emph{Local transformation bound:} \(U_s\) maps every operator \(O\) of local observable cost \(c\) at exponent \(\mu\) to \(U_s O U_s^\dagger\) of local observable cost at most \(4c\) at exponent \(\mu/4\).
  \item \emph{Gap-retaining normal form:} \(V_s \widetilde P_0 = \widetilde P_0 V_s = 0\) and
  \begin{equation}\label{eq:retain-gap}
    R + v V_s \ge \frac{99}{100}\, R \ge \frac{99}{100}\, g_0(\rho, x, y)\,(\Id - \widetilde P_0).
  \end{equation}
  \item \emph{Exponentially small normal-form error:} writing \(r = \norm{v H_{\mathrm{base}} - R}\),
  \begin{equation}\label{eq:nf-error}
    \bigl\lVert U_s\bigl(v H_{\mathrm{base}} + W_s + Z_s\bigr) U_s^\dagger - \bigl(v e_s \Id + R + v V_s\bigr) \bigr\rVert
    \le r + L^2 \ee^{-\alpha L}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Under \(L \ge \max\{6, k\}\) and \(C' L^2 \ee^{-\alpha L} \le \gamma v\) (with \(C' = \ee^{2\mu} C_2 + 64\) from Proposition~\ref{prop:flux-decomp}(3)), the Stage~2 domination condition \(2\gamma \widetilde F_L \le \widetilde\Phi_{\mathrm{loc}} + \gamma \Id\) holds uniformly for all \(s \in [0, 1]\). By Stage~1 and Stage~2 above, \(U_s = U_{\mathrm{II}} U_{\mathrm{I}}\) satisfies part~(1) (combining the two factors of \(2\)) and produces a Hermitian operator \(A_{\mathrm{fin}} = M U_s(v H_{\mathrm{base}} + W_s + Z_s) U_s^\dagger - H_{\mathrm{base}}\) in Stage~2 \(\mathrm{Done}_{\mu/4}\) with budget \(\eta\). Decompose \(A_{\mathrm{fin}}\) into short atoms (\(100 D n < L\)) and wrapping atoms (\(100 D n \ge L\)):
\begin{itemize}
  \item For each short atom \((S, n, X_r, u)\), if \(X_r\) is small and passive, subtracting its scalar value \(z_r\) on \(\widetilde P_0\) leaves \(Y_r = X_r - z_r \Id\) with \(\norm{Y_r} \le 2u\) and \(Y_r \widetilde P_0 = \widetilde P_0 Y_r = 0\). By the extended local-vacuum property (Section~\ref{sec:elim-classes}), \(Y_r\) annihilates the local vacuum projector \(Q_{Z_r}\) on the \(2Dn\)-halo \(Z_r\) of \(r + S\), giving \(-(Y_r + Y_r^\dagger) \le 4u(\Id - Q_{Z_r}) \le 4u \sum_{i\in Z_r} (M N_i + \frac{\Id - \widetilde W_i}{2})\). If \(X_r\) is large (\(\norm{X_r} \le M u\) and \(X_r \widetilde\Pi = \widetilde\Pi X_r = 0\)), the same property annihilates the local particle vacuum \(P_{Z_r}\), giving \(-(X_r + X_r^\dagger) \le 2 M u(\Id - P_{Z_r}) \le 2 u \sum_{i\in Z_r} M N_i\), absorbing the factor \(M\) identically. Summing over \(r \in \Lambda_L\) via~\eqref{eq:zone-count} (\(\abs{Z_r} \le Z_D n^2\)) and taking the Hermitian part (halving \(4 \to 2\)) yields a real shift \(e_s\) and Hermitian \(V_s\) with \(V_s \widetilde P_0 = \widetilde P_0 V_s = 0\) and
  \[
    -V_s \le (2 Z_D \eta) \sum_{b \in \Lambda_L} \Bigl(M N_b + \frac{\Id - \widetilde W_b}{2}\Bigr).
  \]
  \item For all wrapping atoms (\(100 D n \ge L\)), \(\ee^{-(\mu/4)n} \le \ee^{-\frac{\mu}{400 D} L} \le \ee^{-\alpha L}\), bounding their total norm by \(L^2 M \ee^{-\alpha L}\eta\).
\end{itemize}
By~\eqref{eq:eta-margin} and Proposition~\ref{prop:ideal}(2),
\[
  -v V_s \le (2 Z_D \eta v) \sum_{b \in \Lambda_L}\Bigl(\frac{1}{v} N_b + \frac{\Id - \widetilde W_b}{2}\Bigr)
  \le \frac{\gamma v}{100} \sum_{b \in \Lambda_L}\Bigl(\frac{1}{v} N_b + \frac{\Id - \widetilde W_b}{2}\Bigr)
  \le \frac{1}{100} R,
\]
which proves~\eqref{eq:retain-gap}. Finally, multiplying the wrapping error by \(v\) cancels \(M = 1/v\), and using \(\eta \le 1\) together with \(\norm{v H_{\mathrm{base}} - R} = r\) gives~\eqref{eq:nf-error}.
\end{proof}

\section{Transfer to the Physical Spin System}\label{sec:transfer}

Theorem~\ref{thm:normal-form} proves that the extended Hamiltonian on \(\widetilde\cH_L\) maintains a spectral gap of at least \(m = \frac{99}{100} K_z g_0\) (up to an exponentially small error). In this final technical section we transfer that gap back to the physical spin Hamiltonian \(H_L(K, J, \mathbf h)\) without allowing auxiliary register states to enter the four-state band, deduce exponential local indistinguishability and connected correlation decay, and prove Theorem~\ref{thm:main} and Corollary~\ref{cor:concrete}.

\subsection{Non-crossing spectral transfer}\label{sec:tr-nocross}

Fix \(0 < \rho < 1\) and couplings \((K, J, \mathbf h)\) satisfying~\eqref{eq:small-cond}. Throughout this section we take an even torus period \(L \ge \max\{6, k(\rho)\}\) large enough that the Stage~2 domination condition \(C' L^2 \ee^{-\alpha L} \le \gamma v\) of Theorem~\ref{thm:normal-form} holds, so that the normal form \((U_s, e_s, V_s)\) exists simultaneously for all \(s \in [0, 1]\). Write \(B_s = H_L(K, sJ, s\mathbf h)\) for the perturbed physical spin path from \(B_0 = H_L(K, 0, \mathbf 0)\) to \(B_1 = H_L(K, J, \mathbf h)\). Define the unperturbed winding remainder on \(\cH_L\) by
\[
  H_{\mathrm{wind}} = H_L(K, 0, \mathbf 0) - K_z\Bigl(W_{\mathrm{rot}}\bigl(H_{\mathrm{matter}} + \PhiF\bigr)W_{\mathrm{rot}}^\dagger - \mathcal E(I, I; x, y)\Id\Bigr),
\]
which obeys \(\norm{H_{\mathrm{wind}}} \le 4 K_z L^2 \ee^{-\alpha_0(\rho) L}\) by Lemma~\ref{lem:winding}. On the extended register space \(\widetilde\cH_L\), define the continuous one-parameter family of Hermitian operators
\begin{equation}\label{eq:Xs-def}
  X_s = -K_z \mathcal E(I, I; x, y)\Id + K_z R + \iota_{\mathrm{act}}(H_{\mathrm{wind}}) + \iota_{\mathrm{act}}\bigl(B_s - H_L(K, 0, \mathbf 0)\bigr)
  \qquad (s \in [0, 1]).
\end{equation}
Because \(R\) reduces identically to \(W_{\mathrm{rot}}(H_{\mathrm{matter}} + \PhiF)W_{\mathrm{rot}}^\dagger\) on \(\operatorname{ran}(V)\) (Proposition~\ref{prop:ideal}(1)) and \(\iota_{\mathrm{act}}(A)\,\iota_{\mathrm{inc}}(C) = \iota_{\mathrm{inc}}(AC)\), the terms involving \(H_{\mathrm{matter}} + \PhiF\) and \(H_L(K, 0, \mathbf 0)\) cancel algebraically, yielding the exact reducing relation
\begin{equation}\label{eq:Xs-reduces}
  X_s \, \iota_{\mathrm{inc}}(C) = \iota_{\mathrm{inc}}(B_s C) \qquad \text{for all } C \in \mathcal L(\cH_L) \text{ and all } s \in [0, 1].
\end{equation}
Moreover, comparing~\eqref{eq:Xs-def} against Theorem~\ref{thm:normal-form} (note that replacing \(R\) by \(v H_{\mathrm{base}}\) inside \(U_s(\cdot)U_s^\dagger\) incurs a second copy of \(r = \norm{v H_{\mathrm{base}} - R} \le C' L^2 \ee^{-\alpha L}\) from Proposition~\ref{prop:flux-decomp}(3), where \(C' = \ee^{2\mu} C_2 + 64\)), we obtain for every \(s \in [0, 1]\) a normal form \(Y_s = K_z\bigl((v e_s - \mathcal E(I,I;x,y))\Id + R + v V_s\bigr)\) with four-fold degenerate ground level \(\lambda_s = K_z(v e_s - \mathcal E(I,I;x,y))\) on \(\widetilde P_0\), spectral gap at least \(m = \frac{99}{100} K_z g_0\), and norm error
\begin{equation}\label{eq:eL-def}
  \norm{U_s X_s U_s^\dagger - Y_s}
  \le \norm{H_{\mathrm{wind}}} + K_z\bigl(2 r + L^2 \ee^{-\alpha L}\bigr)
  \le K_z (5 + 2 C') L^2 \ee^{-\alpha L} =: e_L.
\end{equation}

\begin{lemma}[Non-crossing spectral transfer]\label{lem:no-crossing}
Suppose \(L \ge \max\{6, k(\rho)\}\) is even with \(C' L^2 \ee^{-\alpha L} \le \gamma v\) and \(2 e_L < m\). Then at \(s = 1\), the physical Hamiltonian \(H_L = B_1\) satisfies
\begin{equation}\label{eq:phys-gap}
  E_4(H_L) - E_1(H_L) \le 2 e_L, \qquad E_5(H_L) - E_4(H_L) \ge m - 2 e_L.
\end{equation}
Furthermore, for every ordered eigenbasis \(B\) of \(H_L\), there exists an ordered eigenbasis \(W\) of \(X_1\) such that \(\iota_{\mathrm{inc}}(P_B) = P_W \iota_{\mathrm{inc}}(P_B)\) and the band leakage out of the rotated reference band \(U_1^\dagger \widetilde P_0 U_1\) obeys
\begin{equation}\label{eq:leakage}
  \bigl\lVert \bigl(\Id - U_1^\dagger \widetilde P_0 U_1\bigr) P_W \bigr\rVert \le \sqrt{\frac{2 e_L}{m}}.
\end{equation}
\end{lemma}

\begin{proof}
Because \(X_s\) leaves the isometric image of \(\cH_L\) invariant and agrees with \(B_s\) on it by~\eqref{eq:Xs-reduces}, the min-max characterization of ordered eigenvalues gives
\[
  E_k(X_s) \le E_k(B_s) \qquad (1 \le k \le 2^{2L^2},\; s \in [0, 1]).
\]
Moreover, we have the sharp spectral dichotomy: for any \(s \in [0, 1]\), any ordered eigenbasis \(\mathcal B_s\) of \(B_s\), and any ordered eigenbasis \(\mathcal X_s\) of \(X_s\), if \(E_4(B_s) < E_5(X_s)\), then every eigenvector of \(B_s\) with eigenvalue \(\le E_4(B_s)\) embeds into the span of the lowest four eigenvectors of \(X_s\) (otherwise its nonzero component on \(\Id - P_{\mathcal X_s}\) would carry Rayleigh quotient \(\ge E_5(X_s) > E_4(B_s)\)), forcing both \(E_4(B_s) \le E_4(X_s)\) and \(P_{\mathcal X_s}\iota_{\mathrm{inc}}(P_{\mathcal B_s}) = \iota_{\mathrm{inc}}(P_{\mathcal B_s})\).

By~\eqref{eq:eL-def} and Weyl's inequality, for every \(s \in [0, 1]\) we have \(E_1(X_s) \ge \lambda_s - e_L\), \(E_4(X_s) \le \lambda_s + e_L\), and \(E_5(X_s) \ge \lambda_s + m - e_L\), so \(E_5(X_s) - E_4(X_s) \ge m - 2 e_L > 0\). At \(s = 0\), the unperturbed bound Lemma~\ref{lem:winding} gives \(E_4(B_0) \le \lambda_0 + e_L < \lambda_0 + m - e_L \le E_5(X_0)\) (with \(e_0 = 0\) and \(U_0 = \Id\) at \(s=0\)), so \(f(0) \le 0\) where \(f(s) = E_4(B_s) - E_4(X_s)\).

We claim \(E_4(B_1) < E_5(X_1)\). Suppose for contradiction that \(E_4(B_1) \ge E_5(X_1)\); then \(f(1) \ge E_5(X_1) - E_4(X_1) \ge m - 2 e_L > 0\). By Weyl's inequality, \(s \mapsto f(s)\) is continuous on \([0, 1]\), so the intermediate value theorem produces a point \(s_* \in [0, 1]\) where \(f(s_*) = \frac{1}{2}(m - 2 e_L)\). At \(s_*\),
\[
  E_4(B_{s_*}) = E_4(X_{s_*}) + \frac{m - 2 e_L}{2} < E_4(X_{s_*}) + (m - 2 e_L) \le E_5(X_{s_*}).
\]
By the spectral dichotomy above, this forces \(E_4(B_{s_*}) \le E_4(X_{s_*})\), contradicting \(f(s_*) > 0\).

Hence \(E_4(B_1) < E_5(X_1)\); applying the spectral dichotomy at \(s = 1\) to the ordered eigenbases \(B\) of \(H_L = B_1\) and \(W\) of \(X_1\) yields \(E_4(B_1) \le E_4(X_1)\) and \(P_W \iota_{\mathrm{inc}}(P_B) = \iota_{\mathrm{inc}}(P_B)\). Combining \(E_1(X_1) \le E_1(B_1)\), \(E_4(B_1) \le E_4(X_1)\), and \(E_5(X_1) \le E_5(B_1)\) with the normal-form eigenvalue intervals gives~\eqref{eq:phys-gap}. Finally, for any unit vector \(\phi \in \operatorname{ran}(P_W)\),
\[
  m\,\bigl\lVert (\Id - U_1^\dagger \widetilde P_0 U_1)\phi \bigr\rVert^2
  \le \langle \phi, (U_1^\dagger Y_1 U_1 - \lambda_1 \Id)\phi \rangle
  \le \bigl(E_4(X_1) - \lambda_1\bigr) + \norm{X_1 - U_1^\dagger Y_1 U_1}
  \le 2 e_L,
\]
which proves~\eqref{eq:leakage}.
\end{proof}

\subsection{Local indistinguishability and correlation decay}\label{sec:tr-local}

General exponential clustering theorems~\cite{hk2006,ns2006} distinguish the contribution of excited states from matrix elements within the ground space. Here the four low energies may be split, and the state can be any density matrix supported in their span. We obtain both local estimates directly by transporting observables to the reference space.

Set \(c_\rho = \alpha / 8 > 0\), which depends only on \(\rho\). By Theorem~\ref{thm:rot-local}(2), Proposition~\ref{prop:spin-parity}, and Theorem~\ref{thm:normal-form}(1), the combined transformation \(O \mapsto U_1 \iota_{\mathrm{act}}(O) U_1^\dagger\) is exponentially local at rate \(\alpha\): there exists a radius-dependent function \(G : \Nat \to (0,\infty)\) (depending on \(\rho\) and the fixed couplings) such that for every \(O \in \mathcal A(i, r)\) and every truncation radius \(n \in \Nat\), there is a local operator \(T\) supported in the ball of radius \(n\) around \(i\) (with \(\norm{T} \le 2\norm{O}\)) satisfying
\[
  \bigl\lVert U_1 \iota_{\mathrm{act}}(O) U_1^\dagger - T \bigr\rVert \le G(r)\,\norm{O}\,\ee^{-\alpha n}.
\]
Because \(2 e_L / m = O(L^2 \ee^{-\alpha L})\) decays at rate \(\alpha > 2 c_\rho\), there exists an onset size \(N_1 = N_1(K, J, \mathbf h) \ge \max\{8, k(\rho)\}\) such that every even \(L \ge N_1\) satisfies \(C' L^2 \ee^{-\alpha L} \le \gamma v\), \(2 e_L < m\), and the leakage bound \(\delta_L := \sqrt{2 e_L / m} \le \ee^{-c_\rho L}\).

Observe that on the extended reference projector \(\widetilde P_0 = P_0 \otimes \lvert\Omega_{\mathrm{reg}}\rangle\langle\Omega_{\mathrm{reg}}\rvert\), compressing any operator \(T\) supported on spins and registers in the ball of radius \(n\) around \(i\) amounts to taking its empty-register matrix element \(\langle \Omega_{\mathrm{reg}}, T \Omega_{\mathrm{reg}}\rangle_{\mathrm{reg}}\), which lies in the physical local algebra \(\mathcal A(i, n)\). Moreover, if two operators \(T_1, T_2\) act on disjoint register balls, their product factorizes identically on the product state \(\Omega_{\mathrm{reg}}\). Thus Theorem~\ref{thm:reference}(3)--(4) transfers immediately to \(\widetilde P_0\), giving the following estimates for every even \(L \ge N_1\):
\begin{itemize}
  \item \emph{Local indistinguishability:} For any \(O \in \mathcal A(i, r)\), choose truncation radius \(n = \lfloor L/4 \rfloor\). Since \(L \ge 8\), we have \(2n + 3 \le L\) and \(L \le 8n\), so \(\ee^{-\alpha n} \le \ee^{-c_\rho L}\). Applying Theorem~\ref{thm:reference}(3) to the empty-register compression of \(T\) on \(\widetilde P_0\) gives a scalar \(z \in \C\) with \(\abs{z} \le \norm{T} \le 2\norm{O}\) and \(\widetilde P_0 T \widetilde P_0 = z \widetilde P_0\). Transferring back through \(U_1\),~\eqref{eq:leakage}, and \(\iota_{\mathrm{inc}}(P_B) = P_W \iota_{\mathrm{inc}}(P_B)\) yields
  \[
    \norm{P_B O P_B - z P_B}
    \le \bigl(G(r)\ee^{-\alpha n} + 6 \delta_L\bigr)\norm{O}
    \le \bigl(G(r) + 6\bigr)\norm{O}\,\ee^{-c_\rho L}.
  \]
  \item \emph{Connected spin correlations:} Let \(R \in \mathcal S(P_B)\), let \(i, j \in V_L\), let \(p, q \in \{x, y, z\}\), and set \(d = d(i, j)\). If \(d < 8\), Proposition~\ref{prop:basics}(1) gives \(\abs{C_R(i,p; j,q)} \le 2 \le 2\ee^\alpha \ee^{-c_\rho d}\). If \(d \ge 8\), choose truncation radius \(n = \lfloor d/4 \rfloor\) for both \(\sigma_i^p\) and \(\sigma_j^q\); then \(2n + 2 < d\) (ensuring disjoint register balls as well as the stabilizer separation of Theorem~\ref{thm:reference}(4)), \(2n + 3 \le L\), and \(d \le 8n\), so \(\ee^{-\alpha n} \le \ee^{-c_\rho d}\) and \(\delta_L \le \ee^{-c_\rho L} \le \ee^{-c_\rho d}\). Applying Theorem~\ref{thm:reference}(4) on \(\widetilde P_0\) and transferring back via~\eqref{eq:leakage} yields
  \[
    \abs{C_R(i,p; j,q)}
    \le 6 G(0)\ee^{-\alpha n} + 28 \delta_L
    \le \bigl(6 G(0) + 28 + 2\ee^\alpha\bigr)\ee^{-c_\rho d}.
  \]
\end{itemize}
Choosing \(N\) large enough to cover \(N_1\) together with \(m - 2 e_L \ge g\) verifies all clauses of Definition~\ref{def:stable} at rate \(c_\rho\) for every fixed gap target \(0 < g < m\).

\subsection{Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:concrete}}\label{sec:tr-proofs}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix \(0 < \rho < 1\), and choose \(\varepsilon_\rho > 0\) by~\eqref{eq:eps-rho} and \(c_\rho = \alpha / 8 > 0\) from Theorem~\ref{thm:normal-form}. Fix admissible couplings \((K, J, \mathbf h)\) satisfying~\eqref{eq:small-cond}. From~\eqref{eq:g0-def} and~\eqref{eq:tau-m},
\[
  m = \frac{99}{100} K_z g_0(\rho, x, y)
    = \frac{99}{50} K_z \min\bigl\{1 - \rho,\, \tau(x, y)\bigr\} > 0.
\]
Part~(2) has just been proved in Sections~\ref{sec:tr-nocross}--\ref{sec:tr-local}: for every \(0 < g < m\), there exists \(N(g)\) such that for all even \(L \ge \max\{2, N(g)\}\), \(H_L(K, J, \mathbf h)\) satisfies Definition~\ref{def:stable} with parameters \((c_\rho, 1, g)\), and in particular \(E_5(H_L) - E_4(H_L) \ge g\).

For part~(1), let \(d_n = E_5(H_{2(n+1)}) - E_4(H_{2(n+1)})\) viewed in the extended real line \(\overline{\R}\). For any \(b \in \overline{\R}\) with \(b < m\), pick a real number \(g\) with \(\max\{0, b\} < g < m\). For all \(n\) with \(2(n+1) \ge N(g)\), part~(2) gives \(d_n \ge g > b\). Since this holds for every \(b < m\), we conclude \(\liminf_{n\to\infty} d_n \ge m\) in \(\overline{\R}\), without assuming convergence or any upper bound on \(d_n\).

For part~(3), consider the piecewise-linear continuous path \(H_L(t)\) defined in~\eqref{eq:path} for \(t \in [0, 1]\). Clearly \(t \mapsto H_L(t)\) is continuous and Hermitian, with \(H_L(0) = K_z(\Href(L; 2, v) - L^2\Id)\) and \(H_L(1) = H_L(K, J, \mathbf h)\). We establish a common spectral window on both halves of the path with the single error \(2 e_L = 2 K_z (5 + 2 C') L^2 \ee^{-\alpha L}\):
\begin{itemize}
  \item \emph{First half \(t \in [0, 1/2]\) (\(s = 2t \in [0, 1]\), \(a = 0\)):} Here \(H_L(t) = H_L((s K_x, s K_y, K_z), 0, \mathbf 0) + (1 - s) K_z v F_L\). Because \(W_{\mathrm{rot}}(sx, sy)\) is generated by loop-commuting operators, it commutes with \(F_L\) identically. Moreover, \(v(sx, sy) = s^4 v\), \(\abs{sx} + \abs{sy} \le \abs{x} + \abs{y}\), \(1 - s^4 \le 4(1 - s)\), and \(4\tau(x,y) \le v\) (since \(4\cdot\frac{7}{40} = \frac{7}{10} \le 1\) and \(\frac{4}{625} \le 1\)), which yield the monotonicity inequality
  \[
    \tau(x, y) \le s^4 \tau(x, y) + (1 - s) v \le \tau(sx, sy) + (1 - s) v.
  \]
  Hence \(K_z\bigl(H_{\mathrm{bulk}}(sx, sy) + (1 - s) v F_L\bigr)\) has spectral gap lower bound at least \(K_z g_0(\rho, x, y) > m\) uniformly for all \(s \in [0, 1]\), even at \(s = 0\) where the explicit penalty \(K_z v F_L\) provides the flux gap. By Lemma~\ref{lem:winding}, the winding error is at most \(4 K_z L^2 \ee^{-\alpha_0 L}\), doubling by Weyl to \(8 K_z L^2 \ee^{-\alpha_0 L} \le 2 K_z (5 + 2 C') L^2 \ee^{-\alpha L} = 2 e_L\).
  \item \emph{Second half \(t \in [1/2, 1]\) (\(s = 1\), \(a = 2t - 1 \in [0, 1]\)):} Here \(H_L(t) = B_a = H_L(K, aJ, a\mathbf h)\). Restricting the reducing path~\eqref{eq:Xs-def} to the subinterval \([0, a]\) and applying Lemma~\ref{lem:no-crossing} immediately gives \(E_4(H_L(t)) - E_1(H_L(t)) \le 2 e_L\) and \(E_5(H_L(t)) - E_4(H_L(t)) \ge m - 2 e_L\) whenever \(L \ge \max\{6, k\}\), \(C' L^2 \ee^{-\alpha L} \le \gamma v\), and \(2 e_L < m\).
\end{itemize}
Finally, given any \(0 < g < m\), put \(\delta_0 = \min\{K_z, m - g\} > 0\). Because \(\alpha - 2 c_\rho = \frac{3}{4}\alpha > 0\), there exists \(N \in \Nat\) (depending on \(K, J, \mathbf h, g\)) such that for every even \(L \ge \max\{6, k, N\}\) we have \(C' L^2 \ee^{-\alpha L} \le \gamma v\) and
\[
  2 e_L = 2 K_z (5 + 2 C') L^2 \ee^{-\alpha L} \le \delta_0 \ee^{-2 c_\rho L}.
\]
Setting \(r_L = K_z \ee^{-c_\rho L}\), this implies simultaneously \(2 e_L \le \delta_0 \ee^{-c_\rho L} \le r_L\) (absorbing the \(L^2\) prefactor completely) and \(2 e_L \le \delta_0 \le m - g < m\) (so \(m - 2 e_L \ge g\) as well as \(m - 2 e_L \ge m - r_L\)). Hence \(E_4(H_L(t)) - E_1(H_L(t)) \le r_L\) and \(E_5(H_L(t)) - E_4(H_L(t)) \ge \max\{g, m - r_L\}\) hold simultaneously for all \(t \in [0, 1]\), completing the proof of Theorem~\ref{thm:main}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:concrete}]
For part~(1), apply Theorem~\ref{thm:main} with \(\rho = 2/3\). For any \(K \in \Reg_{2/3}\), we have \(0 < v \le 1/8\) and hence \(\frac{7}{40} v \le \frac{7}{320} < \frac{1}{3} = 1 - \rho\), so
\[
  m = \frac{99}{50} K_z \cdot \frac{7}{40} v = \frac{693}{2000} K_z v > \frac{692}{2000} K_z v = \frac{173}{500} K_z v > 0.
\]
Since \(v > 0\), the hypothesis \(q/v \le \varepsilon_*\) is equivalent to \(q \le \varepsilon_* v\), and Theorem~\ref{thm:main}(2) with \(g = \frac{173}{500} K_z v\) yields part~(1).

For part~(2), apply Theorem~\ref{thm:main} at the given \(0 < \rho < 1\). Across all of \(\Reg_\rho\), \(\tau(x, y) \ge v/625\). Because \(\frac{99}{50}(1 - \rho) > 1 - \rho\) and \(\frac{99}{50} \cdot \frac{1}{625} = \frac{99}{31250} > \frac{99}{31680} = \frac{1}{320}\), we have
\[
  0 < K_z \min\Bigl\{1 - \rho,\, \frac{v}{320}\Bigr\} < m,
\]
and Theorem~\ref{thm:main}(2) with \(g = K_z \min\{1 - \rho, v/320\}\) yields part~(2).
\end{proof}

\section{Discussion and Open Problems}\label{sec:discussion}

\paragraph{Physical significance of the stability domain.}
Theorem~\ref{thm:main} and Corollary~\ref{cor:concrete} establish stability of the gapped Abelian \(\mathbb Z_2\) spin liquid under simultaneous Heisenberg exchange and a uniform magnetic field of arbitrary orientation. Since each \(W_r\) fails to commute with the Hamiltonian as soon as \(J \ne 0\) or \(\mathbf h \ne \mathbf 0\) (Proposition~\ref{prop:basics}), the bound on \(E_5-E_4\) concerns the full spin spectrum without any restriction to a fixed flux sector.

The sufficient condition \(q\le\varepsilon_\rho v\) distinguishes the longitudinal and transverse field components. Both \(\abs{J}\) and \(\abs{h_z}\) are bounded by \(\varepsilon_\rho K_z v\). For \(J=h_z=0\), the transverse field can reach \(\abs{h_x}+\abs{h_y}=K_z\sqrt{\varepsilon_\rho v}\). The dimer-parity selection rule (Proposition~\ref{prop:dimer}) and its extension to the auxiliary registers (Proposition~\ref{prop:spin-parity}) exclude a linear transverse term within the aligned-dimer sector.

The sign of the dominant bond matters for a \([111]\) field. With our ferromagnetic \(z\)-bonds, the field contributes at first order through \(h_z\)~\cite{nanda2020}. For antiferromagnetic \(z\)-bonds the low-energy doublet consists of antiparallel spins, so their uniform longitudinal moments cancel. In that case Feng et al.~\cite{feng2023} found that the leading field term in the strong-anisotropy expansion is quadratic.

\paragraph{Comparison with pure-model flux bounds.}
The phase-averaged singular-value inequality of Theorem~\ref{thm:flux-cost} bypasses mirror-reflection symmetry (used in Lieb's flux theorem~\cite{lieb1994}) and finite walk enumeration, yielding an elementary analytical lower bound linear in the number \(N_-\) of negative plaquettes for arbitrary signed link configurations across the full open anisotropic diamond \(\abs{x} + \abs{y} < 1\). While the resulting constants \(\tau = 7v/40\) (for \(\abs{x} + \abs{y} \le 2/3\)) and \(\tau = v/625\) (for \(2/3 < \abs{x} + \abs{y} < 1\)) are conservative compared to the asymptotic isolated-dimer limit \(K_z v\) per plaquette (twice \(K_z v\) per flux pair)~\cite{kitaev2006,vidal2008}, the bound \(\tau \ge v/625\) holds uniformly throughout \(\abs{x} + \abs{y} < 1\), and the iterative normal form preserves \(99\%\) of the corresponding proved unperturbed gap lower bound.

\paragraph{Scope limits and open problems.}
Our theorems are strictly finite-volume statements at fixed couplings and leave several concrete questions open:
\begin{enumerate}
  \item \emph{Infinite-volume GNS states and gap convergence.} Theorem~\ref{thm:main} establishes the asymptotic lower bound~\eqref{eq:liminf} in \(\overline{\R}\), without proving that the sequence \(E_5(H_{2(n+1)}) - E_4(H_{2(n+1)})\) converges to a limit or coincides with the spectral gap of an infinite-plane GNS representation, nor proving uniqueness of the periodic thermodynamic limit state on the infinite honeycomb plane. For stability of a bulk gap formulated directly in the GNS representation under frustration-free and local topological order assumptions, see Nachtergaele, Sims, and Young~\cite{nsy2024}.
  \item \emph{Explicit perturbation thresholds and phase boundaries.} The constant \(\varepsilon_\rho > 0\) in~\eqref{eq:eps-rho} is existential (constructed explicitly through the recursive chain of \(\operatorname{Thin}\) and KAM constants, but far too small to estimate physical phase boundaries). Numerical phase diagrams for equal Kitaev couplings exhibit stripy, zigzag, and N\'eel order at zero field~\cite{chaloupka2010,chaloupka2013} and a polarized phase at high field~\cite{jiang2011,consoli2022}. Determining the stability boundary of the anisotropic spin liquid under simultaneous \(J\) and \(\mathbf h\) remains open.
  \item \emph{Odd torus periods.} On an odd \(L \times L\) torus, the checkerboard two-coloring \(\kappa(r) = (r_1 + r_2) \bmod 2\) is no longer globally well defined: traversing a cycle swaps the two sub-plaquette types. The twofold degeneracy of the flux-free Wen plaquette model on an odd-by-odd torus~\cite{wen2003} corresponds to two reference states here. This case lies outside the present formalization. Extending the stability proof to odd \(L\) (measuring the gap as \(E_3 - E_2\)) is a natural follow-up.
  \item \emph{Boundary \(\abs{x}+\abs{y}\uparrow 1\) and the isotropic chiral regime.} Because the dimer-breaking lower bound \(2(1-\rho)\) vanishes as \(\rho \uparrow 1\), the constants \(\varepsilon_\rho\) and \(c_\rho\) degenerate at the boundary \(\abs{x} + \abs{y} = 1\). Rigorously analyzing the gapless region around the isotropic point \(K_x = K_y = K_z\) and the non-Abelian chiral spin liquid induced there by weak time-reversal-breaking fields~\cite{kitaev2006} requires distinct methods beyond the two-scale dimer framework used here.
  \item \emph{Anyon braiding and dynamical signatures.} Theorem~\ref{thm:main} characterizes topological order through the logical Pauli strings of the reference band, the continuous gapped path, local indistinguishability, and exponential correlation decay. In the pure model, flux conservation forces two-spin correlations in a flux eigenstate to vanish beyond nearest neighbors~\cite{baskaran2007}, and Knolle et al.~\cite{knolle2015} calculated the dynamical spin structure factor in both gapped and gapless phases. With flux mixing we prove an equal-time bound on connected correlations. Establishing the braiding statistics of localized visons and resolving the dynamical structure factor under simultaneous \(J\) and \(\mathbf h\) remain outside the scope of the present results.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

The fourteen public theorem statements underlying Sections~\ref{sec:model}--\ref{sec:transfer} have been formalized and verified from first principles in Lean~4.36.0~\cite{lean4} with Mathlib~v4.36.0~\cite{mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the accompanying standalone Lake package (distributed under the Apache-2.0 license, publicly available at \url{https://github.com/takkyu2/kitaev-gap-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25551293}). No external theorem from the mathematical-physics literature is assumed as an axiom, and no numerical diagonalization, floating-point approximation, or external numerical certificate enters any proof.

\subsection{Architecture and declaration concordance}

The standalone specification file \code{Challenge.lean} (299 physical lines, 16,636 bytes) imports only \code{Mathlib}, states 44 model definitions in the \code{Kitaev} namespace, and declares 14 target theorems as intentional specification slots. The proof entry point \code{Solution.lean} (297 lines) imports no part of \code{Challenge.lean}; it builds the full proof across 22 mathematical modules under \code{Kitaev/} starting from an independent copy of the 44 definitions in \code{Kitaev/Model.lean}. Across the project there are 26 Lean files, each carrying a \code{module} header, totaling 23,298 physical lines (the longest is \code{Kitaev/Patches.lean} at 1,686 lines), within a 46-file standalone release totaling 1,125,321 bytes (excluding \code{.git} and \code{.lake}). Table~\ref{tab:concordance} lists the correspondence between the fourteen comparison targets in \code{Challenge.lean} / \code{Solution.lean} and the statements in this paper.

\begin{table}[htbp]
\centering\footnotesize
\caption{Concordance between the 14 verified declarations in \code{Challenge.lean} / \code{Solution.lean} (namespace \code{Kitaev}) and the statements in this paper.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{4.0cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Manuscript statement & Lean target (\code{Kitaev.*}) & Primary implementation modules\\
\midrule
Proposition~\ref{prop:basics}(1) & \code{model_faithfulness} & \code{Model}, \code{Spin}\\
Proposition~\ref{prop:basics}(2) & \code{nonvacuity} & \code{Spin}, \code{Solution}\\
Proposition~\ref{prop:basics}(3) & \code{flux_conservation_iff} & \code{Spin}\\
Theorem~\ref{thm:reference} & \code{reference_band} & \code{Reference}, \code{PhysicalBand}\\
Proposition~\ref{prop:dimer} & \code{dimer_reduction} & \code{Reference}, \code{PhysicalBand}\\
Theorem~\ref{thm:flux-cost} & \code{signed_flux_cost} & \code{PhaseAverage}, \code{FluxCost}\\
Theorem~\ref{thm:pure}(1) & \code{kitaev_finite} & \code{SpinLift}, \code{FreeSpectrum}\\
Theorem~\ref{thm:pure}(2) & \code{kitaev_stability} & \code{FreeSpectrum}, \code{RotationBounds}, \code{LocalControl}\\
Theorem~\ref{thm:main} & \code{quantitative_stability} & \code{FluxBounds}, \code{Registers}, \code{Patches}, \code{SpinBounds}, \code{Interactions}, \code{LocalInverse}, \code{Elimination}, \code{Iteration}, \code{Bridge}, \code{Sector}, \code{Stability}\\
Corollary~\ref{cor:concrete}(1) & \code{theorem_A_strong} & \code{Stability}, \code{Solution}\\
Corollary~\ref{cor:concrete}(2) & \code{theorem_E_strong} & \code{Stability}, \code{Solution}\\
Paragraph following Cor.~\ref{cor:concrete} & \code{theorem_A} & \code{Bridge}, \code{Stability}, \code{Solution}\\
Paragraph following Cor.~\ref{cor:concrete} & \code{theorem_E} & \code{Bridge}, \code{Stability}, \code{Solution}\\
Paragraph following Cor.~\ref{cor:concrete} & \code{topological_path} & \code{Stability}, \code{Solution}\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Archived local verification record}

As recorded in \code{docs/Verification.md} of the accompanying package, local mechanical verification was performed on macOS~27.2.1 (arm64, single-threaded Lean workers, \code{VERIFY_JOBS=2}) in two sequential stages:
\begin{enumerate}
  \item \emph{Clean build, interface check, and axiom audit (\code{scripts/verify.sh}):} compiled \code{Challenge} and all 23 solution modules from an empty build directory, checked definitional equality of all 44 model definitions (including bodies) and all 14 theorem types across separate Lake environments (\code{scripts/Interface.lean}), and audited all 4,351 solution kernel declarations (3,446 theorems and 705 definitions), all 52 non-slot challenge declarations, the 14 public goals in \code{Axioms.lean}, and 14 independently restated goals in a generated \code{Restated.lean}. Every verified target and restated goal depends exclusively on the standard three axioms \code{[propext, Classical.choice, Quot.sound]} with zero \code{sorry} in any solution module (530.95~s wall time, exit~0, peak single-process RSS 3.92~GB).
  \item \emph{Dual-kernel comparator replay (\code{scripts/compare.sh}):} ran \code{lake comparator} with a temporary configuration invoking the independent external type-checker \code{con-ron} (with flags \texttt{-\/-jobs=2 -\/-verified}) followed by Lean's default kernel, while keeping the submission file \code{comparator.json} free of external-kernel keys. Both kernels accepted the exported solution covering 76,193 transitive declarations (460.05~s total wall time, of which \code{con-ron} took approximately 61.11~s; exit~0, peak single-process RSS 4.66~GB).
\end{enumerate}
The recorded SHA-256 digests of the 26 Lean source files and of the 37 verification input files (26 Lean sources plus 11 support, metadata, workflow, and check-script files) are, respectively,
\[
\begin{gathered}
  \text{\small\code{d8adb8f6db8b7a699215a2b62758266102c3f03ae7ff166b199e77da6778fbda}},\\
  \text{\small\code{f887a1e799044b1bc099b46b4fc6290c18da7fc91d0a89e27996a4bbbed9ef94}}.
\end{gathered}
\]
A local static check against the submission-contract scripts of \code{PalomarSubmission} (revision \code{44e9b92236ab}) also passed for all 26 modules, 14 targets, 3 permitted axioms, and 9 pinned dependencies.

\par\smallskip\noindent\emph{Scope of verification.}\enspace
The archived record covers local verification only. It does not establish registry acceptance or independent peer review. Moreover, as with any human-readable manuscript accompanying a formalization, the English mathematical exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.

\end{document}